\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.12in,headheight=15pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Lenstra's sieve for finite flat algebras and divisors},
pdfauthor={Ashvin A. Swaminathan},
pdfkeywords={Dedekind's criterion, maximal orders, finite flat algebras, regular points, Lenstra's sieve, local densities, curvilinear algebras}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\resmark}{res}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\pass}{\mathsf{M}}
\newcommand{\tang}{\mathcal{T}_C}
\newcommand{\relsp}{\mathcal{Z}_C}
\newcommand{\failset}{\mathcal{F}}
\newcommand{\forced}{\mathcal{D}}
\newcommand{\suppspace}{\mathcal{S}}
\newcommand{\markspace}{\mathcal{W}}
\newcommand{\deform}{\mathcal{N}}
\newcommand{\secspace}{\mathcal{H}}
\newcommand{\obspace}{\mathcal{G}}
\newcommand{\picspace}{\mathcal{P}}
\newcommand{\evimage}{\mathcal{V}}
\newcommand{\surv}{\mathcal{B}}
\newcommand{\fintype}{\mathsf{Q}}
\newcommand{\monpow}{\mathsf{D}}
\newcommand{\dd}{\mathrm{d}}
\title[Lenstra's sieve for finite flat algebras]{Lenstra's sieve for finite flat algebras and divisors}
\author{Ashvin A. Swaminathan}
\address{Axiom Math, 124 University Avenue, Palo Alto, CA 94301}
\email{ashvin@axiommath.ai}
\date{}
\begin{document}
\begin{abstract}
We prove that the reduction of a finite flat algebra over a discrete valuation ring modulo the square of the maximal ideal determines exactly which closed points are regular. At a point whose reduction has a single tangent direction, regularity is the nonvanishing of one residue, the second digit of a power of a local parameter, and this residue is affine in the second digits of the multiplication table. Consequently, for a uniformly random lift of a given reduction, the points with one tangent direction fail independently, each with probability the reciprocal of the size of its residue field, and for a uniform affine family this product formula holds if and only if the residues range over their full spaces. We also characterize the polynomial families on a single residue ball whose lifts have the same distribution of isomorphism classes as unrestricted lifts of a curvilinear algebra, and we recover Lenstra's density $1-p^{-2}$ for monic polynomials and the local densities of maximal orders defined by binary forms. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Let $f\in\mathbb Z[X]$ be monic and irreducible, with root $\theta$. Dedekind's criterion \cite{Dedekind} (see also \cite[Section~6.1]{CohenH}) decides from $f$ modulo $p^2$ whether the order $\mathbb Z[\theta]$ is maximal at a prime $p$. If $\bar f=\prod_P\bar P^{e_P}$ is the factorization of the reduction into monic irreducibles and $f=\prod_PP^{e_P}+ph$ with monic lifts $P$, then $\mathbb Z[\theta]$ fails to be maximal at $p$ exactly when some $\bar P$ with $e_P\ge2$ divides $\bar h$. Because this is a condition modulo $p^2$, it turns the question of how often orders are maximal into a finite count. Lenstra used it to show that a monic polynomial of degree $n\ge2$ with independent uniform coefficients modulo $p^2$ satisfies the criterion with probability $1-p^{-2}$, as reported by Ash, Brakenhoff and Zarrabi \cite[Propositions~3.4 and~3.5]{ABZ}.

We isolate the intrinsic statement behind Lenstra's argument. It applies to an arbitrary finite flat algebra over a discrete valuation ring, which need not have a generator, and to an arbitrary law of lifts of a fixed reduction. We then apply it to orders, to multiplication tables and to divisors on arithmetic surfaces.

\subsection{The local criterion}\label{sec:intro-criterion}
Let $A$ be a discrete valuation ring (DVR) with uniformizer $\pi$, fraction field $K$, normalized valuation $v$ with $v(\pi)=1$ and $v(0)\coloneqq\infty$, and residue field $k=\mathbb F_q$ of characteristic $p$. Write $A_r\coloneqq A/(\pi^r)$ for $r\ge1$, and use a bar for reduction to $k$. All algebras are commutative, associative and unital. A finite flat $A$-algebra $B$ is free of finite rank; we put $B_K\coloneqq B\otimes_AK$, and an \emph{order} in $B_K$ is a finite $A$-subalgebra spanning $B_K$ over $K$.

Every closed point $x$ of $\Spec B$ lies on the special fibre; we write $k_x$ for its residue field, $d_x\coloneqq[k_x:k]$ and $Q_x\coloneqq q^{d_x}$. A closed point \emph{passes} if its local ring is a DVR. We write $\pass$ for passage at every closed point and call such an algebra \emph{good}. A \emph{based} algebra is an algebra together with a module basis. The \emph{first digit} of its table of multiplication and unit is its reduction modulo $\pi$; relative to a fixed lift of that reduction, its \emph{second digit} is the difference divided by $\pi$ and reduced modulo $\pi$.

\begin{theorem}\label{res:1}
Let $B$ be a finite flat $A$-algebra with reduction $C\coloneqq B/\pi B$, and let $C=\prod_xC_x$ be its decomposition into local algebras, indexed by the closed points of $\Spec B$. Let $\mathfrak n_x$ be the maximal ideal of $C_x$, and put
\[
r_x\coloneqq\dim_{k_x}\mathfrak n_x/\mathfrak n_x^2,\qquad
\forced\coloneqq\{x:r_x\ge2\},\qquad J\coloneqq\{x:r_x=1\}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item A point with $r_x=0$ passes, and every point of $\forced$ fails.
\item For $x\in J$ there is a presentation $C_x=k_x[t_x]/(t_x^{e_x})$ with $e_x>1$. Extend $t_x$ by zero to the other factors, choose any lift $\widetilde t_x\in B$, and put
\[
b_x\coloneqq\left(\frac{\widetilde{t}_x^{e_x}}{\pi}\bmod\pi\right)\Big|_{k_x}.
\]
Then $x$ fails exactly when $b_x=0$. For fixed $t_x$, the value $b_x$ does not depend on the lift $\widetilde t_x$, and it is an affine function of the second digits of the multiplication table.
\item $B$ passes at every closed point if and only if $B$ is regular, and if and only if $B$ contains every element of $B_K$ integral over $A$. When $B_K$ is étale over $K$, these conditions are equivalent to maximality of the order $B$.
\end{enumerate}
\end{theorem}

We call $b_x$ the \emph{test value} at $x$. Theorem~\ref{res:1} says that the reduction of $B$ modulo $\pi^2$ determines exactly which closed points are regular. The local ring $R$ of $B$ at $x$ has dimension one, and passing to the special fibre kills only the class of $\pi$ in its cotangent space. If $C_x$ is a field, $R$ is a DVR, and if $C_x$ has two or more tangent directions, $R$ is not regular for any lift. In the remaining case $R$ is a DVR exactly when $\pi$ does not lie in the square of the maximal ideal, that is, when $\widetilde t_x^{e_x}$ is $\pi$ times a unit, and the test value records this unit modulo $\pi$.

Dedekind's criterion is the case of a single generator. If $B$ is cut out near $x$ by an equation $f=\widetilde u\widetilde t^{e_x}+\pi h$, where $\widetilde t$ lifts a local parameter inducing $t_x$ and $\widetilde u$ lifts a unit $u$ on the special fibre, then the relation $f=0$ gives $b_x=-\bar h(x)/u(x)$, so $x$ passes exactly when $\bar h(x)\ne0$. Theorem~\ref{res:1} needs no generator, so it applies to orders without a power basis and to finite flat schemes embedded in any ambient scheme.

\subsection{Random lifts of a fixed reduction}\label{sec:intro-random}
Because the test values are affine in the second digits, the law of the failing points under any law of lifts is a problem of linear algebra over $k$. The algebra $C$ is \emph{curvilinear} if every $r_x\le1$; then $C_x\simeq k_x[t_x]/(t_x^{e_x})$ for every $x$, with $e_x=1$ when $C_x$ is a field. Passage at precision $r\ge2$ means the test of Theorem~\ref{res:1}, which predicts regularity of every lift over $A$. For the uniform lift the test values are independent and uniform, and the classical product formula follows.

\begin{theorem}\label{res:uniform}
Let $C$ be a based $k$-algebra of dimension $n$, let $r\ge2$, and choose a table of multiplication and unit on $A_r^n$ uniformly among all tables reducing to $C$, assuming there is one. Then the set $\failset$ of failing points satisfies
\[
\mathbb E\Bigl[\prod_{x\in \failset} z_x\Bigr]=
\prod_{x\in\forced}z_x\ \prod_{x\in J}\big(1-Q_x^{-1}+Q_x^{-1}z_x\big).
\]
The same holds when $A$ is complete and one samples uniformly among the tables that lift to a table over $A$, or among those that lift with étale generic fibre, whenever these sets are nonempty. In particular, a uniform lift of $C$ is good with probability
\[
 m(C)\coloneqq\prod_{x:e_x>1}(1-Q_x^{-1})
\]
when $C$ is curvilinear, and with probability zero otherwise.
\end{theorem}

Thus each point with one tangent direction fails with probability $Q_x^{-1}$, independently of the others, and the points with more tangent directions always fail. Families of lifts met in practice are not uniform, but their test values are still affine in the parameters to first order (see \eqref{eq:derivative}). The next theorem computes the law of the failures from the joint law of the test values.

\begin{theorem}\label{res:1dist}
Fix the reduction $C$ and use the notation of Theorem~\ref{res:1}. Suppose that, given $C$, the failures at the points of $J$ are the events $b_x=0$ for random variables $b_x$ with values in nonzero finite-dimensional $k$-spaces $E_x$; for the test values of a random lift, $E_x=k_x$. For $S\subseteq J$ write $b_S$ for the joint projection to $\prod_{x\in S}E_x$, and put $c(S)\coloneqq\Pr(b_S=0\mid C)$, so that $c(\varnothing)=1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any joint law, the set $\failset$ of failures satisfies
\begin{equation}\label{eq:1}
\mathbb E\left[\prod_{x\in \failset}z_x\mid C\right]=\prod_{x\in \forced}z_x\sum_{S\subseteq J}c(S)\prod_{x\in S}(z_x-1).
\end{equation}
\item If $b=b_*+Lh$ with $h$ uniform on a finite $k$-space and $L$ $k$-linear, then
\begin{equation}\label{eq:2}
c(S)=\ind_{-b_{*,S}\in\im L_S}\,q^{-\rank L_S}.
\end{equation}
For a uniform coset of an additive subgroup, the same holds with $q^{-\rank L_S}$ replaced by the reciprocal of the size of the projected subgroup, under the same feasibility condition.
\item Put $N_x\coloneqq|E_x|$. If $b$ is a uniform image of an additive affine map, the following are equivalent: the probability of passage at every point of $J$ is $\prod_{x\in J}(1-N_x^{-1})$; the failures at the points of $J$ are independent with probabilities $N_x^{-1}$; $b$ is uniform on $\prod_{x\in J}E_x$; the map is onto $\prod_{x\in J}E_x$.
\end{enumerate}
\end{theorem}

Part~(iii) says that, for a single uniform affine family, even the scalar probability of passage cannot agree with the product formula unless the test values fill their whole target. The reason is arithmetic: the reduced denominator of $\prod_x(1-N_x^{-1})$ is the size of the whole target. Lemma~\ref{res:2} compares the first three conditions of part~(iii) for arbitrary laws, and Section~\ref{sec:mixtures} treats mixtures of affine families, where the denominators of the weights also matter.

\subsection{Polynomials and binary forms}\label{sec:intro-polys}
The classical densities follow by computing the joint law of the test values. In the next two corollaries, coefficients are independent and Haar distributed, and we put $\tau\coloneqq q^{-1}$. For a monic polynomial the algebra is $A[X]/(f)$; for a binary form $F$ it is the ring $R_F$ of global functions on the zero scheme of $F$ in $\mathbb P^1_A$, which is free of rank $n$ (Lemma~\ref{res:12}); these are the rings of Birch and Merriman, Nakagawa and Wood \cite{BM,Nakagawa,Wood}.

\begin{corollary}\label{cor:monic}
Let $f$ be a monic polynomial of degree $n$ over $A$ with Haar lower coefficients.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A[X]/(f)$ is good with probability $1-\tau^2$ if $n\ge2$, and with probability one if $n\le1$.
\item For distinct monic irreducibles over $k$ of total degree $d$, the probability that $f$ fails at all of the corresponding points is $q^{-3d}$ if $2d\le n$, and zero otherwise.
\item For $b\ge2$ and $n=bm$, the reduction $\bar f$ is a $b$th power with probability $\tau^{(b-1)m}$, and $A[X]/(f)$ is good with $\bar f$ a $b$th power with probability $\tau^{(b-1)m}(1-\ind_{m>0}\tau)$.
\end{enumerate}
\end{corollary}

Part~(i) is Lenstra's density; for $A=\mathbb Z_p$ its Euler product over all primes is the density $\zeta(2)^{-1}$ of Bhargava, Shankar and Wang \cite[Theorem~1.2]{BSW1}. By part~(ii), failures at distinct points are not independent at fixed degree, because they require the reduction to be divisible by a square of degree $2d\le n$. For $b=2$, $m>0$ and $A=\mathbb Z_p$, part~(iii) is the joint proportion $p^{-m}(1-p^{-1})$ of \cite[Proposition~34]{Sw}.

\begin{corollary}\label{cor:binary}
Let $F=\sum_{j=0}^nf_jX^{n-j}Y^j$ be a binary form of degree $n\ge2$ over $A$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If all coefficients are Haar, $R_F$ is good with probability $(1-\tau^2)(1-\tau^3)$ for $n\ge3$, and $1-\tau^2-\tau^3+\tau^4$ for $n=2$.
\item If $f_0\ne0$ is fixed, $v_0\coloneqq v(f_0)$, and $f_1,\ldots,f_n$ are Haar, then $R_F$ is good with probability $1-\tau^2$ if $v_0\le1$, and $(1-\tau)a_{n-1}$ if $v_0>1$, where $a_{n-1}=1-\tau^2$ for $n\ge3$ and $a_1=1$.
\item In the setting of \textup{(ii)}, let $\fintype_2$ be the event that the reduction is nonzero with every finite multiplicity even. Given that $R_F$ is good, $\fintype_2$ has probability $\ind_{v_0\le1}\,\tau^l/(1+\tau)$ if $n=2l$, and $\ind_{v_0>0}\,\tau^l/(1+\tau)$ if $n=2l+1$.
\end{enumerate}
\end{corollary}

Part~(i) recovers the local factors of Bhargava, Shankar and Wang \cite[Proposition~A.2]{BSW2}; the extra factor $1-\tau^3$ comes from the point at infinity, which is tested like any other point. By part~(ii), a fixed leading coefficient matters only through whether $v_0\ge2$, because if $v_0=1$ the factor at infinity is Eisenstein whenever the reduction vanishes there. For odd $p$, part~(iii) recovers \cite[Theorem~33]{Sw} for even $n\ge4$ and \cite[Theorem~41]{Sw} for odd $n$ and odd $v_0$ (Section~\ref{sec:powers}). Proposition~\ref{res:c08:types} and Corollary~\ref{res:17} give the full joint laws of passage and reduction type.

\subsection{The law of the order}\label{sec:intro-orders}
Over a curvilinear reduction, Theorem~\ref{res:4} determines the law of the order and not only of its failures: a uniform lift of $C$ is the product of independent uniform monic relations over the unramified extensions $A^{(x)}$ of $\widehat A$ with residue fields $k_x$, and given passage the repeated factors are independent uniform Eisenstein relations. Weighting by discriminants and summing over all reductions gives a mass formula. Write $D(B)$ for the valuation of the discriminant of $B$. The following is the case of good algebras in Corollary~\ref{res:6}, which also keeps track of the local types and of the failing algebras.

\begin{corollary}\label{cor:intro-mass}
Let $A$ be complete. Summing over the isomorphism classes of good finite free $A$-algebras $B$ with étale generic fibre, of all ranks, we have
\[
\sum_{[B]}\frac{q^{-D(B)}}{|\Aut_AB|}\,T^{\rank B}=\prod_{e\ge1}\Bigl(1-\frac{T^e}{q^{e-1}}\Bigr)^{-1}.
\]
\end{corollary}

This is the mass formula of Serre \cite{Serre} for totally ramified extensions, in the form for all étale algebras due to Bhargava \cite{BhMass}. Proposition~\ref{res:c03:mass} gives the corresponding masses for any isomorphism-invariant test at finite precision.

A polynomial family can have the uniform law of failures without the uniform law of orders. Testing regularity uses one coordinate of each divided power $\widetilde t_x^{e_x}/\pi$, but the class of the order modulo $\pi^2$ uses all of it, modulo the changes of the chosen lifts; these classes form the space $\relsp$ of \eqref{eq:relation-space}. Theorem~\ref{res:5} shows that a polynomial family on a single residue ball has the unrestricted law of orders at every precision if and only if its second digits span $\relsp$. An \emph{unbased class} is an isomorphism class of algebras without a specified basis, and a \emph{residual identification} is an isomorphism of the reduction with $C$. For monic polynomials Theorem~\ref{res:5} reads as follows.

\begin{theorem}\label{thm:intro-monic}
Let $A$ be complete, let $h\in k[X]$ be monic, and let $f_u$ be a monic polynomial over $A$ with reduction $h$ whose coefficients are polynomials over $A$ in Haar inputs $u$ in one ball $u_*+\pi A^m$. Then the following are equivalent: the unbased class of $A[X]/(f_u)$ has the law of Theorem~\ref{res:4} at every precision; the two laws agree at precision two; they assign the same probability to the class of $\prod_x(A^{(x)}/\pi^2)[W]/(W^{e_x})$; the reductions modulo $\pi$ of $(f_{u_*+\pi u}-f_{u_*})/\pi$, for $u\in A^m$, span $k[X]/(h,h')$. Under these conditions the equality at every precision also holds retaining the residual identification. In particular, if $h'\ne0$, it suffices to fix the next-to-leading coefficient and leave all lower ones free in their balls.
\end{theorem}

\subsection{Multiplication tables}\label{sec:intro-tables}
Section~\ref{sec:tables} counts all tables with a given reduction, including reductions at which some point fails for every lift. Let $A$ be complete. For a based $k$-algebra $C$ of dimension $n$, let $T_r(C)$ be the set of tables of multiplication and unit on $A_r^n$ reducing to $C$, let $G_r(C)\subseteq T_r(C)$ be the subset of tables that lift to a table over $A$, and let $E_r(C)\subseteq G_r(C)$ be the subset of those that lift with étale generic fibre. The associativity equations give an exact recursion for $|T_r(C)|$.

Whether a table lifts to $A$ is decided at a precision proportional to $r$: there is an integer $a\ge1$, depending only on $n$, the characteristic of $K$, and in mixed characteristic the residue characteristic and $v(p)$, with $G_r(C)=\im(T_{ar}(C)\to T_r(C))$, found by a terminating search (Lemma~\ref{res:T2}).

Tables over a product of local algebras factor into tables over the coefficient rings of the local factors (Proposition~\ref{res:c04:split}), so it suffices to treat local algebras. For two classes of them every truncated table lifts, by Theorems~\ref{res:T7} and~\ref{res:T8}.

\begin{theorem}\label{thm:intro-unobstructed}
Let $C$ be a based local $k$-algebra of dimension $n$ with residue field $k$, and suppose that $C$ is a complete intersection or has embedding dimension at most two. Then every table in $T_r(C)$ has exactly $q^{n^2}$ extensions to $T_{r+1}(C)$, and $E_r(C)=G_r(C)=T_r(C)$ for every $r\ge1$.
\end{theorem}

For embedding dimension at most two this is the arithmetic counterpart of the smoothness of the locus of algebras locally generated by two elements, which Poonen deduces \cite[Remark~4.6]{PoonenMod} from Fogarty's theorem on the Hilbert scheme of points of the plane \cite{Fogarty}. Embedding dimension two is the largest bound with this property, by Proposition~\ref{res:T10}.

\begin{proposition}\label{prop:intro-squarezero}
Let $C_*\coloneqq k\oplus V$ with $V^2=0$ and $\dim V\ge3$. For every $r\ge2$ there is a table in $T_r(C_*)$ that extends to precision $2r-2$ but not to precision $2r-1$, even up to unbased isomorphism.
\end{proposition}

This is in line with Poonen's theorem that the scheme of based algebras of rank $n$ is smooth only for $n\le3$ \cite{PoonenMod}. In rank four we evaluate every count (Theorem~\ref{res:T11}). The law of failures of Theorem~\ref{res:uniform} holds exactly at every precision, although the uniform laws on liftable tables need not be compatible under reduction (Corollary~\ref{res:T12}).

\subsection{Mixtures of polynomial families}\label{sec:intro-mixtures}
Section~\ref{sec:mixtures} asks when a finite mixture of polynomial families has the law of orders of the uniform lift. Let $A$ be complete and $C$ curvilinear. A \emph{component} is a residue ball $a+\pi A^s$ with Haar measure, together with a table over $A$ given by polynomials in the coordinates of the ball and reducing to $C$. A mixture of components with weights $w_i\ge0$, $\sum_iw_i=1$, chooses the $i$th component with probability $w_i$ and then a point of its ball. We compare classes of algebras up to isomorphisms that reduce into a fixed subgroup $G$ of $\Aut_kC$; for $G=\Aut_kC$ the comparison is unbased, and for $G=\{1\}$ it compares classes with their residual identification. The following theorem restates Theorem~\ref{res:M1} and the main assertion of Theorem~\ref{res:M6}.

\begin{theorem}\label{thm:intro-mixtures}
Let $A$ be complete and $C$ curvilinear, and compare classes up to isomorphisms reducing into $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each fixed list of components there is an integer $R\ge1$, independent of the weights, such that the mixture has the law of the uniform lift at every precision if and only if it has that law at precision $R$. The set of weights for which this holds is a rational polytope in the simplex, possibly empty.
\item Suppose that $e_x>1$ for some $x$. Then there are integers $s$ and $\delta$ such that, for every $R$, some polynomial table in $s$ variables of degree at most $\delta$, taken on all residue balls of $A^s$ with equal weights, has the law of the uniform lift at precision $R$ but not at every precision.
\end{enumerate}
\end{theorem}

Thus equality is decided at one finite precision for all weights at once, but no test that queries finitely many coefficient digits decides it once the coefficients of the polynomials vary. At precision two the condition becomes one on orbits in $\relsp$ (Theorem~\ref{res:M2}). For exact inputs over the ring of integers of a finite extension of $\mathbb Q_p$, the relevant collision probabilities are rational, and they and a sufficient precision can be computed relative to a decision procedure for the field (Theorem~\ref{res:M7}).

\subsection{Divisors on arithmetic surfaces}\label{sec:intro-divisors}
Sections~\ref{sec:embedded}--\ref{sec:bundles} apply the criterion to finite flat closed subschemes of a scheme over $A$. A moving Cartier divisor on a curve over $A$ has independent local corrections, so its law of failures is a product of local factors (Theorem~\ref{res:8}).

\begin{theorem}\label{thm:intro-divisor}
Let $X$ be flat, separated and of finite type over $A$, with local dimension two on $X$ and one on $Y=X_k$ at the closed points of $Y$. Let $D_0$ be a finite effective Cartier divisor on $Y$ of $k$-length $N$. Then $D_0$ has exactly $q^{(r-1)N}$ lifts to closed subschemes of $X\times_AA_r$ finite flat over $A_r$. Every lift extends to the next precision, and over complete $A$ compatible towers of lifts are effective.

For $r\ge2$ the proportion of good lifts is the product $\prod_{x\in|D_0|}p_x$, over the set $|D_0|$ of closed points of $D_0$, of the following local weights. If $X$ is singular at $x$, then $p_x=0$. If $X$ is regular and $Y$ singular at $x$, then $p_x$ is $1$ or $0$ according as the local equation of $D_0$ has nonzero or zero class in the cotangent space of $Y$. If $Y$ is regular at $x$ and $D_0$ has multiplicity $j$ there, then $p_x=1-\ind_{j\ge2}/Q_x$.
\end{theorem}

A section of a fixed line bundle $L$, in contrast, varies through a global evaluation map at the repeated points, and the cokernel of evaluation is computed by $H^1$ of the reduction $L_0$ (Theorem~\ref{res:10}). The product formula therefore holds in large degree, and the following is Corollary~\ref{res:11}; here a section is good when its zero scheme is.

\begin{corollary}\label{cor:intro-bertini}
Let $X$ be proper over complete $A$, satisfying the hypotheses of Theorem~\ref{thm:intro-divisor}, with $Y$ smooth and geometrically integral. For a line bundle $L$ on $X$ with $N\coloneqq\deg L_0$, the probability that a Haar section of $L$ with nonzero reduction is good is, uniformly in $L$ as $N\to\infty$,
\[
Z_Y(q^{-3})^{-1}+O_Y((N+1)q^{-N}).
\]
\end{corollary}

Here $Z_Y(q^{-3})^{-1}=\prod_{x\in|Y|}(1-Q_x^{-3})$, over the set $|Y|$ of closed points of $Y$, and for $Y=\mathbb P^1$ this is the factor $(1-\tau^2)(1-\tau^3)$ of Corollary~\ref{cor:binary}.

Section~\ref{sec:bundles} lets the line bundle vary with a fixed reduction of the section. It shows that no fixed precision of the bundle determines the law of its sections (Proposition~\ref{res:B9}), and, when a multiplication map is onto, it classifies the sets of evaluations that occur (Theorem~\ref{res:B6}).

\subsection{Method of proof}\label{sec:intro-method}
Theorem~\ref{res:1} is proved by the cotangent-space computation described after its statement, and Theorem~\ref{res:1dist} follows from it by inclusion--exclusion over sets of points. The uniform law requires a second idea. A table together with a choice of lifts of the residual generators is the same as a list of monic relations, one for each local factor, together with a module identification. Counting both sides shows that uniform tables correspond to independent uniform relations, whose constant coefficients give independent uniform test values; this proves Theorem~\ref{res:uniform} for curvilinear reductions. For arbitrary reductions, counts factor over the local factors, and the factors with two or more tangent directions fail deterministically. To compare laws of orders rather than of failures, we keep the whole class of the divided power in $\relsp$, and the changes of module basis supply exactly the directions lost in this quotient.

For divisors, the question becomes which evaluations are available at the repeated points. A section over $A$ can be changed only by global sections, whereas a section modulo $\pi^2$ can be changed by all sections of the reduction, and changing the line bundle moves the evaluation by an amount computed by the coboundary into $H^1(Y,\mathcal O_Y)$; the persistence of these supports at all precisions gives the classification in Section~\ref{sec:bundles}. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.

\subsection{Relation to previous work}\label{sec:intro-previous}
Theorem~\ref{res:1} is the intrinsic form of Dedekind's criterion, and it belongs to a long line of criteria for the maximality of rings generated by one element. Uchida proved that, for a Dedekind domain $R$ and a root $\alpha$ of a monic irreducible polynomial $f\in R[X]$, the ring $R[\alpha]$ is Dedekind exactly when $f$ lies in the square of no maximal ideal of $R[X]$ \cite{Uchida}. Ash, Brakenhoff and Zarrabi use the same formulation \cite[Sections~1 and~3]{ABZ}, and Lemma~\ref{res:3} is the corresponding statement for a finite flat closed subscheme of any Noetherian scheme over $A$. Kumar and Khanduja proved Dedekind's criterion for relative extensions of number fields \cite{KumarKhanduja}, and Khanduja and Kumar for simple extensions of valuation rings of arbitrary rank \cite{KhandujaKumar}.

When the criterion fails, the structure of the order is computed from Newton polygons. Ore determined the decomposition of $p$ and the $p$-adic valuation of the index of $\mathbb Z[\theta]$ from the Newton polygons of $f$ attached to the irreducible factors of $\bar f$, under a regularity condition \cite{Ore1923,Ore1928}. Montes and Nart proved Ore's theorem under a much weaker condition \cite{MontesNart}, and Newton polygons of higher order, as developed by Guàrdia, Montes and Nart \cite{GMN2011,GMN2012}, give the factorization over $\mathbb Z_p$, the index, the discriminant and the prime ideal decomposition for every monic separable $f$. El Fadil, Montes and Nart used Ore's results to construct $p$-integral bases of fields defined by $p$-regular polynomials, explicitly for all quartic fields \cite{EFMN}. Ford, Pauli and Roblot gave a fast algorithm that, for a monic squarefree polynomial over $\mathbb Z_p$, returns a proper factor if it is reducible over $\mathbb Q_p$ and otherwise a power basis of the ring of integers of the extension it defines \cite{FPR}. Llorente, Nart and Vila used Ore's theorem to determine, apart from a few exceptional cases, the discriminants of fields defined by irreducible trinomials \cite{LNV}. These works start from a defining polynomial and compute the order at $p$, or invariants of it, from that polynomial. Theorem~\ref{res:1} decides only which points are regular, but it needs no generator, and because the answer is an affine condition on the second digits it gives densities over families of lifts.

Other work starts from the field and asks whether its ring of integers has a generator. Nart found arithmetic invariants that determine the index of a number field, the greatest common divisor of the indices of its integral generators, and an explicit formula for it under certain restrictions on the field \cite{Nart}. Gras proved that a cyclic field of prime degree $\ell\ge5$ has no power integral basis unless it is the maximal real subfield of $\mathbb Q(\zeta_{2\ell+1})$ with $2\ell+1$ prime \cite{Gras}.

Local densities are the input to sieves that count integral polynomials with prescribed behaviour at all primes, such as the sieve of Ekedahl \cite{Ekedahl} for conditions of codimension at least two and the methods of Poonen \cite{PoonenSq} and Bhargava \cite{BhGS} for conditions modulo $p^2$ of the kind that arise for discriminants. Building on these methods, Bhargava, Shankar and Wang proved that, ordered by the weighted height $\max_i|a_i|^{1/i}$, the monic integral polynomials of degree $n>1$ for which $\mathbb Z[X]/(f)$ is the ring of integers have density $\zeta(2)^{-1}$ \cite[Theorem~1.2]{BSW1}; Ash, Brakenhoff and Zarrabi had recorded a conjecture on this density, which they attribute to Lenstra \cite[Conjecture~1.1]{ABZ}. For irreducible integral binary $n$-ic forms ordered by the maximum of the absolute values of their coefficients, the density of forms whose ring is maximal is $\zeta(2)^{-1}\zeta(3)^{-1}$ for $n\ge3$ \cite[Theorem~2]{BSW2}, with local factors computed in \cite[Proposition~A.2]{BSW2}. These global theorems need, in addition to the local factors, estimates over varying primes. A related global question is squarefreeness of the discriminant, which is stronger than maximality, as $X^2-2$ at $2$ shows; Kedlaya constructed, for every degree and signature, infinitely many monic integral polynomials with squarefree discriminant \cite{Kedlaya}.

Many applications need local densities under extra conditions on the lifts, and each of these computations rests on the same incidence count. Swaminathan computed the joint proportion of maximal orders and square reductions in the monic case \cite[Section~3.1.3, Proposition~34 and Lemma~35]{Sw} and, among binary forms with fixed leading coefficient defining maximal orders, the densities of evenly ramified and of squareful forms \cite[Theorems~33 and~41]{Sw}; there the point at infinity must also be tested. Shankar, Siad and Swaminathan computed local densities of maximal binary cubic forms with fixed first and last coefficients \cite[Proposition~A.1]{SSS}. Iverson, Sanjaya and Wang \cite[Section~3.2, Lemmas~3.5--3.7]{ISW} treated polynomials with unit coefficients, and Sanjaya \cite[Lemma~2.8, Propositions~2.9 and~5.5]{San} gave a M\"obius formula over unions of congruence classes and found sufficient blocks of free second digits; even fixing the coefficients of degrees $n-1$ and $n-2$ can change the answer \cite[Theorem~1.2]{San}. Section~\ref{sec:powers} recovers the local tests and densities of \cite{ABZ,Sw} as special cases. The criteria of \cite{ISW,San} are stated in terms of free coefficients, whereas ours uses the joint image of the directions, which need not contain any individual coefficient direction (Proposition~\ref{res:13}).

On the geometric side, squared point ideals occur in the closed-point sieve of Poonen \cite[Lemmas~5.5 and~5.7]{Poonen}, and Corollary~\ref{cor:intro-bertini} gives the factor over the special fibre in the density of regular divisors predicted by his arithmetic Bertini theorem \cite[Theorem~5.1]{Poonen}. Bhargava, Shankar and Wang observe that their theorem on binary forms is an unconditional case of Poonen's \cite{BSW2}. Wang proved an arithmetic Bertini regularity theorem for sections of ample Hermitian line bundles, and his estimate for sections on a second-order thickening \cite[Proposition~4.2]{Wang} is the counterpart of our counts for a fixed line bundle. Those works concern asymptotic densities as the degree grows, whereas we give exact conditional counts at fixed degree, including the effect of the chosen lift of the linear system and of the line bundle itself.

The counts of tables and of mixtures connect with other work on moduli and on $p$-adic integration. The counts of multiplication tables in Section~\ref{sec:tables} are point counts over $A_r$ on the scheme of based algebras studied by Poonen \cite{PoonenMod}, and Lemma~\ref{res:T5} relates them to point counts on Hilbert schemes of points. The rationality in Theorem~\ref{res:M7} is analogous to Denef's rationality theorem \cite{Denef}; for $\mathbb Q_p$ a decision procedure is given by Cohen \cite{Cohen}, and the volumes are computed with the cell decomposition of Cubides Kovacsics and Leenknegt \cite{CL}.

\subsection{Conventions and organization}\label{sec:intro-notation}
All Haar measures are normalized to have mass one on the specified compact groups or cosets. We use completeness of $A$ for Haar laws over $A$, for inverse limits and for results about exact classes. The completion $\widehat A$ has the same quotients $A_r$ as $A$, so probabilities defined by finitely many digits also describe uniform sampling in the finite quotients, without completeness. For test values with finite targets, the free law is the uniform law on the product of the targets. For a \emph{labelled failure set} we retain the names of the closed points at which the test fails. We write $\ind$ for an indicator function, and we condition only on events of positive mass. Prescribing an exact coefficient specifies a law on the remaining coordinates. In enumerations the empty scheme has weight one.

Section~\ref{sec:local} proves Theorems~\ref{res:1} and~\ref{res:1dist} and extends the criterion to embedded cuts. Sections~\ref{sec:orders} and~\ref{sec:tables} treat unrestricted tables, first for curvilinear and then for arbitrary reductions, and Section~\ref{sec:mixtures} studies mixtures of polynomial families. Sections~\ref{sec:embedded}, \ref{sec:systems} and~\ref{sec:bundles} treat embedded lifts, sections of a fixed line bundle and lifts in varying line bundles. Sections~\ref{sec:binary} and~\ref{sec:powers} return to binary forms and prove Corollaries~\ref{cor:monic} and~\ref{cor:binary}.
\section{The local criterion and its variants}\label{sec:local}
This section proves Theorems~\ref{res:1} and~\ref{res:1dist}. It then compares three ways in which a law of lifts can agree with the free law, records how conditional probabilities combine over the possible reductions, and extends the test to finite flat closed subschemes of an ambient scheme.

\begin{proof}[Proof of Theorem~\ref{res:1}]
Because $B$ is integral over $A$, every maximal ideal of $B$ lies over the maximal ideal of $A$. Let $\mathfrak m_x$ be the maximal ideal of $B$ above $\mathfrak n_x$, and put $R\coloneqq B_{\mathfrak m_x}$. The local ring $R$ has dimension one. Indeed, both fibres of $\Spec B\to\Spec A$ are spectra of Artinian rings, so a chain of primes of $R$ contains at most one prime of each fibre; and $R$ does not have dimension zero, because $\pi$ is a nonzerodivisor in its maximal ideal. Killing the class $[\pi]$ in the cotangent space of $R$ gives the cotangent space of $R/\pi R=C_x$. If $r_x=0$, the cotangent space of $R$ therefore has dimension at most one, and it has dimension exactly one because, by Nakayama's lemma, the maximal ideal of the one-dimensional ring $R$ is not equal to its square. If $r_x\ge2$, the cotangent space of $R$ has dimension at least two. For a one-dimensional Noetherian local ring, being regular, being a DVR and being an integrally closed domain are equivalent \cite[Tag~00PD]{Stacks}. This proves the assertions for $r_x=0$ and $r_x\ge2$. For example, the domain $\mathbb Z_{(5)}[i]$ has two closed points, corresponding to the two simple roots of $X^2+1$ modulo $5$, and both pass.

The finite-dimensional algebra $C$ is Artinian. Its radical is nilpotent, so the Chinese remainder theorem, applied to powers of the maximal ideals, gives the decomposition $C=\prod_xC_x$. In $C_x$ we lift a primitive element of $k_x$ through the nilpotent maximal ideal by means of its minimal polynomial over $k$, which is separable: at each square-zero step the derivative is a unit and determines a unique correction. The lifted element generates a coefficient field $k_x\subseteq C_x$. If $r_x=1$, Nakayama's lemma gives a generator $t_x$ of the maximal ideal $\mathfrak n_x$. Up to the nilpotence index $e_x$ of $t_x$, the successive powers of $t_x$ span the successive one-dimensional quotients $\mathfrak n_x^i/\mathfrak n_x^{i+1}$, and this gives the presentation $C_x=k_x[t_x]/(t_x^{e_x})$, with $e_x>1$ because $\mathfrak n_x\ne0$. If $r_x=0$, then $C_x=k_x$ is a field and $e_x=1$.

Suppose now that $r_x=1$. The maximal ideal of $R$ is $(\pi,\widetilde t_x)$, and $\widetilde t_x^{e_x}=\pi y$ for some $y\in B$, because $t_x^{e_x}=0$; by definition $b_x$ is the image of $y$ in $k_x$. If $b_x\ne0$, then $y$ is a unit of $R$, so $\pi\in(\widetilde t_x)$ and the maximal ideal of $R$ is principal. Conversely, if $R$ is a DVR, then $\widetilde t_x$ is a uniformizer of $R$, since its class survives in the cotangent space of $C_x$. The length of $R/\pi R=C_x$ is $e_x$, so $\ord_R(\pi)=e_x$; hence $\widetilde t_x^{e_x}$ is $\pi$ times a unit, and $b_x\ne0$.

The test value does not depend on the lift. Replacing $\widetilde t_x$ by $\widetilde t_x+\pi u$ adds $e_xt_x^{e_x-1}\bar u$ to the component in $C_x$ of $\widetilde t_x^{e_x}/\pi\bmod\pi$, before the projection to $k_x$; this element lies in $\mathfrak n_x$ since $e_x\ge2$, so its image in $k_x$ is zero. Replacing $t_x$ by $ut_x$ for a unit $u$ of $C_x$ multiplies $b_x$ by $u(x)^{e_x}$. Here, and throughout the paper, division by $\pi$ uses the identification of $\pi B/\pi^2B$ with $C$ that holds because $B$ is free; the same identification holds for a free table truncated at any precision at least two. To see that $b_x$ is affine in the second digits, fix module representatives for $\widetilde t_x$. Each coordinate of the power $\widetilde t_x^{e_x}$ is then a polynomial in the structure constants. Write each structure constant as a fixed lift of its first digit plus $\pi$ times its second digit. Modulo $\pi^2$, all terms of degree at least two in the second digits vanish, and the constant term of the resulting expansion is divisible by $\pi$. Dividing by $\pi$ expresses $b_x$ as this constant term divided by $\pi$, which is the affine offset, plus a $k$-linear function of the second digits. These calculations use only the table modulo $\pi^2$, so they prove the invariance and the affine dependence also for truncated tables that are not known to extend to $A$.

We turn to integrality. Suppose that every closed point passes. An element of $B_K=B[1/\pi]$ that is integral over $A$ lies in each $R$, because $R[1/\pi]$ is the fraction field of the DVR $R$. Its class in the $B$-module $B_K/B$ therefore vanishes at every maximal ideal. If the class were nonzero, its annihilator would be contained in a maximal ideal at which the class remains nonzero; hence the class is zero, and $B$ contains every element of $B_K$ integral over $A$. Conversely, suppose that $B$ contains every such element. Then $B_K$ has no nonzero nilpotent $y$: all the elements $\pi^{-a}y$ would be integral, whereas some coordinate of $\pi^{-a}y$ in an $A$-basis of $B$ has negative valuation once $a$ is large. Thus $B_K$ is a product of fields. Its idempotents are integral, so they lie in $B$ and split $B$ into a product of domains, each integrally closed in its fraction field by transitivity of integrality. Localizations of integrally closed domains are integrally closed (clear denominators in a monic relation), so the local rings of $B$ at its maximal ideals are DVRs. Since localizations of regular local rings are regular \cite[Tag~0AFS]{Stacks}, passage at every closed point is equivalent to regularity of $B$ at all of its primes. Finally, an element of $B_K$ integral over $A$ generates a finite overorder of $B$, and every finite overorder consists of integral elements; this proves the assertion about maximality. When $K$ has characteristic zero, every finite field extension of $K$ is separable, so a good algebra has étale generic fibre. In characteristic $p$ this fails: the relation $W^p-\pi$ over $\mathbb F_p[[\pi]]$ passes, but its derivative is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{res:1dist}]
For every failure set we have
\[
  \prod_{x\in\failset}z_x=\prod_{x\in\forced}z_x
  \prod_{x\in J}\big(1+(z_x-1)\ind_{b_x=0}\big).
\]
Expanding the product over $J$ and taking conditional expectations gives \eqref{eq:1}. For an affine image $b=b_*+Lh$, the preimage of $0$ under the projection to $S$ is empty unless $-b_{*,S}\in\im L_S$; when it is nonempty it is a coset of $\ker L_S$, of relative size $q^{-\rank L_S}$. This gives \eqref{eq:2}, and the same argument counts uniform cosets of additive subgroups. For merely additive maps the size of the image need not be a power of $q$: the map $u\mapsto u^2+u$ on $\mathbb F_4$ has kernel and image of size two.
\end{proof}

Passage does not determine the order. At an odd prime $p$ the two polynomials $X^2-p^{2a}$, $a=1,2$, agree modulo $p^2$. Evaluation at the roots embeds the two orders in $\mathbb Z_p^2$ with determinants $\pm2p^a$, so their indices differ, even though both generic algebras are split.

\subsection{Three comparisons of probability laws}
We compare three properties of a law of test values: the probability of avoiding all zeros, the distribution of the set of zeros, and the distribution of the values themselves. A target of dimension zero gives a deterministic failure, and we include such points in $\forced$.

\begin{lemma}\label{res:2}
Fix a reduction and omit the deterministic factors. Put $N_x\coloneqq |E_x|$ and $P_*\coloneqq \prod_{x\in J}(1-N_x^{-1})$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The probability of passage at all variable points equals $P_*$ if and only if
\[
\sum_{S\subseteq J}(-1)^{|S|}\left(c(S)-\prod_{x\in S}N_x^{-1}\right)=0.
\]
\item The failures are independent with respective probabilities $N_x^{-1}$ if and only if every difference $c(S)-\prod_{x\in S}N_x^{-1}$ in this sum vanishes.
\item The probability of passage equals $P_*$ after every translation of $b$ by an element of $\prod_xE_x$ if and only if the pushforward of the law of $b$ is uniform on $\prod_xE_x$.
\end{enumerate}
For a single uniform affine image of an additive map, the three conditions are equivalent to each other and to surjectivity onto $\prod_xE_x$.
\end{lemma}

\begin{proof}
Setting all variables $z_x$ equal to zero in \eqref{eq:1} gives (i); comparing all coefficients of \eqref{eq:1} gives (ii). For (iii), index the tests $b_x\ne a_x$ by the translations $a\in\prod_xE_x$. The vector of passing probabilities is obtained from the probability vector of $b$ by the tensor product of the matrices $\mathbf J_{N_x}-I$, where $\mathbf J_N$ is the all-ones matrix of size $N$; these matrices are invertible, with inverses $\mathbf J_{N_x}/(N_x-1)-I$. The uniform vector gives the constant output $P_*$, and invertibility gives the converse. Surjectivity of a uniform affine image makes $b$ uniform, which implies all three conditions, and each of them implies (i). Conversely, $P_*$ has reduced denominator $\prod_xN_x$, because each $N_x$ is a power of $p$ greater than one and is therefore prime to every $N_y-1$. For a uniform image the denominator of the probability of passage divides the size of the image, so (i) forces the image to be all of $\prod_xE_x$. The same argument shows that any list of equally weighted values realizing the fraction $P_*$ has length divisible by $\prod_xN_x$.
\end{proof}

The three conditions are distinct. At two rational repeated points, the uniform laws on the pairs $(a,a)$ and on the pairs $(a,a+1)$ have the same marginals, but their probabilities of passage are $1-1/q$ and $1-2/q$. Over $\mathbb F_2$, masses $1/4$ and $3/4$ on $(1,1)$ and $(0,0)$ give the free scalar probability but not the free failure pattern. Over $\mathbb F_3$, masses $1/3,2/3,0$ on $0,1,2$ give the free pattern but not the uniform law. For mixtures of affine images there is no scalar converse in general.

\subsection{Averaging over the reduction}
Laws on all lifts are averages of the conditional laws given the reduction. Let $h$ range over the possible reductions, with masses $\lambda(h)$, and put $\lambda(\mathcal A)\coloneqq\sum_{h\in\mathcal A}\lambda(h)$ for a set $\mathcal A$ of reductions. For $\lambda(h)>0$ let $P(h)$ be the conditional probability of passage, obtained by setting all $z_x=0$ in \eqref{eq:1} with the deterministic tests included. Summing over the supported reductions gives the joint mass and both conditional probabilities:
\begin{equation}\label{eq:averaging}
\begin{aligned}
\mathsf{P}_{\mathcal A}&\coloneqq\sum_{h\in\mathcal A}\lambda(h)P(h)=\Pr(\pass\cap\mathcal A),\\
\Pr(\pass\mid\mathcal A)&=\frac{\mathsf{P}_{\mathcal A}}{\lambda(\mathcal A)},\qquad
\Pr(\mathcal A\mid\pass)=\frac{\mathsf{P}_{\mathcal A}}{\mathsf{P}_{\mathrm{all}}},
\end{aligned}
\end{equation}
where $\mathsf{P}_{\mathrm{all}}$ is the total probability of passage. A superscript $*$ denotes the corresponding quantity under independent uniform test values. With the first-digit weights fixed, the joint mass and the forward conditional probability agree with their free values exactly when the weighted differences $\lambda(h)(P(h)-P^*(h))$ sum to zero over $\mathcal A$. When the totals are positive, the reverse conditional probabilities agree if and only if $\mathsf{P}_{\mathcal A}=(\mathsf{P}_{\mathrm{all}}/\mathsf{P}_{\mathrm{all}}^*)\mathsf{P}_{\mathcal A}^*$. Restricting to an event of positive probability means renormalizing the law; fixing an exact Haar coefficient specifies a new law on the remaining coordinates.

For a polynomial map $\Phi$ of $s$ independent Haar inputs, each parameter residue $a\in k^s$ has weight $q^{-s}$. Choose a lift $\tilde a$ and a reference lift $F_*$ of $\bar\Phi(a)$. Expansion modulo $\pi^2$ shows that for the input $\tilde a+\pi u$ the second digit of the output is
\begin{equation}\label{eq:derivative}
\overline{\frac{\Phi(\tilde a+\pi u)-F_*}{\pi}}
=\overline{\frac{\Phi(\tilde a)-F_*}{\pi}}+\dd\bar\Phi_a(\bar u),\qquad \bar u\text{ uniform in }k^s.
\end{equation}
We average these affine laws over the parameter residues, including residues with the same output. Constraints on later digits enter \eqref{eq:1} only through the probabilities they induce. Singleton tests suffice for comparisons on every set of reductions, by summation: joint or forward agreement on all such sets means $P(h)=P^*(h)$ on all supported reductions, and reverse agreement means $P(h)=cP^*(h)$ on them for one constant $c>0$. Given the reduction, \eqref{eq:1} shows that the variable failure set is exactly $I\subseteq J$ with probability
\[
 \sum_{S\subseteq J\setminus I}(-1)^{|S|}c(I\cup S).
\]

\subsection{Equations in an ambient scheme}
For a finite flat closed subscheme of an ambient scheme, the missing cotangent direction can be computed before passing to the quotient. A \emph{cut} is a closed subscheme, specified locally by its ideal. By Nakayama's lemma \cite[Tag~00DV]{Stacks}, lifts of generators of a finite module over a local ring modulo its maximal ideal generate the module. In a Noetherian local ring the maximal ideal is finitely generated, so its minimal number of generators is the dimension of the cotangent space. All changes of equations below take place within the indicated finite flat family.

\begin{lemma}\label{res:3}
Let $x$ be a special point of an actual finite flat cut of a Noetherian ambient scheme, and let $V$ be the ambient cotangent space at $x$, over $k_x$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose the base is a DVR. If $[\pi]=0$ in $V$, the cut is regular at $x$ exactly when $r_x=1$. Otherwise complete $[\pi]$ to a basis of $V$ by $l$ further vectors, and write the classes of the $m$ local equations, which may be redundant, as the rows of a matrix $(\mathbf{v},H)$, where $\mathbf{v}\in k_x^m$ is the column of coefficients of $[\pi]$ and $H$ has size $m\times l$. Put $s\coloneqq\rank H$. The point passes if $s=l$ and fails if $s<l-1$. If $s=l-1$, the point fails exactly when the class of $\mathbf{v}$ in $k_x^m/\im H$ vanishes. Adding $\pi h_i$ to the $i$th equation for each $i$ changes $\mathbf{v}$ by $(h_i(x))_{i=1}^m$.
\item Suppose that the ambient local ring $H'$ is flat over the DVR $A$. Let $H_0\coloneqq H'/\pi H'$, let $\mathfrak p$ be its maximal ideal, and let $I\subset H_0$ be the ideal of the special cut. If $r_x=1$ and $[\pi]\ne0$, the variable test of \textup{(i)} is the vanishing of a functional on
\[
U\coloneqq \ker(I/\mathfrak p I\longrightarrow\mathfrak p/\mathfrak p^2),
\]
which does not depend on the chosen equations. Its change from one lift to another is the restriction to $U$ of the residue of their difference in $\Hom_{H_0}(I,H_0/I)$.
\item Suppose the base is a Noetherian regular local ring of dimension $a\ge1$ with finite residue field, and consider finite flat cuts with fixed special fibre whose $m$ local equations change by combinations of the base parameters. Let $P\subset V$ be the span of the classes of the parameters and put $b\coloneqq\dim V$. The map $k_x^m\to V/P$ sending the standard basis to the projected equation classes has rank $s$ and kernel $U'$. The full equation map on $U'$ is an affine function of the correction values with values in the matrices $D_x:U'\to P$. The cut is regular if and only if, at every $x$,
\[
\rank D_x=b-a-s.
\]
For a smooth relative $h$-fold cut by $h$ equations, with jointly independent uniform $D_x$, the probability of regularity is $\prod_x\prod_{j=0}^{r_x-1}(1-Q_x^{j-a})$, which is zero if some $r_x>a$.
\end{enumerate}
\end{lemma}

\begin{proof}
The cotangent space of the cut at $x$ is the quotient of $V$ by the span of the equation classes, and the cut is regular at $x$ exactly when the dimension of this quotient equals the local dimension of the cut. That local dimension is $a$, where $a=1$ for a DVR. Indeed, primes of the cut in one fibre are incomparable, because the fibres are Artinian; and a chain of primes of the base lifts to a chain descending from $x$ by flatness. Here each localized flat local homomorphism is faithfully flat, since proper ideals extend to proper ideals and flatness preserves inclusions of cyclic modules, so every residue field of the base has nonempty fibre. In the situation of (iii), the span of the equation classes has dimension $s+\rank D_x$, which gives the matrix test. For (i), if $[\pi]=0$, the cotangent space of the quotient is already the special one. Otherwise the quotient has cotangent dimension $1+l-\rank [H\ \mathbf{v}]$, and the projected equation map has matrix $H^{\mathsf t}$, of rank $s$. If $s=l$, the cotangent dimension is one, because dimension zero is impossible. If $s<l-1$, the extra column raises the rank by at most one, so the cotangent dimension is at least two. If $s=l-1$, the last column raises the rank exactly when $\mathbf v$ lies outside $\im H$. Changing the lifts of the horizontal basis vectors adds to $\mathbf v$ a vector in $\im H$, whereas adding $\pi h_i$ to the $i$th equation contributes $h_i(x)[\pi]$.

For correlated affine matrices in (iii), we compute $\Pr(D_xW_x=0\ \forall x)$ for all tuples of subspaces $W_x\subset U'_x$ by \eqref{eq:2}, applied to the joint restricted map. For a tuple $(W_x)_x$ this probability is the sum of the probabilities of the exact kernel tuples $(K_x)_x$ with $K_x\supseteq W_x$ for every $x$. Subtracting the strictly larger tuples, in decreasing order of total dimension, determines the probability of each exact kernel tuple, and the rank test specifies which of them to add. In smooth local coordinates we have $b=a+h$, $\dim P=a$ and $s=h-r_x$, because independent Jacobian rows eliminate the extra ambient variables and the residue field extensions are separable. Thus $\dim U'=r_x$, the test asks that $D_x$ be injective, and choosing its columns one at a time gives the stated product. In higher dimension the property tested is regularity. It suffices to check it at the maximal ideals, because the finite algebra is Noetherian and localizations of regular local rings at primes are regular \cite[Tag~0AFS]{Stacks}.

It remains to justify the dimension statements in the smooth case. Write $(A',\mathfrak m_{A'})$ for the regular local base. To see that the $a$ parameter classes are independent in $V$, lift the point in a Jacobian chart to $(A'/\mathfrak m_{A'}^2)[T]/(g)$, where $g$ lifts a monic defining polynomial of $k_x/k$. The maximal ideal of this ring has square zero and, by freeness, has the images of the parameters as a $k_x$-basis. The projected special cotangent space has dimension $h$. Indeed, the maps from the special local ring to $k_x[\epsilon]/(\epsilon^2)$ lifting the given point have $h$ free corrections, by the invertible Jacobian minor, and they are identified with the dual of the cotangent space through the unique separable coefficient field modulo the square of the maximal ideal. This proves the dimension statements without any equicharacteristic assumption on the base.

For (ii), let $I'$ be the ideal of the cut in $H'/\pi^2$. Flatness gives $I'\cap(\pi)=\pi I'$: if $\pi u$ vanishes in the quotient, then $u$ is divisible by $\pi$ there. Hence lifting $f\in I$ to $j\in I'$ gives a well-defined cotangent class, which is linear on $I/\mathfrak p I$. On $U$ this class lies on the line spanned by $[\pi]$, and its coefficient is the functional. The functional is nonzero exactly when the line dies in the cut, which is the passing case. For two lifts write $j-j_0=\pi u$. The class of $u$ in $H_0/I$ is independent of the choices, by the intersection identity and $\Ann_{H'/\pi^2}(\pi)=(\pi)$. It is $H_0$-linear in $f$, and it changes the functional as claimed. In computing ranks or masses, only the differences that are actually sampled may be used.
\end{proof}

The hypothesis that the cut is an actual finite flat lift is necessary. On $X=\Spec \mathbb Z_3[u,t]/(u^2-18)$, which is flat over $\mathbb Z_3$ by monic division, the ideal $(u,t)$ of the special fibre at the origin is not Cartier: it has two independent generators modulo its square. The same equations give a cut of rank one modulo $9$, but no lift of rank one of that point exists modulo $27$. Indeed, in any free unital algebra of rank one the unit is a basis, by reduction and Nakayama's lemma, so $u=3a$ would give $a^2\equiv2\pmod 3$.
\section{The distribution of orders with curvilinear reduction}\label{sec:orders}
This section counts all tables over a fixed curvilinear algebra and compares the resulting
distribution with the one induced by polynomial parameters. A \emph{frame} is an
isomorphism of the underlying free modules. Unless otherwise stated, a frame between lifts induces the prescribed identification on reduction. An
\emph{unbased class} is an isomorphism class of algebras without a specified basis. A
\emph{residual identification} is an isomorphism of the reduction with a specified $k$-algebra $C$.
In a \emph{labelled order class} we retain the full residual identification: under the two
identifications, a labelled isomorphism must induce the identity on the entire algebra $C$.

Fix a based curvilinear algebra $C=\prod_x k_x[t_x]/t_x^{e_x}$ of rank $n=\sum_x d_xe_x$. For each $x$ let $A^{(x)}$ be the
unramified coefficient ring over $\widehat A$ with residue field $k_x$. It is obtained by
adjoining a root of a monic lift of a primitive separable residue polynomial. It is finite free over $\widehat A$ with
$A^{(x)}/\pi A^{(x)}=k_x$, so it is local with maximal ideal generated by $\pi$ and therefore a DVR.

\begin{theorem}\label{res:4}
Let $r\ge1$, and for each $x$ put
\[
P_x(W)\coloneqq W^{e_x}+\sum_{j<e_x}a_{xj}W^j,\qquad a_{xj}\in\pi A^{(x)}.
\]
There are $q^{(r-1)n^2}$ multiplication-and-unit tables over $A_r$ lifting the fixed table of $C$,
and the uniform probabilities on these sets are compatible with reduction. Forgetting bases but
retaining the residual identification, a uniform table has the law of the product of the
algebras presented by the relations $P_x$ over $A^{(x)}/\pi^r$, with independent uniform lower
coefficients in the indicated ideals modulo $\pi^r$. When $C=k[X]/(h)$ with $h$ monic, uniform
monic lifts of $h$ give the same law. For $r\ge2$ the passing fraction is
$\prod_{e_x>1}(1-Q_x^{-1})$, and given passage the simple factors are unramified while the
repeated ones are independent uniform Eisenstein relations. Over complete $A$ all these statements
hold in the inverse limit, with Haar distributed coefficients.
\end{theorem}

\begin{proof}
Let $I$ be a square-zero ideal and let $y$ be a root
modulo $I$ of a polynomial $f$ whose derivative at $y$ is a unit. For $\delta\in I$ we have
$f(y+\delta)=f(y)+f'(y)\delta$, so the unique root lifting $y$ is obtained by subtracting the error
$f(y)$ divided by the derivative.
Successive application to the powers of $\pi$ gives the same assertion at finite precision, and
in the limit over a complete algebra. The residual idempotents of $C$
are simple roots of $T^2-T$, since the derivative $2T-1$ squares to one at an idempotent, so they
lift uniquely. Products and sums of the lifts are idempotents, so uniqueness gives orthogonality and sum one. Likewise each
coefficient map $A^{(x)}/\pi^r\to B$ into the summand indexed by $x$ is determined by a root of the
defining polynomial of $A^{(x)}$, which lifts uniquely from $C_x$.

In the summand indexed by $x$ choose a lift $\widetilde{t}_x$ of $t_x$, which is a lift of zero
when $e_x=1$. Each summand is projective over the local ring $A_r$, hence free. The powers of
$\widetilde{t}_x$ through degree $e_x-1$, multiplied by a basis of the coefficient ring, lift a
residual basis and therefore form a basis by Nakayama's lemma. Expressing the next power
$\widetilde{t}_x^{e_x}$ in this basis gives a unique relation $P_x(\widetilde t_x)=0$, and its
lower coefficients lie in $\pi A^{(x)}$ because $t_x^{e_x}=0$. For $r\ge2$ and $e_x>1$ the test value is therefore
$b_x=-\overline{a_{x0}/\pi}$.

For each table there are $q^{(r-1)d_xe_x}$ choices of $\widetilde{t}_x$ in its summand, since
the summand is free of rank $d_xe_x$, hence $q^{(r-1)n}$ choices of the tuple. A table together
with a tuple determines the relation array and a module identification from the product of the
presented algebras to the based module, sending each $W$ to $\widetilde{t}_x$ in its summand. This
identification is unique because the coefficient maps are fixed and the indicated powers form
bases. Conversely, transport along any module identification lifting the prescribed residual
identification recovers a table and a tuple from an array. There are $q^{(r-1)n}$ arrays and
$q^{(r-1)n^2}$ identifications, since every lift of an invertible residual matrix is invertible.
Dividing the number of pairs by the number of tuples per table gives the count. Uniform arrays
and identifications therefore give uniform tables, compatibly with reduction, and the labelled
class of the table is that of the presented product. When $C=k[X]/(h)$, a single lift of
$X\bmod h$ in the whole algebra has $q^{(r-1)n}$ choices. Its powers form a basis, so the same
count applies with the monic lifts of $h$ in place of the arrays.

For $r\ge2$ the simple factors always pass, and by Theorem~\ref{res:1} passage imposes exactly
$\overline{a_{x0}/\pi}\ne0$ on each repeated factor. These digits are independent and uniform in
the fields $k_x$, which gives the passing fraction. The conditional law of the coefficients is the stated Eisenstein law. Over
complete $A$ the compatible uniform laws define the Haar measures in the inverse limit.
\end{proof}

For a finite free $A$-algebra $B$, let $D(B)$ be the valuation
of $\det(\Tr_{B/A}(b_i b_j))$ in any basis $(b_i)$, where the trace is that of multiplication.

\begin{proposition}\label{res:c03:mass}
Let $\mathcal T$ be an isomorphism-invariant test at precision $s\ge1$, and let $P_C(\mathcal T)$ be
the probability that a uniform table over $A_s$ lifting the fixed table of $C$ satisfies $\mathcal T$.
Then
\begin{equation}\label{eq:3}
\sum_{[B]}\frac{q^{-D(B)}}{|\Aut_A B|}
=\frac{P_C(\mathcal T)}{|\Aut_k C|}
=\sum_{[B_s]}\frac1{|\Aut_{A_s} B_s|}.
\end{equation}
Both sums impose the test $\mathcal T$ and reduction isomorphic to $C$. The right sum ranges over
finite free algebras over $A_s$. The left equality assumes that $A$ is complete, and its sum ranges
over finite free $A$-orders with étale generic fiber. Moreover, over complete $A$ and for
$r>2D(B)$, the isomorphisms from $B/\pi^r$ to $B'/\pi^r$, for any other finite free $A$-algebra $B'$,
fall into classes of agreement modulo $\pi^{r-D(B)}$, and each class consists of $q^{D(B)}$
isomorphisms agreeing with one exact isomorphism $B\to B'$. In the complete good law of
Theorem~\ref{res:4} the independent contributions to $D$ are
\[
d_x\min_{1\le j\le e_x}\{e_xv(ja_{xj})+j-1\},\quad a_{x,e_x}=1,\quad v(0)=\infty,
\]
with $\Pr(v(a_{xj})\ge u)=Q_x^{1-u}$ for $1\le j<e_x$ and integers $u\ge1$.
\end{proposition}

\begin{proof}
The group of changes of basis over $A_s$ reducing to automorphisms of $C$ has size
$q^{(s-1)n^2}|\Aut_k C|$. Its orbits on the tables lifting the fixed table are the
isomorphism classes with reduction isomorphic to $C$, and stabilizers are automorphism groups, so
orbit-stabilizer and the count of Theorem~\ref{res:4} give the right equality of \eqref{eq:3}.

Assume now that $A$ is complete and put $D\coloneqq D(B)$ for the rest of the proof. Let $B$ be
generically étale and $r>2D$. Any isomorphism from $B/\pi^r$ to $B'/\pi^r$ fixes a matching of the
factors and residue maps, hence the coefficient maps by the uniqueness in the proof of
Theorem~\ref{res:4}. It therefore amounts to a tuple of solutions $P_x(y_x)=0$ modulo $\pi^r$ in the
corresponding factors of $B'$ that is invertible on reduction as an algebra map. In module
coordinates the Jacobian of these equations is block multiplication by $P_x'(y_x)$, and modulo
$\pi^r$ it is conjugate to the corresponding operators on the source.

The source determinant has valuation $D$. Indeed, over a splitting field the trace determinant is
the square of the evaluation determinant, which up to sign factors into the determinants of
the coefficient embeddings, raised to the powers $e_x$, and one Vandermonde determinant for each
coefficient embedding. The squared coefficient determinants are units because the residual trace
pairing is separable. The squared Vandermonde determinants are, up to sign, the products of the
derivative values at all roots, which is exactly the determinant of multiplication by the
derivative. Since $r>D$, the lifted Jacobian also has determinant of valuation $D$.

Suppose that the error lies in $\pi^m$ with $m>2D$. The adjugate gives a Newton correction in
$\pi^{m-D}$, which leaves an error in $\pi^{2(m-D)}$ and preserves the determinant valuation because
$m-D>D$. Since $2(m-D)>m$, iteration converges to an exact solution, which is invertible because it
has the same reduction. Two exact solutions first differing at valuation $l>D$ would by subtraction have difference in
$\pi^{2l-D}$, which is impossible. An exact and an approximate
algebra map agree modulo $\pi^{r-D}$ precisely when their values on the chosen generators agree to
that precision, since the coefficient maps are fixed. At an exact solution an increment in
$\pi^{r-D}$ changes the equations by the Jacobian applied to it modulo $\pi^{2(r-D)}$, so it gives a
solution modulo $\pi^r$ exactly when it solves the linear system modulo $\pi^r$. In Smith normal form
write the diagonal entries as $\pi^{a_i}$ up to units, where $a_i\ge0$ and $\sum_i a_i=D$. Modulo
$\pi^r$ the $i$th coordinate of a kernel vector must lie in $\pi^{r-a_i} A_r$. Hence every kernel
vector lies in the prescribed increments, and their number is $\prod_i q^{a_i}=q^D$. This proves the
partition. The exact automorphism group is finite by its action on the generic embeddings.
Counting the transported tables of $B/\pi^r$ by orbit-stabilizer now shows that the exact class of
$B$ has probability $|\Aut_k C|q^{-D}/|\Aut_A B|$.

These classes are countable, since each is a cylinder, and they have total mass one. Indeed, for
each $x$ choose $e_x$ distinct elements of $\pi A^{(x)}$ as roots of $P_x$. The resulting monic
polynomial has all lower coefficients in $\pi A^{(x)}$ and nonzero discriminant, so the
discriminant is a nonzero polynomial in those coefficients. Its zero set in any product of open
balls has Haar measure zero. To see this, regard it as a polynomial in the last variable. Outside
the common zero set of its coefficients, which has measure zero by induction, each fiber is finite,
and the assertion follows by Fubini's theorem. This also gives an étale-generic lift over the completion of every finite curvilinear table.
Summing the class probabilities over the classes satisfying $\mathcal T$ gives
$P_C(\mathcal T)$, and dividing by $|\Aut_k C|$ proves the left equality of \eqref{eq:3}.

By the determinant computation above, $D$ is the sum of the determinant valuations of the
multiplications by $P_x'(\widetilde t_x)$. In a good repeated factor the root is a uniformizer, so the terms of the derivative have the
displayed valuations, and all finite ones are distinct modulo $e_x$. Multiplication by a
uniformizer has determinant valuation $d_x$, since its cokernel is $k_x$, so the determinant
valuation of multiplication by an element of order $a$ is $a d_x$. In the inseparable case the
derivative and the trace determinant both vanish, by the root formula with multiplicities. This
proves the minimum formula, with infinite valuation allowed, and a degree-one relation contributes
zero. The tails follow by counting digits of the independent nonconstant coefficients.
\end{proof}

\subsection{Polynomial parameters in a residue ball}
Theorem~\ref{res:5} determines when a family of orders with polynomial parameters in one
residue ball has the unrestricted distribution of Theorem~\ref{res:4}. Testing regularity uses just the constant coefficient of each repeated relation, by the
proof of Theorem~\ref{res:4}. For the distribution of the order itself we retain the
divided power in $C_x$ before projecting to $k_x$. Changing the lift of the fixed residual generator
$t_x$ from $\widetilde{t}_x$ to $\widetilde{t}_x+\pi u$ adds $e_xt_x^{e_x-1}\bar u$ in $C_x$, and as
$u$ varies these changes fill the ideal $(e_xt_x^{e_x-1})$. The space of classes independent of the
chosen lifts is therefore
\begin{equation}\label{eq:relation-space}
 \relsp\coloneqq\bigoplus_x C_x/(e_xt_x^{e_x-1}).
\end{equation}
The zero class in \eqref{eq:relation-space} is represented at level two by
\[
B^0_2\coloneqq\prod_x(A^{(x)}/\pi^2)[W]/(W^{e_x}).
\]
The second digits of the family must span $\relsp$ by variation. The probability of the single
isomorphism class $B^0_2$ modulo $\pi^2$ detects necessity, and for sufficiency varying the module
basis supplies precisely the directions lost in the quotient.

\begin{theorem}\label{res:5}
Over complete $A$, on a fixed based module suppose that the multiplication and unit are
polynomial over $A$ in independent Haar inputs in one ball $u_*+\pi A^m$, with fixed curvilinear
reduction $C$. For $e_x>1$ fix module lifts $\widetilde{t}_x$ of the residual generators $t_x$,
viewed in $C$ as elements supported on their factors. On inputs $u_*+\pi u$, vary $\bar u\in k^m$. Form $(\widetilde{t}_x^{e_x}/\pi\bmod\pi)_x$,
project each entry first to its factor $C_x$ and then to the quotient in
\eqref{eq:relation-space}, and use zero for $e_x=1$. Here division is the identification
$\pi B/\pi^2 B\simeq C$ of Theorem~\ref{res:1}: one forms the power modulo $\pi^2$ and divides once.
The result is an affine function of $\bar u$; let $L$ be its linear part, with values in $\relsp$.
The field-valued test values of Theorem~\ref{res:1} are obtained by a further residue projection on
the repeated factors. Then $L$ is surjective if and only if the family agrees with the unbased law
of Theorem~\ref{res:4} at every precision. Equivalently, the two laws agree at precision two, or
just assign equal probability to $B^0_2$. Under these conditions the all-precision equality also
holds retaining the residual identification. For a polynomial family of monics above $h$ the
condition is that the coefficient variations span $k[X]/(h,h')$. In particular, if $h'\ne0$, it
suffices to fix the next-to-leading coefficient and leave all lower ones free in their balls.
\end{theorem}

\begin{proof}
Write $\tang$ for the space of variations of multiplication and unit satisfying the linearized
algebra axioms at $C$. Expanding the axioms after adding corrections in $\pi^r$ shows that the extensions
of any level-$r$ table to level $r+1$ form an affine space under $\tang$. By
Theorem~\ref{res:4} these extensions exist and their number does not depend on the table, so
$\dim_k \tang=n^2$. The divided powers define a linear projection $\tang\to \relsp$, which is onto:
vary the relation coefficients at precision two while carrying the standard generators for $e_x>1$
to the fixed module lifts, which is possible because these lifts are independent on reduction.
Infinitesimal changes of frame lie in its kernel, because the derivative of $W^{e_x}$ is
$e_xW^{e_x-1}$. The linear map $\End_k C\to\tang$ induced by changes of frame sends $\varepsilon$
to the variation
\[
 (y,z)\longmapsto (\varepsilon y)z+y(\varepsilon z)-\varepsilon(yz),\qquad 1\longmapsto -\varepsilon(1)
\]
of multiplication and of the unit, respectively. Its kernel consists of the derivations, since the
equations for $1+\pi \varepsilon$ to preserve the table modulo $\pi^2$ are $\varepsilon(1)=0$ and
$\varepsilon(yz)=y\varepsilon(z)+\varepsilon(y)z$. For an idempotent $c$ we have
$(2c-1)\varepsilon(c)=0$ and $(2c-1)^2=1$, and differentiating a separable defining equation gives
zero on its root. Thus derivations kill idempotents and coefficient fields and send $t_x$
arbitrarily into $\Ann_{C_x}(e_xt_x^{e_x-1})$. By rank-nullity for multiplication by
$e_xt_x^{e_x-1}$, the derivations have total dimension $\dim_k \relsp$. Hence the infinitesimal
frame changes fill precisely the kernel of $\tang\to \relsp$.

For sufficiency transport the family by an independent uniform matrix in $1+\pi\Mat_n(A)$. Given
the previous digits of the parameters and of the matrix, the fresh digits are independent and
uniform. Their linear part is the same at every step, since the polynomial functions have fixed
residue inputs and $(1+\pi^r \varepsilon)^{-1}\equiv1-\pi^r\varepsilon\pmod{\pi^{r+1}}$. If $L$ is
onto, the parameter variations therefore fill $\tang$ modulo the kernel of $\tang\to\relsp$, and
the frame changes fill that kernel. The next table is then uniform among extensions, and induction gives the free law. The matrix reduces to the identity on $C$, so the equality holds for
labelled order classes.

For monics choose a lift $\widetilde{X}$ of $X\bmod h$ as in Theorem~\ref{res:4} and fix a monic
lift $h_*$ of $h$. If $F$ is the monic relation of $\widetilde{X}$, then
$h_*(\widetilde{X})=(h_*-F)(\widetilde{X})$. Thus the variation of
$h_*(\widetilde{X})/\pi\bmod\pi$ is minus the coefficient variation in $C$, while changing the chosen
lift by $\pi u$ adds $h'\bar u$ to the divided value. Equivalently, this quotient map on $\tang$ is
onto $C/(h')$ with the same kernel of frame changes. Indeed its target has dimension $\dim \relsp$,
because $k$ is perfect and on a primary factor $P^e$ the derivative has order $e-1$ if $p\nmid e$
and at least $e$ otherwise. This gives the spanning test. If $h'\ne0$ the quotient has dimension
at most $n-1$, and it is spanned by the powers through $n-2$.

For necessity consider the unbased class of $B^0_2=\prod_x(A^{(x)}/\pi^2)[W]/W^{e_x}$. By the
calculation in the proof of Theorem~\ref{res:1}, changing a lift $\widetilde{t}_x$ by $\pi u$
preserves the class of the divided power in $C_x/(e_xt_x^{e_x-1})$, and in each lifted idempotent
summand the possible changes before taking the quotient fill the ideal $(e_xt_x^{e_x-1})$. Thus the
vector in $\relsp$ vanishes exactly when one can choose generator lifts whose $e_x$th powers vanish
modulo $\pi^2$ in their respective summands. The powers of these lifts through degree $e_x-1$ still
form bases over the coefficient rings, which gives an isomorphism with $B^0_2$. Conversely, under
any residual identification with the reduction of $B^0_2$, the local factors are permuted, the
coefficient fields correspond because the roots of $X^{Q_x}-X$ lift uniquely through nilpotents,
and for $e_x>1$ a nilpotent generator maps to a polynomial with zero constant term and invertible
linear term. Such a polynomial lifts with zero constant term, hence has vanishing $e_x$th power. For
$e_x=1$ take zero, and the target is zero. Thus simultaneous vanishing is equivalent to membership
in this single unbased class, which does not depend on the generator lifts or the residual
identification, so we may compute its probability using the independent relation arrays of
Theorem~\ref{res:4}. In each repeated factor the divided power is
\[
 -\sum_{j<e_x}\overline{a_{xj}/\pi}\,t_x^j\in C_x.
\]
These elements are independent and uniform, so their joint projection
is uniform on $\relsp$ and the free probability of the split class is $q^{-\dim_k\relsp}$. In one
ball its probability is zero or $q^{-\rank L}$ by \eqref{eq:2} of Theorem~\ref{res:1dist}, so
equality forces full rank.
\end{proof}

The necessity argument uses only one uniform affine image at level two, and it applies also to an
additive image by comparing cardinalities. Sufficiency at higher levels uses the polynomial Haar
ball. The obstruction to passing is the projection to the residue fields of the repeated factors,
rather than the whole of $\relsp$.

Equality of unbased laws does not preserve labels when factors repeat. For two identical
$k[t]/t^2$ factors, sample the free relations of Theorem~\ref{res:4} and interchange them, in the
fixed product coordinates, whenever only the second fails. This keeps every unbased class but places
every singleton failure at the first label. Conversely, the full labelled failure law does not
determine the unbased law. Over $\mathbb Z_2$ above $X^2$, compare $X^2+aX+c$ with $a,c$ independent
Haar in $2\mathbb Z_2$ to the family with $a=0$ and $c$ unchanged. Both pass if and only if
$v(c)=1$. On success, however, $v(a^2-4c)=3$ in the latter law, whereas in the former it equals $2$
with probability $1/2$, namely when $v(a)=1$. The discriminant of the basis $1,X$ is $a^2-4c$ by the trace matrix, and valuation is invariant
under basis change. For odd
residue characteristic above $X^2$, in contrast, completing the square replaces $c$ by $c-a^2/4$,
which is still uniform on $\pi A$ given $a\in\pi A$.

Matching every second digit does not suffice without a lifting hypothesis. Over $\mathbb Z_2$ above
$X^2$, choose one actual representative for each level-two table and sample these representatives
uniformly. This has finite support, whereas in the free law the conditions $v(c)=j$ and
$2v(a)>j+2$ give arbitrarily large finite discriminant valuations $j+2$ on sets of positive measure.

\subsection{Mass by rank and local type}
Summing \eqref{eq:3} over all curvilinear reductions gives the masses of orders by rank and
local type. For each pair $(d,e)$ we use variables $u_{de}$ and $v_{de}$ to
record, respectively, a passing and a failing factor of residue degree $d$ and length $e$. Each
class carries the product of its local weights.

\begin{corollary}\label{res:6}
In \eqref{eq:3}, taken at precision $s\ge2$ for the finite count, sum over the curvilinear residual
classes in all ranks, with variable $T$ for the rank and the passing and failing variables
$u_{de},v_{de}$ for the local types $(d,e)$. The resulting mass is
\[
\exp\sum_{d,e\ge1}\frac{T^{de}}{d q^{d(e-1)}}\left(u_{de}+\ind_{e>1}\frac{v_{de}}{q^d-1}\right).
\]
For good algebras alone and without variables this is $\prod_{e\ge1}(1-T^e/q^{e-1})^{-1}$, and it
omits no good reduction type. The exact sum includes, by definition, only étale-generic classes.
Classes with nonétale generic fiber can exist, but they have measure zero.
\end{corollary}

\begin{proof}
The local automorphism counts are $d$ for $e=1$ and $d(q^d-1)q^{d(e-2)}$ otherwise, given by the
$d$ field automorphisms and arbitrary substitutions with nonzero linear coefficient. Like factors
also permute. Multiplying the reciprocal group sizes by the passing fractions of
Theorem~\ref{res:4} therefore gives the good mass of each type multiset as
$\prod_{d,e}1/(m_{de}!(d q^{d(e-1)})^{m_{de}})$, where $m_{de}$ are its multiplicities. For $e>1$
the ratio of the failing probability to the passing probability is $1/(q^d-1)$, while for $e=1$ it
is zero. Independence therefore replaces a local passing weight $u_{de}$ by
$u_{de}+\ind_{e>1}v_{de}/(q^d-1)$. Summing the exponential series gives the formula, and the
identity $\sum_{d\ge1}z^d/d=-\log(1-z)$ gives the product. Theorem~\ref{res:1} excludes other good
reductions. This mass includes orders that have no power basis. For example, every element of
$A^{q+1}$ has two coordinates equal modulo $\pi$, so no element generates that algebra.
\end{proof}

Equivalently, by the same orbit count, at finite level the coefficient is the corresponding count
of based tables over all curvilinear reductions of that rank divided by $|\GL_n(A_s)|$, which is a
mass rather than a probability among all tables.
\section{Lifting arbitrary multiplication tables}\label{sec:tables}
This section counts tables over $A_r$ with an arbitrary fixed reduction, at which some points may fail for every lift. These counts are the denominators of probabilities among all tables of a given rank.

Throughout the section $A$ is complete. The unrestricted finite counts depend only on the quotients $A_r$, so they hold for any discrete valuation ring, but the conditions of extendibility refer to the complete base. By orbit--stabilizer, an isomorphism class of residual algebras $C$ contributes
$|\GL_n(k)|/|\Aut_k C|$ different based reductions. When the reduction varies, we therefore multiply the count for one fixed reduction by this factor and normalize by the corresponding total.

Fix a based $k$-algebra $C$ of dimension $n\ge1$. For $r\ge1$ define
\[
\begin{aligned}
T_r(C)&\coloneqq\{\text{multiplication and unit tables on } A_r^n\text{ reducing to }C\},\\
G_r(C)&\coloneqq\{P\in T_r(C):P\text{ lifts to a table over }A\},\\
E_r(C)&\coloneqq\{P\in T_r(C):P\text{ lifts to a table over }A\text{ with \'etale generic fiber}\}.
\end{aligned}
\]
Thus $E_r(C)\subseteq G_r(C)\subseteq T_r(C)$, and each distinct table is counted once, however many extensions it has. A \emph{child} of a table is an extension of it by one digit, and the table is then the \emph{parent} of its children.

The associativity equations give a finite recursion for $T_r$, and computing $G_r$ needs in addition a bound on how far to extend. In rank four the sharp depth is $2r-1$ for $r\ge2$, and for complete intersections and planar factors we have $E_r=G_r=T_r$ with explicit counts. Even when the fibers of the transitions have different sizes, the labelled distribution of failures at each fixed level is the same in all three nonempty samples.

\subsection{Exact recursion and a finite stopping rule}
The children of a table are either absent or form a coset of one fixed $k$-space, because associativity is quadratic.

\begin{lemma}\label{res:T1}
Choose the basis of $C$ so that its first vector $1$ is the residual unit, and write $T_r^0(C)$, $G_r^0(C)$ and $E_r^0(C)$ for the subsets of the three sets in which this vector is the unit.
For each of the three sets the count with moving unit is $q^{(r-1)n}$ times the count with fixed unit.
Let $\partial$ be the following $k$-linear map on the space of symmetric bilinear maps $\upsilon:C^2\to C$ vanishing when either argument is $1$:
\[
(\partial \upsilon)(x,y,z)\coloneqq \upsilon(xy,z)+\upsilon(x,y)z-\upsilon(x,yz)-x\upsilon(y,z).
\]
For $P\in T_s^0(C)$ choose a symmetric unital lift $\widetilde P$ at level $s+1$, without imposing associativity. The associator of $\widetilde P$ is divisible by $\pi^s$; define
\[
o_P\coloneqq \pi^{-s}\big(\widetilde{P}(\widetilde{P}(x,y),z)-\widetilde{P}(x,\widetilde{P}(y,z))\big)\bmod\pi.
\]
Then the children of $P$ with fixed unit are the tables $\widetilde{P}+\pi^s \upsilon$ for exactly the solutions of $\partial \upsilon=-o_P$.
In particular, with $d\coloneqq \dim_k\ker \partial$,
\[
|T_{s+1}^0(C)|=q^d\sum_{P\in T_s^0(C)}\ind_{o_P\in\im \partial},\qquad T_1^0(C)=\{C\}.
\]
\end{lemma}

\begin{proof}
A residual change of basis lifts to every level and to $A$ by the determinant test.
The unit of a table in $T_r(C)$ is one of the $q^{(r-1)n}$ lifts of the first basis vector. For each such lift, the matrix sending the first vector to it and fixing the others is invertible, compatible with reduction and liftable to $A$. Transport by these matrices gives the stated factor, and also the factor $q^n$ per step in the tree of tables with moving unit.

For the recursion we divide by $\pi^s$ using $\pi^s A_{s+1}\simeq k$. If the table changes by $\pi^s \upsilon$, then modulo $\pi^{s+1}$ the two products in the associator change by
\[
\pi^s\big(\upsilon(xy,z)+\upsilon(x,y)z\big)\quad\text{and}\quad
\pi^s\big(\upsilon(x,yz)+x\upsilon(y,z)\big),
\]
respectively, since all terms quadratic in the change vanish because $2s\ge s+1$. Hence the obstruction of $\widetilde P+\pi^s\upsilon$ is $o_P+\partial\upsilon$, and every child with fixed unit has this form for a unique $\upsilon$. Thus changing the initial lift adds an element of $\im\partial$ to the obstruction, and when solutions exist they form a coset of $\ker\partial$.
This proves the recursion, including the possibility of zero children.
\end{proof}

Whether a truncated table lifts to $A$ is decided at a precision proportional to $r$.

\begin{lemma}\label{res:T2}
There is an integer $a\ge1$ depending only on $n$, the characteristic of $K$, and in mixed
characteristic the residue characteristic and $v(p)$, such that
\[
G_r(C)=\im(T_{ar}(C)\to T_r(C)).
\]
Such an $a$ can be found by a terminating search.
Given arithmetic in the finite quotients, one can therefore compute $G_r$ by Lemma~\ref{res:T1} and count distinct images at level $r$.
\end{lemma}

\begin{proof}
Fix the unit as in Lemma~\ref{res:T1}. The unknowns are then the coordinates of the products of unordered pairs of complementary basis vectors, and associativity on basis triples is a finite list of integral polynomials in them, depending only on $n$.
More generally take any list $f$ in $R[X_1,\ldots,X_N]$, where $R\coloneqq\mathbb Z$ if $K$ has characteristic zero
and $R\coloneqq \mathbb F_p$ if $K$ has characteristic $p$, so that $R$ maps to $A$; put $F\coloneqq \Frac R$.
Write $v(f(x))$ for the minimum valuation of the members of $f$ at $x\in A^N$, which is infinite for an empty list or all values zero.
We construct an integer $a_f\ge1$ such that for every $r\ge1$ and every $x\in A^N$ with $v(f(x))\ge a_f r$, there is $y\equiv x\pmod{\pi^r}$ with $f(y)=0$.
All tests of polynomial ideals in the construction are made over $F$; clearing denominators to obtain identities over $R$ costs only the fixed valuations $v(c)$ of nonzero constants $c\in R$, which vanish in characteristic $p$.
This gives the lemma with $a\coloneqq a_f$ for the associativity list: lift the coordinates of a table with fixed unit at level $ar$ arbitrarily to $x\in A^N$, so that $v(f(x))\ge ar$, and the resulting $y$ is a table over $A$ with the same image at level $r$. The reverse containment holds by reduction, and unit transport is as in Lemma~\ref{res:T1}.

We construct $a_f$ by induction on the ideal $I\coloneqq(f)\subset F[X]$, assuming it constructed for all lists whose ideal strictly contains $I$.
The induction is well founded because $F[X]$ is Noetherian by Hilbert's basis theorem, so every strictly ascending chain of ideals is finite.

If $I=0$, every member of $f$ vanishes and $a_f=1$ works with $y=x$. If $I=(1)$, clearing denominators in a representation of $1$ gives $0\ne c\in R$ in the integral ideal $(f)R[X]$, so $v(f(x))\le v(c)$ for every $x$; any $a_f>v(c)$ works, since then the hypothesis never holds.

Suppose that $I$ is proper but not prime. Choose $u,w\in R[X]\setminus I$ with $cuw$ in the integral ideal for some $0\ne c\in R$, and let $b$ be the larger of the bounds for $(f,u)$ and $(f,w)$, whose ideals strictly contain $I$. Then $a_f=2b+v(c)$ suffices. Indeed, if $v(f(x))\ge(2b+v(c))r$ then
\[
v(u(x))+v(w(x))=v\big(c\,u(x)w(x)\big)-v(c)\ge 2br,
\]
so one added equation has valuation at least $br$ at $x$, and since both enlarged lists retain $f$, its bound gives the required $y$.

Suppose now that $I$ is a nonzero proper prime. We show below that there are $h_1,\ldots,h_l\in R[X]$ in the
integral ideal of $f$, an $l$-column Jacobian determinant $\Delta$ of $h$, and $g\in R[X]$ such that
$g\Delta\notin I$ and $g\phi\in(h)$ over $R$ for every member $\phi$ of the list $f$.
Let $b$ be the bound for $(f,g\Delta)$ and take $a_f=2b+1$, and suppose $v(f(x))\ge(2b+1)r$.
If $v(g\Delta(x))\ge br$, the bound for $(f,g\Delta)$ applies.
Otherwise $d_0\coloneqq v(\Delta(x))<br$ and $v(g(x))<br$, and we solve $h=0$ by Newton correction in the $l$ columns of $\Delta$, fixing the other variables.
The initial error valuation $\varsigma$ satisfies $\varsigma\ge v(f(x))\ge(2b+1)r>2d_0$, because the $h_i$ lie in the integral ideal of $f$.
By the adjugate formula the correction has valuation at least
$\varsigma-d_0>d_0$. Taylor expansion with integral coefficients then gives a new error valuation at least $2(\varsigma-d_0)>\varsigma$, and it leaves the valuation $d_0$ of the
determinant unchanged.
As $2(\varsigma-d_0)-d_0>\varsigma-d_0$, the quantity $\varsigma-d_0$ increases strictly at each step, so by completeness the iteration converges to a zero $y$ of $h$ with $v(y-x)\ge(2b+1)r-d_0>br$.
Then $y\equiv x\pmod{\pi^r}$ and $v(g(y)-g(x))>br>v(g(x))$, so $g(y)\ne0$, and $f(y)=0$ because $g\phi\in(h)$.

To construct these data put $L\coloneqq \Frac(F[X]/I)$.
We order the coordinate images as $t_1,\ldots,t_m,z_1,\ldots,z_l$ with the $t$ algebraically
independent and the successive minimal polynomials of $z_i$ over $F(t,z_{<i})$ separable; then $l\ge1$ since $I\ne0$.
In characteristic zero take for $t$ any maximal algebraically independent subset.
In characteristic $p$ choose a maximal subset $t$ for which the monomials $t^\alpha$, $0\le\alpha_j<p$, are linearly independent over $L^p$.
These monomials span $L^p(t)$, since their span is a finite-dimensional domain over $L^p$ closed under multiplication, hence a field.
Each remaining coordinate $z$ lies in $L^p(t)$. Otherwise its degree over $L^p(t)$ is $p$, since its minimal polynomial divides $(Y-z)^p=Y^p-z^p$ and a monic factor $(Y-z)^j$ with $0<j<p$ would give $z\in L^p(t)$ from its coefficient $-jz$; the monomials in $t$ and $z$ with exponents below $p$ would then be independent over $L^p$, contradicting maximality.
As $F$ is perfect and so lies in $L^p$, it follows that $L=L^p(t)$.
The $t$ are algebraically independent. Indeed, group the monomials of a nonzero relation $P$ of least total degree by their exponents modulo $p$. Since $F$ is perfect, this writes $P=\sum_\beta X^\beta Q_\beta^p$ over $\beta\in\{0,\ldots,p-1\}^m$, and the independence of the $t^\beta$ over $L^p$ makes some nonzero $Q_\beta$ a relation of smaller degree.
For any maximal algebraically independent coordinate subset $s$ of size $d'$ the degree $[L:F(s)]$ is finite, and
\[
[L:L^p]=\frac{[L:F(s)]\,[F(s):F(s)^p]}{[L^p:F(s)^p]}=p^{d'},
\]
by Frobenius and the monomial basis of the rational function field over its $p$-th powers.
Since $[L:L^p]=p^m$ by the monomial basis of $L=L^p(t)$, taking $s$ extending $t$ gives $d'=m$, so $L$ is algebraic over $F(t)$.
Finally, no successive minimal polynomial has zero derivative. Otherwise, at the last such step, the zero derivation of the preceding field extends with value $1$ at the new root, since it respects the defining equation, whose derivative vanishes. It extends through each later step by solving the differentiated defining equation, whose derivative at the root is nonzero.
This gives a nonzero derivation of $L$ killing $t$, which is impossible on $L=L^p(t)$, because every derivation kills $L^p$.

Clearing the coefficients of these successive minimal polynomials gives triangular polynomials
$h_i(t,z_{\le i})$ vanishing in $L$, with nonzero diagonal derivatives $\partial h_i/\partial z_i$ there;
multiply them by nonzero constants to obtain integral membership in $(f)$. Their Jacobian determinant $\Delta$ in the columns $z$ is the product of the diagonal derivatives, hence nonzero in $L$.
Over $F(t)$ the quotient by the triangular equations is precisely $L$, since inductively the leading
coefficient of $h_i$ in $z_i$ is invertible in the preceding field, where $h_i$ is a scalar multiple of the
minimal polynomial of $z_i$.
Thus each member of $f$ belongs to $(h)$ over $F(t)$, and clearing denominators gives the required common $g\in R[t]$, which is nonzero in $L$ because the $t$ are algebraically independent.

The construction is effective without any test of primality or of strict enlargement.
Enumerate finite trees whose nodes have the four forms above, with the indicated integral polynomial identities as
certificates, testing zero lists, nonzero constants and identities by comparing coefficients.
At a splitting node the children adjoin $u$ and $w$ separately, and at a Newton node the child adjoins $g\Delta$.
The bound produced by any such finite tree is valid, because the arguments above use only the identities and not the strictness conditions needed for existence.
The induction supplies a finite tree (each branch terminates by Noetherianity and the branching is finite), so the enumeration halts.
\end{proof}

\begin{corollary}\label{res:T3}
For $S_r=T_r,G_r$ or $E_r$, let $H_r$ be the inverse image of $\Aut_k C$ in $\GL_n(A_r)$.
The unbased isomorphism classes in $S_r(C)$ are its $H_r$-orbits.
Their number is $|H_r|^{-1}\sum_{h\in H_r}|S_r(C)^h|$, and
\[
\sum_{[B]\text{ in }S_r(C)}\frac1{|\Aut_{A_r}B|}
=\frac{|S_r(C)|}{q^{(r-1)n^2}|\Aut_k C|}.
\]
\end{corollary}

\begin{proof}
Every isomorphism reduces to an automorphism of $C$ and lifts to $A$ as an invertible module matrix, so
transport preserves the two existence conditions, and $H_r$ acts on $S_r(C)$ with the automorphism groups as stabilizers.
The order of $H_r$ is the denominator shown. Counting pairs of a table and a stabilizing element gives
the first formula, since each orbit contributes $|H_r|$, and summing orbit sizes gives the second.
In particular, liftability is invariant under unbased isomorphism, and uniform sampling of tables weights classes in inverse proportion to their automorphism orders.
\end{proof}

\subsection{Factorization and the labelled law}
A table splits into independent local tables over the coefficient rings of the factors of its reduction, which reduces the labelled law to the curvilinear factors.

\begin{proposition}\label{res:c04:split}
Let $C=\prod_i C_i$ have labelled local factors with maximal ideals $\mathfrak n_i$ and residue fields $k_i$.
Put $d_i\coloneqq[k_i:k]$, $n_i\coloneqq\dim_k C_i$, $l_i\coloneqq n_i/d_i$ and
$r_i\coloneqq\dim_{k_i}\mathfrak n_i/\mathfrak n_i^2$.
Write $A^{(i)}$ for the unramified coefficient DVR over $A$ with residue field $k_i$.
View each $C_i$ over $k_i$ through its canonical coefficient field, choosing any compatible $k_i$-basis.
For $S=T,G,E$ one has
\begin{equation}\label{eq:T1}
|S_r^A(C)|=q^{(r-1)(n^2-\sum_i n_i^2)}\prod_i |S_r^A(C_i)|
=q^{(r-1)(n^2-\sum_i d_i l_i^2)}\prod_i |S_r^{A^{(i)}}(C_i)|,
\end{equation}
where the superscript names the base ring.
\end{proposition}

\begin{proof}
Use a residual basis adapted to the factors.
By the idempotent argument in the proof of Theorem~\ref{res:4}, the ordered summands of a table are intrinsic.
The group of matrices congruent to the identity modulo $\pi$ acts transitively on the ordered module splittings lifting the
residual splitting, by lifting bases in the summands, and its stabilizer is the block group, which gives the first power of $q$.
For each splitting fix such a frame; the local tables are then arbitrary and independent choices.
Every frame lifts to $A$. Hence the existence of a genuine lift, also with étale generic fiber, is
decided componentwise; in the converse direction, choose bases of the genuine summands lifting the specified ones.
All these transports preserve the residual labels.

In each local algebra the coefficient field and the map from $A^{(i)}/\pi^r$ lifting it are unique with
the specified identification: lift a primitive element by its separable minimal polynomial and a
fixed monic lift of it, first through the nilpotent radical and then through powers of $\pi$, as in the
proofs of Theorem~\ref{res:1} and Theorem~\ref{res:4}.
This argument applies for every $r_i$.
Now choose lifts of the $l_i$ specified $k_i$-basis vectors of $C_i$.
They form a basis over the coefficient ring, since their products with a fixed $A$-basis of $A^{(i)}$ reduce to a basis and hence form a basis over $A_r$.
Each vector has $q^{(r-1)n_i}$ lifts, which gives $q^{(r-1)n_i l_i}$ ordered tuples per local $A_r$-table.
A table together with such a tuple is equivalent to a coefficient-ring table and an $A_r$-frame lifting the fixed residual identification, and there are $q^{(r-1)n_i^2}$ such frames; note $n_il_i=d_il_i^2$.
The basis vectors lift further in every genuine extension of the table. Étaleness over $K$ and over $\Frac A^{(i)}$ agree here,
because the coefficient extension is separable: over an algebraic closure it splits into copies
indexed by its embeddings, with conjugate base changes.
This proves \eqref{eq:T1}.
The same frame arguments apply to images from any higher finite level, and to the children of a specified parent
after replacing $r-1$ in the counts of frames and lifted basis vectors by the increment in precision.
\end{proof}

For a truncated table at level $r\ge2$, a factor with $r_i=0$ always passes, one with $r_i>1$ always fails, and one with $r_i=1$ fails exactly when its test value from Theorem~\ref{res:1}, read from the second digit, vanishes.

\begin{theorem}\label{res:T4}
Let $C$ be as in Proposition~\ref{res:c04:split} and $r\ge2$. Under uniform sampling from any nonempty one of $T_r(C)$, $G_r(C)$, $E_r(C)$, the probability
generating polynomial of the labelled set $\failset$ of failed factors is
\begin{equation}\label{eq:T2}
\mathbb E\prod_{i\in \failset} z_i=
\prod_{r_i>1}z_i\ \prod_{r_i=1}\big(1-|k_i|^{-1}+|k_i|^{-1}z_i\big).
\end{equation}
This is \eqref{eq:1} with independent uniform test values in $k_i$ at the factors with $r_i=1$.
In every genuine lift these tests identify exactly the closed points at which the local ring is a DVR, and for étale generic fiber passage at every point is maximality, by Theorem~\ref{res:1}.
The exact count of tables with a given failure set is the coefficient of the corresponding squarefree monomial in the product of \eqref{eq:T2} and \eqref{eq:T1}.
\end{theorem}

\begin{proof}
The factors with $r_i\le1$ are curvilinear by Theorem~\ref{res:1}.
All their truncated tables extend, by lifting their monic relations and frames.
They even extend with étale generic fiber. In a lifted monic relation of degree $e>1$, first vary the
linear coefficient in its allowed congruence class to make the derivative nonzero, and then vary the
constant term in its class to avoid the finitely many critical values over an algebraic closure; congruence classes in a DVR are infinite.
For degree one nothing is needed.
Thus under each of the three samplings the curvilinear factors have precisely their unrestricted
uniform based laws, independently by the splitting count of Proposition~\ref{res:c04:split}. By Theorems~\ref{res:4} and~\ref{res:1},
the failure probability is $|k_i|^{-1}$ when $r_i=1$, and the other outcomes are deterministic by Theorem~\ref{res:1}.
This proves \eqref{eq:T2}.
\end{proof}

Theorem~\ref{res:T4} proves Theorem~\ref{res:uniform}. The same reasoning retains \eqref{eq:T2} under uniform sampling at a higher precision followed by reduction to any level $\ge2$, and under any restriction of the noncurvilinear factors in the chosen splitting
frames that is independent of the curvilinear factors.
For an arbitrary sampling one uses the actual marginal law on the curvilinear subproduct. For instance,
for affine test values $b_*+Lh$ with uniform directions $h$ in a finite $k$-space and $L$ $k$-linear, simultaneous failure on
a set $I$ of labels with $r_i=1$ has probability $\ind_{-b_{*,I}\in\im L_I}q^{-\rank_k L_I}$ by
Theorem~\ref{res:1dist}.
For arbitrary marginals, or after the residual identification is discarded, no independence follows, and an all-good fraction of zero on a mixed type carries no information about this marginal.

\subsection{Averaging over all reductions}
With all variables set equal, the labelled law extends to samples with varying reduction.
For $S=T,G,E$ take the uniform sample of all based tables in $S$ at rank $n$ and level $r\ge2$, allowing the reduction to vary.
With $g_C(z)$ the right side of \eqref{eq:T2} with every variable set to $z$, its generating function for the \emph{number} of failures is
\[
\frac{\sum_{[C]} |S_r(C)|\,g_C(z)/|\Aut_k C|}
{\sum_{[C]} |S_r(C)|/|\Aut_k C|}.
\]
Indeed, the common factor $|\GL_n(k)|$ in the residual orbit counts cancels, and the denominator is
positive since the split étale table exists.
Equal variables make the statistic invariant under transport between residual representatives.
At $z=0$ the numerator involves only curvilinear types, with $g_C(0)=m(C)$, and for those types
$|S_r(C)|=q^{(r-1)n^2}$ even for $E$: by Theorem~\ref{res:4} and Proposition~\ref{res:c03:mass}, each finite table cylinder has positive
measure, while generic nonétaleness has measure zero.
Thus the numerator at $z=0$, divided by $q^{(r-1)n^2}$, is the rank-$n$ good coefficient of Corollary~\ref{res:6} for all three samples, whereas the denominators depend on the chosen liftability condition.

\subsection{Unobstructed counts beyond curvilinear algebras}
For complete intersections and for embedding dimension at most two, every truncated table lifts with étale generic fiber and all tables have equally many children. Both cases are treated through the ideals of a presentation. An \emph{embedded table} at level $r$ is an element of the set $\mathfrak H_r$ defined below, and its children are the elements of $\mathfrak H_{r+1}$ reducing to it.

\begin{lemma}\label{res:T5}
Fix a surjection $k[x_1,\ldots,x_h]\to C$.
Let $\mathfrak{H}_r$ denote the set of ideals of $A_r[x_1,\ldots,x_h]$ with free rank-$n$ quotient inducing that residual ideal. Then
\[
|T_r(C)|\,q^{(r-1)hn}=|\mathfrak{H}_r|\,q^{(r-1)n^2}.
\]
This holds also for the respective images of genuine lifts, with or without the étale condition.
If every embedded parent has $q^\delta$ children, then every based table has $q^{n^2+\delta-hn}$
children and all tables extend to $A$; the count at level $r$ is $q^{(r-1)(n^2+\delta-hn)}$, and the uniform measures are
compatible.
In particular this applies at a smooth relative Hilbert point of dimension $\delta$, that is, one with a local
presentation in $\lambda$ variables by $\lambda-\delta$ equations with an invertible Jacobian minor.
\end{lemma}

\begin{proof}
For each table choose lifts of the images of $x_1,\ldots,x_h$, in $q^{(r-1)hn}$ ways.
These lifts generate, because fixed monomials forming a basis modulo $\pi$ remain a basis by their determinant.
The resulting surjection determines its kernel and an isomorphism of the quotient module with the based module lifting the given residual identification.
Conversely, the kernel and this frame recover the table and the chosen generator lifts by transport.
Each kernel admits $q^{(r-1)n^2}$ such frames, which proves the equality.
Both the chosen elements and the frames lift further in any extension of the corresponding table or quotient, so the argument also applies to the indicated images.
Fixing these choices at a parent gives $q^{hn}$ extensions of the generator tuple per child table and $q^{n^2}$ extensions of the frame per embedded child.
A compatible infinite sequence of children yields a table over $A$ by completeness.
In the indicated smooth presentation, lifting a point by one step amounts to an affine system on $\lambda$ digits
of rank $\lambda-\delta$, by Taylor expansion; all lifts stay in the chart because the denominators remain units.
\end{proof}

By \eqref{eq:T1} it suffices to treat one local factor over its coefficient DVR, renaming its residue field $k$ and its length $n$.
The residual algebra is then supported at a rational point. A basis of the radical modulo its square,
lifted to the radical, generates $C$ as an algebra, because degree-$j$ products span the $j$-th radical power
modulo the next and the radical is nilpotent.
We may pad with zero generators.
Here we use $P_s\coloneqq A_s[x_1,\ldots,x_h]_{(\pi,x_1,\ldots,x_h)}$, with the generators mapping into the radical.
Localization makes no difference for the embedded quotients, because all denominators become units, and conversely a finite free quotient of $P_s$ with the specified reduction is generated over $A_s$ by the same
polynomial monomial basis.

\begin{lemma}\label{res:T6}
Suppose a complex of finite free $P_s$-modules $F_2\to F_1\to P_s$ is exact at $F_1$ after reduction
to $P_1$, and its residual cokernel has dimension $n$.
Then the cokernel over $P_s$ is free of rank $n$ over $A_s$.
For a free embedded quotient with kernel $I_s$, the reduction of $I_s$ modulo $\pi$ identifies with its
residual ideal, and $I_s\cap\pi^j P_s=\pi^j I_s$.
\end{lemma}

\begin{proof}
Write $d_1,d_2$ for the two maps.
In a free $P_s$-module each successive $\pi$-layer identifies with the reduction, by the corresponding
statement for polynomial rings and exactness of localization.
If $d_1v\in\pi^j P_s$, successively for $i=0,\ldots,j-1$ remove the layer of $v$ at $i$: once
$v\in\pi^i F_1$, its class in that layer lies in $\ker\bar d_1$, hence is $\bar d_2$ of a class, and
subtracting $d_2$ of a lift in $\pi^i F_2$ does not change $d_1v$.
Thus the image of $d_1$ meets $\pi^jP_s$ in its $j$-th multiple.
Each layer of the cokernel is therefore the residual cokernel, and lifts of a residual basis span by successive
subtraction and are independent by looking at the first nonzero layer of the coefficients.
For the last assertion, the surjection onto the quotient splits as a map of $A_s$-modules by lifting a basis, which gives the intersection and reduction statements.
\end{proof}

\begin{theorem}\label{res:T7}
Suppose the local residual ideal in $P_1$ is generated by a regular sequence of length $h$, so that the presentation is a
finite local complete intersection.
Then every embedded parent has $q^{hn}$ children and every based parent has $q^{n^2}$ children.
Moreover $E_r(C)=G_r(C)=T_r(C)$ for every $r$.
\end{theorem}

\begin{proof}
The case $h=0$ is the ground field.
Otherwise choose polynomial generators of the regular sequence by clearing unit denominators.
In a given kernel $I_s$ lift these to polynomial generators, which is possible by the reduction of kernels in Lemma~\ref{res:T6} and
clearing denominators (or by using the polynomial kernel before localization).
They generate $I_s$ locally since $\pi$ is nilpotent.
Write $\phi_1,\ldots,\phi_h$ for the generators. Any lifts of them to $P_{s+1}$ give a free quotient by
Lemma~\ref{res:T6}, applied to the pairwise Koszul syzygies $\phi_i e_j-\phi_j e_i$.
These generate all residual syzygies: in any relation the last coefficient lies in the ideal of the
preceding elements by regularity, so we may subtract pairwise relations and induct on the length.
Every child arises in this way, by the kernel intersection statement of Lemma~\ref{res:T6} at level $s+1$.
Two tuples of lifts give the same ideal exactly when their last-digit differences lie in the residual
ideal coordinatewise: necessity is the intersection statement, and sufficiency holds because the
corresponding differences in the last layer then belong to either ideal.
Thus there are $q^{hn}$ choices.
Apply Lemma~\ref{res:T5}.

For the étale assertion start at any level $s$ with the polynomial generators above, lift them to
$A[x]$, and add $\pi^s x_i^M$ to the $i$-th, where $M$ exceeds all original degrees and is nonzero in
$K$.
Call the results $F_i$.
The $F_i$ are algebraically independent over $K$ by the distinct leading monomials of their products,
and $K[x]$ is finite over $K[F]$, since replacing $x_i^M$ by $\pi^{-s}F_i$ minus lower-degree
terms reduces the total degree in $x$.
The Jacobian determinant $\mathcal J$ has leading term $(M\pi^s)^h\prod_i x_i^{M-1}$, so it is nonzero.
Localizing over the fraction field of $K[F]$ gives a finite-dimensional domain, hence a field.
Clearing denominators in the inverse of $\mathcal J$ there gives $\mathcal J H=\Delta_F(F)$ with $H\in K[x]$ and $\Delta_F$ a nonzero polynomial.
Choose $c\in(\pi^s A)^h$ with $\Delta_F(c)\ne0$, by induction on the number of variables using the univariate root bound.
Then $K[x]/(F_i-c_i)$ is finite étale: over an algebraic closure each local factor has maximal ideal
generated by the differences of the coordinates from the point, and since $\mathcal J$ is invertible, the linear terms of the equations force that
ideal to equal its square, hence to vanish by nilpotence.
At each precision Lemma~\ref{res:T6} makes the localized quotients by these same equations free, and they reduce compatibly, so lifting the monomial basis gives a genuine lift.
Its generic algebra is a quotient of the finite étale algebra above, because the same monomials still span it.
This lifts the prescribed embedded parent and any chosen frame.
\end{proof}

\begin{theorem}\label{res:T8}
If the residual local algebra has embedding dimension at most two, every based parent has $q^{n^2}$
children and $E_r(C)=G_r(C)=T_r(C)$ for every $r$.
\end{theorem}

\begin{proof}
Take $h=2$, with variables $x,y$.
For an embedded parent $B_s$, let $X,Y$ be the matrices of multiplication by $x,y$ in an $A_s$-basis.
The two commuting matrices $U=xI-X$ and $V=yI-Y$ over $P_s$ give a resolution
\[
0\longrightarrow P_s^n\xrightarrow{(-V,U)^t}P_s^{2n}
\xrightarrow{(U,V)}P_s^n\to B_s\to0,
\]
where the first map stacks $-V$ and $U$.
Indeed, before localization $U$ is injective by its leading term in $x$, and its cokernel is $A_s[y]^n$, by
substitution of $X$. On that cokernel $V$ is injective by its leading term in $y$, with cokernel $B_s$.
For $Ua+Vb=0$ this implies $b=Uc$ and then $a=-Vc$.
The same proof gives exactness in the middle of the dual complex, by transposing the commuting
matrices and interchanging signs and order, and all these statements hold after localization and for the reduced complex.

The last free target can be reduced to rank one. Modulo the local maximal ideal the last matrix has
rank $n-1$, because the quotient has one generator there.
Pivoting on $n-1$ units splits off identity complexes by row and column operations, since the adjacent maps vanish on the cancelled parts, and gives an exact complex
\[
0\to P_s^n\xrightarrow{M} P_s^{n+1}\xrightarrow{f}P_s\to B_s\to0,
\]
still exact in the middle of its dual and with the same properties on reduction.
The ideal generated by the image of $f$ equals $I_s$, since both are the annihilator of the same cyclic quotient.
The row $D(M)$ of signed maximal minors kills $M$ by expansion of determinants, so exactness of the dual gives $D(M)=u f$ for some $u\in P_s$.
We check that $u$ is a unit.
Over $P_1$, inverting $x$ or inverting $y$ kills the finite local quotient, on which both act nilpotently, so
the resulting exact complex is split and the maximal minors generate the unit ideal in each
localization: the matrix then has a left inverse, and the determinant of the composite expands in its maximal minors.
It follows that $\bar u$ divides powers of both $x$ and $y$ in $P_1$.
Since $x$ is prime and does not divide $y$, it does not divide $\bar u$; cancelling $x$ successively
from a relation $x^a=\bar u w$ shows that $\bar u$ is a unit.
Thus $u$ is a unit too.
Now lift the entries of $M$ freely to $P_{s+1}$ and use the signed minors of the lift as the row.
This is again a complex reducing to the required exact residual middle, so Lemma~\ref{res:T6} gives a free child.
Iterating and lifting frames gives genuine lifts.

For the count, a table together with lifts of the two generators is equivalent to a commuting pair of multiplication matrices together with a cyclic vector, the unit, lifting their specified residual data.
Conversely the map $\varphi\mapsto \varphi(X,Y)v$ from polynomials to the module is surjective, since the residual monomial basis lifts, and its kernel
is an ideal by commutation, which gives the table.
Above any parent the matrix equation on the next digits has solutions, as just shown, and its linear part is
$(\dot X,\dot Y)\mapsto[\dot X,\bar Y]+[\bar X,\dot Y]$.
Its image has codimension $n$ in the matrix space: under the nondegenerate trace
pairing (pair opposite elementary matrices) the annihilator is the common centralizer, by cyclicity of the trace, and
this consists precisely of the multiplications by elements of $C$, since a commuting endomorphism is determined by
its value at the cyclic vector.
Thus there are $q^{2n^2-(n^2-n)+n}$ choices of next digits, including those of the vector.
For each child table the two chosen generators have $q^{2n}$ pairs of lifts from the parent, which leaves $q^{n^2}$ child tables.

It remains to construct a lift with étale generic fiber.
Take any genuine lift of the given table and lift both generators to it.
Over $K$ there is a cyclic matrix $Z$ commuting with $X$ (cyclic means admitting a vector whose
first $n$ powers under the matrix form a basis).
Indeed, as a $K[t]$-module through $X$ the space is a sum of cyclic blocks: diagonalize the presentation
$tI-X$ by Euclidean row and column operations, dividing entries by a nonzero pivot and swapping in
nonzero remainders until the pivot clears its row and column, then repeat; the determinant is
nonzero.
On the blocks take $Z$ to be $X$ plus scalar shifts for which the shifted block polynomials have pairwise disjoint roots, which is possible over the infinite field $K$, since
for each new block only finitely many differences between roots are forbidden shifts. The shifted block polynomials are then pairwise coprime, so the sum of the block generators is cyclic by the Chinese remainder theorem for polynomials.
Next, $Y'=Y+\epsilon Z$ is cyclic for arbitrarily small $\epsilon\in K$: for a cyclic vector of $Z$, the
determinant of its power columns under $Y'$ is a polynomial in $\epsilon$ with nonzero leading coefficient.
The matrix $Y'$ still commutes with $X$, so $X=\psi(Y')$ for a polynomial $\psi$ over $K$, because a commuting matrix is determined by its value on a cyclic vector.
Take $Y'$ congruent to $Y$ at the required level.
Then perturb $Y'$ arbitrarily slightly to a matrix $Y''$ with distinct eigenvalues over an algebraic
closure: interpolating on a line to a diagonal matrix with distinct diagonal entries, the
discriminant of the characteristic polynomial is a polynomial in the parameter that is nonzero at that endpoint.
By continuity $X''=\psi(Y'')$ and $Y''$ can be made integral and congruent to $X,Y$ at the prescribed level.
With the original unit vector the pair remains cyclic modulo $\pi$, so it gives a table over $A$ with the prescribed reduction at that level.
Its generic algebra is étale because $Y''$ alone has $n$ distinct eigenvalues, and thus generates a
split $n$-dimensional algebra after extension of scalars, which acts faithfully by multiplication.
\end{proof}

Thus \eqref{eq:T1} gives $|T_r|=|G_r|=|E_r|=q^{(r-1)n^2}$ with compatible uniform laws
whenever every local factor satisfies Theorem~\ref{res:T7} or
Theorem~\ref{res:T8} over its coefficient field.
The one-step count also holds for the product, by lifting the splitting and coefficient frames one digit at a time as in \eqref{eq:T1}.
These cases include $k[x,y]/(x,y)^2$, whose ideal needs three generators because their quadratic initial forms
are independent, as well as $k[x,y]/(x^2,y^2)$ and arbitrary numbers of variables modulo their individual
squares, where each new square is monic in a fresh variable.

\subsection{The square-zero locus and the first singular rank}
For a square-zero extension of $k$, the tables at level $r$ correspond to tables of arbitrary reduction at lower precision.

\begin{lemma}\label{res:T9}
Let $C_*\coloneqq k\oplus V$ with $V^2=0$, $m\coloneqq \dim V\ge2$ and $n\coloneqq m+1$.
Let $U^T_j$, $U^G_j$ and $U^E_j$ count, respectively, all tables of rank $n$ with fixed unit over $A_j$ with arbitrary
reduction, those coming from $A$, and those coming from $A$ with étale generic fiber,
and set $U^T_0=U^G_0=U^E_0\coloneqq1$.
Write $\beta_m\coloneqq m\binom{m+1}{2}$.
For $r\ge2$,
\begin{equation}\label{eq:T3}
\begin{split}
|T_r(C_*)|&=q^{n(r-1)+\beta_m} U^T_{r-2},\\
|G_r(C_*)|&=q^{n(r-1)} U^G_{r-1},\qquad
|E_r(C_*)|=q^{n(r-1)} U^E_{r-1}.
\end{split}
\end{equation}
In particular $|T_2|=q^{n+\beta_m}$, with no smoothness assumption.
Thus the counts for $C_*$ reduce to counts with fixed unit over all reductions at lower precision.
\end{lemma}

\begin{proof}
Freeze the unit, and use the free complement of the unit line whose basis lifts that of $V$.
For an arbitrary unital symmetric product on this module write
\[
xy=a_{\mathrm{orig}}(x,y)1+b_{\mathrm{orig}}(x,y)
\]
for $x,y$ in the complement, with the scalar part and the vector part in the complement, respectively.
The vector part of the associator is $F(a_{\mathrm{orig}},b_{\mathrm{orig}})$, where for any scalar and vector forms $a,b$ we put
\begin{equation}\label{eq:T4}
F(a,b)(x,y,z)\coloneqq a(x,y)z-a(y,z)x+b(b(x,y),z)-b(x,b(y,z)).
\end{equation}
The equation $F(a,b)=0$ determines $a$ uniquely from $b$. Indeed, subtract two such equations, take for $x,z$ distinct
basis vectors, and compare the coefficients of $z$ for arbitrary $y$.
Moreover $F=0$ implies associativity over any base ring.
In that case all associators $[x,y,z]=(xy)z-x(yz)$ are scalar, by trilinearity and the unit, and
expanding gives
\[
[wx,y,z]-[w,xy,z]+[w,x,yz]=w[x,y,z]+[w,x,y]z.
\]
For each basis vector $z$ of the complement take a different basis vector $w$ there; comparing the coefficients of $w$ forces $[x,y,z]=0$.

For the specified reduction both original parts are divisible by $\pi$.
The quadratic terms in $b_{\mathrm{orig}}$ therefore vanish modulo $\pi^2$, so the same comparison of coefficients in
$F(a_{\mathrm{orig}},b_{\mathrm{orig}})=0$ gives $\pi^2\mid a_{\mathrm{orig}}$.
Write
\[
a_{\mathrm{orig}}=\pi^2 a,\qquad b_{\mathrm{orig}}=\pi b,
\]
where $a$ has precision $r-2$ and $b$ has precision $r-1$, precision zero meaning no data.
By \eqref{eq:T4},
\[
F(a_{\mathrm{orig}},b_{\mathrm{orig}})=\pi^2 F(a,b).
\]
Thus associativity at precision $r$ is equivalent to $F(a,b)=0$ at precision $r-2$, that is, to $(a,b)$ defining a table with fixed unit at precision $r-2$.
Hence there are $U^T_{r-2}$ choices at that precision, followed by $q^{\beta_m}$ free final digits of $b$.
Over $A$, descaling instead gives an actual law $(a,b)$, since $\pi^2$ cancels.
The correspondence preserves generic algebras, by identifying the original complement vectors with $\pi$ times the descaled ones.
At level $r$ the reduction of a scaled genuine law remembers precisely the reduction of its descaled
law at level $r-1$. Indeed, $b$ at that precision determines $a$ there by the uniqueness in \eqref{eq:T4}, although
only $a\bmod\pi^{r-2}$ is recorded directly.
This proves the two genuine counts.
The unit factors are restored by Lemma~\ref{res:T1}.
\end{proof}

\begin{proposition}\label{res:T10}
For every $m\ge3$ and $r\ge2$ there is a table in $T_r(C_*)$ that extends to level $2r-2$ but not to level $2r-1$, even up to unbased isomorphism.
Consequently embedding dimension two is the largest universal bound guaranteeing that every truncated law extends.
Complete intersections give extendible examples of larger embedding dimension by Theorem~\ref{res:T7}.
\end{proposition}

\begin{proof}
Put $d\coloneqq r-1$.
At precision $2d$ give the complement the only nonzero basis products, up to symmetry,
\[
xy=\pi^d x,\qquad xz=\pi^d y
\]
for distinct basis vectors $x,y,z$.
All iterated products of complement vectors vanish there, so this law is associative.
Take its reduction to level $r$.
In any attempted extension of that reduction to level $2d+1$, normalize the unit by a matrix congruent to the identity
modulo $\pi^r$. The changes in the vector products are then multiples of $\pi^{d+1}$, so they affect the quadratic terms
in \eqref{eq:T4} only at order $2d+1$ or higher.
The scalar terms contribute only along $x$ and $z$.
Thus the coefficient of $y$ in \eqref{eq:T4} evaluated at $(x,y,z)$ remains $\pi^{2d}\ne0$, and no extension exists. Corollary~\ref{res:T3} handles unbased isomorphisms.
At $r=2$ this is a second digit of an abstract law with no third digit, and is therefore not an artefact of a particular presentation.
The positive boundary is Theorem~\ref{res:T8} together with \eqref{eq:T1}.
\end{proof}

The following theorem computes every count in rank four.

\begin{theorem}\label{res:T11}
In rank four put
\[
N_{4}\coloneqq q^3\left(1+\frac{(q^6-1)(q^5-1)}{q^2-1}\right),\quad R_{4}\coloneqq N_{4}-q^3.
\]
With the notation of Lemma~\ref{res:T9}, $U^T_1=U^G_1=U^E_1=N_{4}$, and
\begin{equation}\label{eq:T5}
\begin{array}{ll}
U^T_j=R_{4} q^{12(j-1)}+q^{21}U^T_{j-2} & (j\ge2),\\
U^G_j=U^E_j=R_{4} q^{12(j-1)}+q^3 U^G_{j-1} & (j\ge1).
\end{array}
\end{equation}
Every fixed residual rank-four law other than those of the isomorphism type $C_*=k\oplus k^3$ with
square-zero radical has $q^{16(r-1)}$ based lifts, all in $E_r$.
For $C_*$ the counts are given by \eqref{eq:T3} with $n=4$, $\beta_3=18$, and \eqref{eq:T5}.
Formulas \eqref{eq:T1}, \eqref{eq:T3} and \eqref{eq:T5} evaluate all counts for arbitrary products of
local factors of length at most $4$ over their coefficient fields, also mixed with any factors as in
Theorem~\ref{res:T7} or Theorem~\ref{res:T8}.
\end{theorem}

\begin{proof}
In rank four a factor of embedding dimension at least three must have residue degree one, full
length four and square-zero radical, by counting the constant and first radical layers.
All other cases are covered by Theorem~\ref{res:T8} and \eqref{eq:T1}.
There are $q^3$ residual laws with fixed unit of the exceptional type, since the radical may be any complement of
the unit line, and it then determines all products.

To compute the total number of residual tables with fixed unit, put $g_j\coloneqq |\GL
_j(k)|=\prod_{i=0}^{j-1}(q^j-q^i)$, by counting independent columns.
Each isomorphism type contributes $q^3g_3/|\Aut_k C|$, since $q^3g_3$ frames fix the unit,
so we compute the sum of reciprocal automorphism orders.
For products of fields of any fixed total rank this sum is $1$, because by the field automorphisms and
permutations, as in Corollary~\ref{res:6}, the generating series is $\exp(\sum_{d\ge1}t^d/d)=(1-t)^{-1}$.
The curvilinear weight in rank four is therefore
\[
1+\frac1{q-1}+\frac1{q(q-1)}+\frac1{q^2(q-1)}
+\frac1{2(q^2-1)}+\frac1{2(q-1)^2}.
\]
Indeed, the part that is not a product of fields is respectively empty, a rational factor of length $2$, $3$ or $4$, a
factor of length two with quadratic residue field, or two rational factors of length two; we use the automorphism
counts of Corollary~\ref{res:6} without the multiplier for the good probability.

The additional weight is
\[
\frac1{g_2}+\frac1{g_3}+\frac{q^3-1}{g_2(q-1)q^2}.
\]
The first two terms come from a local square-zero factor of rank three times $k$, and from the exceptional factor of rank four.
The remaining case is local, with radical layers of dimensions $2,1$ and with radical cube zero, since otherwise
the nonzero square of the radical would equal its next power, contradicting nilpotence.
On a split radical $k^2\oplus k$ whose final line is the square, the product is exactly a nonzero
symmetric bilinear form on $k^2$ with values in that line, which gives $q^3-1$ possibilities even in
characteristic two.
The changes preserving the filtration have order $g_2(q-1)q^2$, including shears into the last line, and
their orbits and stabilizers are exactly the isomorphism types and automorphisms, which proves the term.
These cases exhaust the possible dimensions of the radical layers.
Multiplying the sum of the two displayed weights by $q^3g_3$ gives $q^3(q^9+q^7+q^5-q^4-q^2)=N_{4}$,
using $g_2=q(q-1)(q^2-1)$ and $g_3=q^3(q-1)(q^2-1)(q^3-1)$.

We next lift the residual laws.
Each of the $R_{4}$ ordinary residual tables with fixed unit contributes $q^{(16-4)(j-1)}$ to all three
counts by Theorem~\ref{res:T8}, \eqref{eq:T1} and Lemma~\ref{res:T1}.
Each of the $q^3$ exceptional tables contributes $q^{18}U^T_{j-2}$ to $U^T_j$ for $j\ge2$, and
$U^G_{j-1}$ and $U^E_{j-1}$ to $U^G_j$ and $U^E_j$, respectively, for $j\ge2$, by \eqref{eq:T3} with the unit frozen.
At $j=1$ even the exceptional type has a lift with étale generic fiber: take a frame with fixed unit of $A^4$ with
componentwise multiplication, scale its complement by $\pi$ as in Lemma~\ref{res:T9}, and
transport to the prescribed residual complement.
This proves \eqref{eq:T5} by induction, and $E_r=G_r$ follows by inclusion and equality of cardinalities.
\end{proof}

In rank four, lifting to $A$ is decided at level $2r-1$.

\begin{theorem}\label{res:c04:depth}
For every based $C$ of rank four and every $r$,
\begin{equation}\label{eq:T6}
E_r(C)=G_r(C)=\im(T_{2r-1}(C)\to T_r(C)).
\end{equation}
The depth in \eqref{eq:T6} is best possible for $C_*$ at every $r\ge2$.
The same stopping depth works for the products described in Theorem~\ref{res:T11}.
\end{theorem}

\begin{proof}
We induct on $r$, starting from the assertion at level one in the proof of Theorem~\ref{res:T11}.
By Theorem~\ref{res:T8} only the exceptional case needs proof.
Normalize the unit and choose an adapted fixed complement. A lift to level $2r-1$ descales by
Lemma~\ref{res:T9} to an associative law at precision $2r-3=2(r-1)-1$, using $b$ reduced to that precision.
By induction its reduction to level $r-1$ comes from a genuine law with étale generic fiber, whose unit we normalize while fixing that reduction.
Scaling back recovers the original table at level $r$, since $b$ is needed only at precision $r-1$ and $a$ at precision $r-2$, and the correspondence of Lemma~\ref{res:T9} preserves étaleness of the generic fiber.
Transporting back by the frame gives the claim for the original table.
The opposite inclusion follows by reduction, the equality $E_r=G_r$ was shown in the proof of Theorem~\ref{res:T11}, and sharpness is Proposition~\ref{res:T10}.
Splittings and coefficient frames lift in \eqref{eq:T1}, which proves the assertion for products.
\end{proof}

\begin{corollary}\label{res:T12}
The uniform laws on $G_r(C_*)$ in rank four are not compatible from level three to level two, even though $E_r=G_r$ here.
\end{corollary}
\begin{proof}
With the unit fixed, the bijections in Lemma~\ref{res:T9} commute with reduction, so the map
corresponds to the reduction of all genuine rank-four laws with fixed unit from precision two to precision one.
Its fibers have size $q^{12}$ over an ordinary residual law and $N_{4}$ over an exceptional one, by \eqref{eq:T3} and \eqref{eq:T5}.
Both occur, and $N_{4}-q^{12}=q^5(q^5+q^3-q^2-1)>0$.
Moving the unit multiplies both sizes by $q^4$.
For $T$, Proposition~\ref{res:T10} already gives a transition that is not surjective.
Thus \eqref{eq:T2} gives the exact labelled law at each finite level, although the uniform measures on genuinely liftable tables can be incompatible under reduction.
\end{proof}

At $q=2$ one has $N_{4}=5216$.
The exceptional rank-four counts are $|T_2|=2^{22}$, $|G_2|=16\cdot5216$ and $|T_3|=2^{26}\cdot5216$ in either characteristic.
Adjoining a factor $k[t]/t^2$ multiplies each count at level two by $2^{16}$ for the splitting and by $2^4$ for its
table, and exactly half of the resulting tables fail at the extra label in each sampling.
In contrast, the planar square-zero table of rank three has $2^{18}$ lifts with moving unit at level three, all genuine.

\section{Finite mixtures of polynomial families}\label{sec:mixtures}
This section compares the law of orders produced by a finite mixture of polynomial families with the
compatible reference law of Theorem~\ref{res:4}. Throughout, $A$ is complete and $C$ is curvilinear.
We fix a subgroup $G\le\Aut_k C$ and, on both sides of the comparison, regard two based algebras as
equivalent when some isomorphism between them reduces to an element of $G$. For $G=\Aut_k C$ the
comparison is unbased, and for $G=\{1\}$ it compares labelled order classes.

Equality of the two laws at all finite levels determines the law on classes of actual algebras. The
module frames whose residual action lies in $G$ form a compact group, namely the inverse image of a
finite subgroup inside $\GL_n(A)$. For two actual tables, the frames giving an isomorphism modulo $\pi^r$
form nested closed subsets; if each is nonempty, compactness yields an actual allowed isomorphism. The space of
actual tables with fixed reduction is closed in a finite product of compact copies of $A$. Its
compact quotient by the allowed frames therefore maps continuously and injectively to the product of
the finite discrete class sets, and is homeomorphic to its image because the target is Hausdorff.
The Borel sets of the image are generated by the level cylinders, which form a countable base, and a
finite intersection of cylinders is determined at the largest level involved. Equality of the cylinder
probabilities therefore gives equality of laws.

For a fixed list of families there is a common finite precision that suffices for all choices of
weights (Theorem~\ref{res:M1}). In contrast, if $C$ has a repeated factor, this precision can be
arbitrarily large even with the degrees, the number of parameters and the weights fixed
(Theorem~\ref{res:M6}). The distinction is between varying the weights and varying the polynomial
coefficients.

\subsection{Class probabilities and collisions}

Write the fixed based algebra as
\[
C=\prod_j C_j,\qquad C_j=k_j[t_j]/(t_j^{e_j}),\quad d_j\coloneqq[k_j:k],\quad e_j\ge1,\qquad n=\sum_j d_j e_j.
\]
Let $\nu_r$ be the law of the $G$-class of a uniformly random table at precision $r$. By Theorem~\ref{res:4} there are $q^{(r-1)n^2}$ tables, and $\nu_r$ is equally the
law obtained from independent monic presentations with lower coefficients Haar on $\pi A^{(j)}$.
The module identifications used in the count there lift the fixed residual identification, so this
description holds for every $G$. For monogenic $C$ one may instead lift a single defining monic
polynomial.

A mixture has $m\ge1$ components. The $i$th consists of a residue ball $a_i+\pi A^{s_i}$ with
normalized product Haar measure and a polynomial table over $A$ valid throughout this ball. Different components may use different polynomials and different dimensions,
and a common global polynomial on several residue balls is a special case. The reductions are
identified with $C$ separately, by lifting constant changes of basis if needed. Given fixed real
probabilities $w_i\ge0$ with $\sum_i w_i=1$, the mixture chooses $i$ with probability $w_i$ and then
a point of the $i$th ball. Write $\mu_{i,r}$ for the class probabilities of the $i$th component in
the chosen convention; components of weight zero may be dropped. The question is whether
\begin{equation}\label{eq:M1}
\sum_i w_i\mu_{i,r}=\nu_r\qquad\text{for all }r\ge1.
\end{equation}
The comparison includes all tables, before conditioning on regularity or generic étaleness.

Two matrices govern \eqref{eq:M1}. Let component $0$ denote the reference. For $0\le i,j\le m$, draw
a table from component $i$ and a table from component $j$ independently (also when $i=j$), and
independently draw $z$ Haar on $A$. Ignoring the null event $z=0$, test whether the two tables are
isomorphic at precision $1+v(z)$, and let $H_{ij}$ be the probability that the test is passed. Define
\[
\mathsf{R}_{ij}\coloneqq H_{ij}-H_{i0}-H_{0j}+H_{00},\qquad 1\le i,j\le m.
\]
At precision $r$, the class discrepancy matrix $D_r$ has one row
\[
 d_{r,b}\coloneqq \bigl(\mu_{i,r}(b)-\nu_r(b)\bigr)_{i=1}^m
\]
for each class $b$ at that precision.

\begin{theorem}\label{res:M1}
For each fixed list of components there is an integer $R\ge1$, independent of the weights, such that
\eqref{eq:M1} is equivalent to equality at precision $R$. At most $m$ individual class equations
suffice, and the solution set in the simplex is a rational polytope, possibly empty. More precisely,
\eqref{eq:M1} is equivalent to $\mathsf{R}w=0$ for the column vector $w\coloneqq(w_i)_{i=1}^m$.
Given $\rank\mathsf{R}$, the first $r$ for which $\rank D_r=\rank\mathsf{R}$ is a cutoff for the
entire linear kernel, independently of the weights and of feasibility in the simplex.
\end{theorem}

\begin{proof}
Since $\sum_iw_i=1$, equality at precision $r$ means $D_rw=0$. Each row is rational: by
polynomial congruence and normalized Haar measure, $\mu_{i,r}(b)$ is the number of parameter classes
giving $b$ divided by $q^{(r-1)s_i}$, and by Theorem~\ref{res:4}, $\nu_r(b)$ is the number of based
tables in $b$ divided by $q^{(r-1)n^2}$. By reduction, each row is the sum of the rows above it at the next
level, so the row spaces increase with $r$ and the span of all rows has a basis of at most $m$ actual rows. Take $R$ to be
the maximum of their levels, or $1$ if there are no rows. Every row at a level $r\ge R$ is then a
combination of the basis rows, and every row at a level $r<R$ is a sum of rows at level $R$, so
$D_Rw=0$ implies \eqref{eq:M1}. This proves finite determination and rational polyhedrality.

For the precise form we show that
\[
\mathsf{R}=\sum_{r\ge1}(1-q^{-1})q^{-(r-1)} D_r^{\mathsf{t}} D_r.
\]
The event $v(z)=r-1$ has probability $(1-q^{-1})q^{-(r-1)}$, and on it the isomorphism probability
of the two independent draws is the inner product of their class vectors at precision $r$, by
independence. Expanding $\mathsf{R}_{ij}$ level by level gives the inner products of the
columns of $D_r$. The entries are bounded, so the series converges, and its quadratic form $w^{\mathsf t}\mathsf{R}w$ is a sum of the squared norms of the vectors $D_rw$ with
strictly positive multipliers. Hence $\ker \mathsf{R}=\bigcap_r\ker D_r$. The kernels of the $D_r$
decrease to $\ker\mathsf{R}$, so rank equality certifies the stopping rule. Ranks can remain constant for arbitrarily many levels before
increasing again, as we will see in Theorem~\ref{res:M6}.
\end{proof}

The same linear argument applies to compatible laws on any common tower of finite sets. The equations
then have real coefficients in general and rational coefficients for rational laws. More generally,
the finite detection argument applies on any fixed finite-dimensional span of signed laws, after a
choice of coordinates there. To find a sufficient level by this argument one needs the final rank or
an independent bound on the level.

\subsection{Orbits at precision two}

At precision two the equations \eqref{eq:M1} become a counting problem in the relation space
\eqref{eq:relation-space}, which here reads
\[
\relsp=\bigoplus_j C_j/(e_j t_j^{e_j-1}),\qquad d\coloneqq \dim_k \relsp.
\]
We use as origin the split table $\prod_j A^{(j)}_2[T]/(T^{e_j})$, where subscripts on coefficient
rings indicate truncation. For the $i$th component, vary $\bar u$ on the inputs $a_i+\pi u$ and
project the divided powers $\widetilde{t}_j^{e_j}/\pi\bmod\pi$ as in Theorem~\ref{res:5}, using fixed
module lifts of $t_j$ for $e_j>1$ and zero in the simple summands. The result is an affine map
$\eta_i+L_i(\bar u)$, with image $S_i\coloneqq\eta_i+\im L_i\subseteq\relsp$ of dimension
$\rank_k L_i$.

The group $G$ acts on $\relsp$ on the right by pullback of tables. To translate a vector of $\relsp$
by $\gamma\in G$, choose a level-two table with that projected vector, lift $\gamma$ to a module
automorphism $g$ over $A_2$, and replace the multiplication and unit of the table by
\[
 (x,y)\longmapsto g^{-1}\bigl((gx)(gy)\bigr),\qquad g^{-1}(1),
\]
respectively. The translate by $\gamma$ is the projected vector of this new table. The proof of
Theorem~\ref{res:M2} shows that it is well defined.

\begin{theorem}\label{res:M2}
The precision-two equations are exactly
\begin{equation}\label{eq:M2}
\sum_i w_i\frac{|S_i\cap O|}{q^{\dim S_i}}=\frac{|O|}{q^d}\quad\text{for all orbits }O\text{ of }G\text{ on }\relsp.
\end{equation}
For labelled laws one uses singletons, and for a subgroup its orbits. If $\dim S_i=d$ for every $i$
of positive weight, then \eqref{eq:M1} holds, even with labels.
\end{theorem}

\begin{proof}
Recall the tangent calculation of Theorem~\ref{res:5}, which applies to this $C$. The space $\tang$
of linearized table changes has dimension $n^2$, and the projection $\ell:\tang\to \relsp$ is onto,
with kernel precisely the translations coming from basis changes $1+\pi\Theta$, $\Theta\in\End_kC$. Indeed,
varying the local relations gives surjectivity. The basis changes acting trivially are the derivations,
of dimension $d$, so the translations, which lie in $\ker\ell$, have dimension $n^2-d=\dim\ker\ell$ and fill it. The projected powers vanish at the
origin, since changing the lift of the generator adds only a multiple of the derivative
$e_jt_j^{e_j-1}$ in the supported factor. Thus the orbits of level-two tables under identity-congruent
changes of frame are precisely the points of $\relsp$, and the free law is uniformly distributed on
them.

All residual automorphisms have lifts preserving the split origin. One permutes matching factors,
lifts field maps by the simple-root lifting in Theorem~\ref{res:4}, and, for $e_j>1$, lifts the
nilpotent generator substitutions with zero constant term and invertible linear term. These are all
the possibilities, because the coefficient fields are unique for fixed residue maps by separability,
and an isomorphism preserves the radical and generates it modulo its square. The substitutions
respect the split relations and are invertible because their reductions are. The identity-congruent
changes of frame form a normal subgroup of the frames reducing to $G$. Pullback therefore descends to
the orbit space $\relsp$ of this subgroup, independently of the representative table and of the lift
of the residual frame, and successive pullbacks give the stated right action. It fixes $0$ by the
split lifts just constructed, and it is linear by transport on differences. Its orbits are precisely
the classes under isomorphisms reducing to $G$, so the reference mass of an orbit $O$ is
$|O|/q^d$.

Polynomial expansion in $a_i+\pi u$ makes the second-digit map affine over $k$. Because $\bar u$ is
jointly uniform, the projected vector of the $i$th component is uniform on $S_i$, and the mass of
$O$ is $|S_i\cap O|/q^{\dim S_i}$. This proves \eqref{eq:M2}. For sufficiency apply
Theorem~\ref{res:5} on every branch of positive weight. The randomizing frame there is congruent to
the identity, so it does not change even the labelled class.
\end{proof}

At the fixed vector $0$, \eqref{eq:M2} balances the deficient branches.

\begin{corollary}\label{res:c05:balance}
Put $I\coloneqq\{i:w_i>0,\ \dim S_i<d\}$. If \eqref{eq:M1} holds, then
\begin{equation}\label{eq:M3}
\sum_{i\in I}w_i=\sum_{i\in I:\,0\in S_i}q^{d-\dim S_i}w_i.
\end{equation}
Whenever no nonempty deficient pattern can satisfy this balance, full rank on every positive branch
is equivalent to \eqref{eq:M1}. This is the case if the positive weights are linearly independent
over $\mathbb Q$, or if the weights are equal on their support and the support has size less than $q$.
\end{corollary}

\begin{proof}
The singleton orbit $0$ in \eqref{eq:M2}, multiplied by $q^d$, gives
$\sum_{i:\,0\in S_i}q^{d-\dim S_i}w_i=1=\sum_iw_i$. Every branch of full rank contains $0$ and
contributes $w_i$ to both sides, so removing these branches leaves \eqref{eq:M3}. Write
\eqref{eq:M3} as $\sum_{i\in I}(c_i-1)w_i=0$, where $c_i$ is $0$ or $q^{d-\dim S_i}\ge q$; in either
case $c_i-1$ is a nonzero integer. With rationally independent weights each of these rational
discrepancies would have to vanish separately, so $I$ is empty. With equal weights, \eqref{eq:M3} says that $|I|$
equals a sum of positive powers of $q$, so $q\mid |I|$, and $I$ is empty when the support has fewer
than $q$ elements. Both necessities follow, and sufficiency is Theorem~\ref{res:M2}.
\end{proof}

For monics one can test surjectivity in $k[X]/(h,h')$ by Theorem~\ref{res:5}. The ranks above use
$k$-linearity; for a merely additive image one would use its cardinality instead.

For $C=k[t]/t^2$ in odd characteristic, $\relsp=k$, and the substitution $t\mapsto u t$ pulls the
divided relation coordinate back to $u^2$ times itself, since the output in $\relsp$ is scalar. Over
$\mathbb F_5$ the full orbits are therefore $\{0\},\{1,4\},\{2,3\}$, whereas the labelled comparison
imposes five singleton tests.

\subsection{Uniform conditional extensions}

The finite precision of Theorem~\ref{res:M1} can be made explicit when the branches have uniform
extensions beyond some level.

\begin{theorem}\label{res:M3}
Suppose that above a known $R$ every positive branch, conditionally on any level-$R$ class of
positive branch mass, has the reference conditional class law at each higher level. Then
\eqref{eq:M1} holds if and only if $D_Rw=0$. The same assertion holds for a finite refinement of the
branches, with the actual conditional weights. Either of the following two conditions suffices on a
piece, and for a finite refinement one may use the maximum of the resulting thresholds.

In the first case, in coordinates $u\in A^s$ with normalized Haar measure on the piece, the table is
$\Phi_0+\pi^R\Psi(u)$ with $R\ge1$, where $\Psi$ is an integral polynomial that is affine modulo
$\pi$ as a polynomial, and its linear part projects onto $\relsp$ via $\ell$.

In the second case, reparametrize the residue ball by full Haar coordinates, and independently
transport its table by $1+\pi U$, with $U$ a full Haar matrix. Retain $N\coloneqq n^2$ scalar entries
of the transported table whose coordinate projection on $\tang$ is an isomorphism, and call $F$ the
resulting map of all the variables. If at every input some $N$-rowed square minor of $\dd F$ has
valuation $\le h$ for a known $h\ge0$, then $R=2h+1$ works. This hypothesis can be tested modulo
$\pi^{h+1}$. Such an $h$ exists if the differential has full fraction-field rank everywhere on the
compact parameter space.
\end{theorem}

\begin{proof}
By Theorem~\ref{res:4}, the reference transition from a fixed based table is uniform among its based
extensions. Two representatives of a class are related by an invertible matrix, also for the
specified residual subgroup, and this matrix lifts to every higher precision. The lift gives a
bijection between the extensions of the two representatives that preserves classes. Hence the
projected reference transitions depend only on the class. Under the hypothesis, the mass of a class
$b'$ above a level-$R$ class $b$ is the mass of $b$ times the reference transition probability, for
each branch and for the reference, so averaging proves the conditional assertion. The same argument shows that thresholds can be increased, since conditioning at a class of
higher level already determines its ancestor. For a refinement, the weights of the pieces are the
original weights times the relative Haar volumes of the pieces within each branch.

In the first case, transport the table independently by $1+\pi^R U$, which does not change its
class. At the first varying digit, the difference between the table and its value at zero is the sum
of the linear part of $\bar\Psi$ and the infinitesimal frame change. This sum is onto $\tang$ by the
kernel calculation in the proof of Theorem~\ref{res:M2}. For each $j\ge1$, fix the inputs modulo
$\pi^j$. Expanding the polynomials and the inverse matrix, and using that $\dd\Psi$ has constant
reduction, shows that the digits of the inputs at $\pi^j$ change the output digit at $\pi^{R+j}$ by
the same linear map. Hence, conditionally on all preceding input digits, this next digit is uniform
among extensions, and the claim follows by induction. Affineness merely on the points of $k^s$ would
not justify this derivative step.

In the second case, the required coordinate projection exists by linear algebra. On based lifts of
$C$ at every level it is bijective onto the vectors lifting the projected residual vector; this
follows inductively, since the lifts at each step form a torsor under $\tang$ by
Theorem~\ref{res:5}. Uniform extensions can therefore be checked on the retained entries. The
transported map has integral Taylor expansions on residue balls, since the only matrix denominators
are units, whose inverses expand by the geometric series in the change. In each box modulo
$\pi^{h+1}$, fix a base point and an $N\times N$ minor matrix $\Xi$ of $\dd F$ there with
$a\coloneqq v(\det \Xi)\le h$. Throughout that box the corresponding minor matrix agrees with $\Xi$
modulo $\pi^{h+1}$. Hold the variables outside the chosen columns fixed and put
$\Lambda_\Xi\coloneqq\pi^{h+1}\adj(\Xi)$ and $\omega_\Xi\coloneqq\det(\Xi)/\pi^a\in A^\times$.
Partition the chosen variables in the box into cosets of $\Lambda_\Xi A^N$; there are finitely many
because $\det \Xi\ne0$. On a coset with center $x$, varying only these variables, we have
\[
F(x+\Lambda_\Xi u)=F(x)+\pi^{h+1+a}\bigl(\omega_\Xi u+\pi P_x(u)\bigr).
\]
Indeed, $\Xi\adj(\Xi)=\pi^a\omega_\Xi$ gives the linear term. The actual minor differs from $\Xi$ by
entries divisible by $\pi^{h+1}$, and both the resulting error and all terms of degree at least two
are divisible by $\pi^{2h+2}$, hence by $\pi^{h+2+a}$. The remainder $P_x$ preserves congruences by
the integral convergent expansion. The parenthesized map is therefore bijective at every finite
precision, because the change in each successive digit is multiplication by $\overline{\omega_\Xi}$.
Haar measure on the coset corresponds to Haar $u$, so the output is Haar on a vector ball of depth
$h+1+a\le 2h+1$. All such laws have uniform transitions above $2h+1$, and integrating over the fixed
variables and the cosets preserves these transitions. Forgetting the identity-congruent frame does not
change classes. Finally, the increasing open sets on which some minor has valuation $\le h$ cover the
compact domain under the stated everywhere-rank hypothesis, so a finite bound exists.
\end{proof}

\subsection{Realizing prescribed affine images}

Every list of affine images and weights satisfying \eqref{eq:M2} is realized by a transferring
mixture.

\begin{theorem}\label{res:M4}
Let $S_i\subset \relsp$ be a finite list of nonempty affine subspaces and let $w_i$ be weights as
above. Provided sufficiently many parameters may be used, there exists a polynomial mixture with
these second images satisfying \eqref{eq:M1} if and only if \eqref{eq:M2} holds. Even a single
polynomial table on distinct residue balls suffices.
\end{theorem}

Here the affine images are prescribed and the polynomial maps may vary. Thus, for fixed weights,
whether a transferring family can have a deficient positive branch is itself decided by enumerating
the finite lists of affine subspaces and applying \eqref{eq:M2}.

\begin{proof}
Necessity is Theorem~\ref{res:M2}. For sufficiency, write the lower coefficients in the product
presentations of Theorem~\ref{res:4} as a vector of $n$ scalar entries over $A$, using bases of the
$A^{(j)}$. The second coefficient digits project linearly onto $\relsp$, with the minus sign coming
from the monic relations. On ball $i$ prescribe the coefficient vector
\[
\pi c_i+\widetilde L_i(u-a_i)+\pi \mathbf{y},
\qquad u\in a_i+\pi A^s,\quad \mathbf{y}\in\pi A^n,
\]
choosing $c_i$ and $\widetilde L_i$ to lift a point and spanning directions of $S_i$ under this
projection. Take $s$ large enough for all directions and for distinct residues $a_i$. Use one
polynomial vector that agrees with these prescriptions modulo the cubes of the ideals
$(\pi,u-a_i,\mathbf{y})$, where vector entries denote generators. These ideals are pairwise comaximal
because two centers differ by a unit in some coordinate. Their cubes are then comaximal as well, as
one sees by expanding a sufficiently high power of $1$ written as a sum of elements of the two ideals,
so the polynomial Chinese remainder construction applies. On substituting $u=a_i+\pi x$ and
$\mathbf{y}=\pi y$, the error becomes $\pi^3$ times an integral polynomial. Conditionally on $x$, the
varying part is therefore $\pi^2(y+\pi P(x,y))$, and the digit bijection in the proof of
Theorem~\ref{res:M3} gives uniform independent tails beyond the second coefficient digits. The
multiplication tables and units of the monic presentations are polynomial in the coefficients by
monic division.

These tails give the reference class transitions. Fix the level-two
coefficient array and module identification in the count of Theorem~\ref{res:4}. This fixes the table
and the chosen lifts of the generators in its local factors. In every based extension to level $r$
these elements have $q^{(r-2)n}$ extensions as a tuple, by free choice in the lifted idempotent
summands. Thus uniform extensions of the array and identification give uniform based extensions of the
table. The module identification can be randomized without changing even the
labelled class, and Theorem~\ref{res:M3} now applies with $R=2$.
\end{proof}

The equal-weight bound in Corollary~\ref{res:c05:balance} is sharp. For odd $q$ and
$C\coloneqq k[X]/X^2$, put $B(u)\coloneqq A[X]/(X^2-\pi u)$. Equal weights on all $q$ residue balls of
$u$ make $u$ Haar and give full transfer, although every second-digit linearization to $\relsp=k$ is
zero. Indeed, for unrestricted $X^2+bX+c$ with $b,c$ independent Haar on $\pi A$, completing the
square replaces $\pi u$ by $b^2/4-c$, which is Haar conditionally on $b$, without changing the
residual generator. Unequal weights may work with even fewer balls: use $0$ and representatives of the
two nonzero square classes, with weights $1/q,(q-1)/(2q),(q-1)/(2q)$. Multiplying $u$ by a unit
square transports one residue ball to any other in its square class and preserves the unbased algebra
by scaling $X$, so these are the aggregated Haar weights. This argument does not preserve the
generator label in general.

Unbased conclusions cannot simply be relabelled, as a labelled failure discrepancy shows. Take
$B(u)\times B(u')$ with two independent Haar inputs, which has the reference law by
Theorem~\ref{res:4} and the same square completion. Of the $q^2$ residue pairs, each of initial weight
$1/q^2$, move the weight of each $(a,0)$ with $a\ne0$ to $(0,a)$, keeping normalized product Haar in
each chosen ball. Swapping the factors preserves every unbased class at every level. But by
Theorem~\ref{res:1}, failure of the DVR test in the first factor alone now has probability
$2(q-1)/q^2$ instead of $(q-1)/q^2$.

\subsection{A polynomial with uniform distribution}

The late failures of Theorem~\ref{res:M6} come from a Haar-valued polynomial and a small
perturbation of it.

\begin{lemma}\label{res:M5}
Let $D$ be any complete DVR with finite residue field of size $Q$, uniformizer $\pi$, and $v(\pi)=1$.
There is an integral polynomial $P$ in five independent Haar variables $s,t,x,y,z$ over $D$ that is
Haar-valued. For every positive even $L$, set $P_L\coloneqq P+\pi^L s$. Modulo $\pi^{L+1}$, the mass
of $0$ under $P_L$ exceeds Haar by exactly $Q^{-2(L+1)}$, and the mass of each residue of valuation
$<L$ is unchanged.
\end{lemma}

\begin{proof}
Let $N(x,y)$ be the norm in an integral basis of the unramified quadratic extension, obtained by
lifting a separable irreducible quadratic. The resulting complete ring is free, its residue ring is a
field and its maximal ideal is generated by $\pi$, so it is a DVR, as one sees by factoring out the
common power of $\pi$ from the coordinates. A uniform element of this extension has valuation $j\ge0$
with probability $(1-Q^{-2})Q^{-2j}$. Its norm has valuation $2j$, and the unit part of the norm is
conditionally uniform on the units. Indeed, the residue norm is onto by cyclicity of finite-field
units and the exponent $Q+1$, and a correction $1+\pi^a b$ with $a\ge1$ changes the norm
multiplicatively by $1+\pi^a\Tr(b)$ modulo $\pi^{a+1}$. The residue trace is onto, since $b+b^Q$ is a
nonzero polynomial of degree $Q<Q^2$ defining a linear functional. Thus the norm is onto on units at
every level, with uniform fibers because it is a group homomorphism; this includes residue
characteristic two. Relative to additive Haar measure, $N$ therefore has density $1+Q^{-1}$ on even
valuation shells and zero on odd shells. Multiplication by an element of valuation one changes this
to density $Q+1$ on odd shells and zero on even ones.

Define
\[
U\coloneqq (s-1)^{Q-1}-(1-s^{Q-1})(1-t^{Q-1}),\qquad
g\coloneqq U^Q+t^Q-t,\qquad P\coloneqq (s^2+\pi)N(x,y)+g z.
\]
Modulo $\pi$, $g$ vanishes exactly on the $Q$ residue classes $(1,\bar t)$ of $(s,t)$ and on the one
class $(0,0)$, and is one elsewhere; call these $Q+1$ classes special. Its $t$-derivative is $-1$
modulo $\pi$. Off the special classes, $g$ is a unit, so the summand $gz$ makes $P$ and $P_L$ Haar
conditionally on $s,t,x,y$. Within each special class, conditionally on $s$, the value $g$ is Haar
on $\pi D$, because every successive digit of $t$ acts invertibly on the next digit of $g$. Hence the
noise $gz$ has the same distribution on all special classes, independent there of the class and of
$s,x,y$. The multiplier $s^2+\pi$ of $N$ has valuation zero on the first $Q$ special classes and one
on the last. Conditionally on being special, these have total weights $Q/(Q+1)$ and $1/(Q+1)$, which
turn the two densities above into density one on every shell. Adding independent noise preserves
this Haar law, so $P$ is Haar-valued.

For the perturbation, set $m\coloneqq L+1$. On the last special class the shift $\pi^Ls$ is zero
modulo $\pi^m$, and on a special class of the first type it is $\pi^L$ modulo $\pi^m$. Off the special
classes the Haar noise absorbs the shift. Conditionally on $s,t$, the noise is uniform on
$gD$, so the shift has no effect unless $v(g)\ge m$, an event of conditional probability $Q^{-L}$
within the class. In that case there is no noise modulo $\pi^m$. A residue of valuation $<L$ then
stays on its shell when the shift is subtracted, so its mass is unchanged. The probability of $0$
changes from $Q^{-(L+2)}$, since the norm valuation must be at least $L+2$, to $(1+Q^{-1})Q^{-m}$,
since the shifted preimage has valuation $L$; this is an increase of $Q^{-m}$. Multiplying by the
unconditional probability $Q/Q^2$ of the first-type classes and by $Q^{-L}$ gives $Q^{-2m}$.
\end{proof}

\subsection{Dependence on the polynomial coefficients}

\begin{theorem}\label{res:M6}
If every $e_j=1$, the reference class is forced at every precision. Otherwise, for this same $A$ and
$C$ there are a fixed number of variables, a fixed degree bound and a single fixed mixture of
\emph{all} their residue balls with equal weights, for which arbitrarily high finite-level agreement
does not imply \eqref{eq:M1}. Indeed, a transferring polynomial table is the coefficientwise limit of
failing ones in this format. Both claims hold even for the distinction between labelled agreement up
to the cutoff and unbased failure afterwards.
\end{theorem}

\begin{proof}
The reduced case follows from Theorem~\ref{res:4}, or from $\relsp=0$ and Theorem~\ref{res:5}.
Otherwise choose a factor $j_0$ with $e\coloneqq e_{j_0}>1$, and put $D\coloneqq A^{(j_0)}$ and
$Q\coloneqq q^{d_{j_0}}$. In the independent reference product of Theorem~\ref{res:4}, replace the
constant coefficient of the $j_0$th monic relation by $\pi P$, with $P$ from Lemma~\ref{res:M5},
independently of all remaining coefficients, which are ordinary free Haar multiples of $\pi$. Since
$\pi P$ is Haar on $\pi D$, this still gives the reference law, including labels. Now replace $P$ by
$P_L$ for positive multiples $L$ of $2e$. In fixed integral bases all these constructions are
polynomial over $A$, because each $D$-variable uses $d_{j_0}$ full Haar $A$-coordinates and
multiplication in $D$ is bilinear. The product presentations have polynomial tables of bounded degree
by monic reduction, and full Haar measure is exactly the equal mixture over all parameter residues.
The tables for $P$ and $P_L$ agree coefficientwise modulo $\pi^{L+1}$, so even their based laws agree
through that level.

At $r=L+2$ we test the unbased class of the split product $\prod_j A^{(j)}_r[T]/T^{e_j}$. In any local
presentation of length $e_j>1$, its factor is split exactly when the defining polynomial is
\begin{equation}\label{eq:M4}
(T-b)^{e_j}\quad\text{for some } b\in\pi A^{(j)}_r.
\end{equation}
Indeed, an isomorphism may permute equal residual types and act by a residue-field isomorphism. These
maps on the split target can be undone by permutations and coefficient-ring maps, after which the
coefficient embeddings are fixed by the uniqueness in Theorem~\ref{res:4}. The image of the source
generator in the split target then has constant term $b$ reducing to zero and differs from $b$ by a
multiple of the target nilpotent generator. It therefore satisfies \eqref{eq:M4}, and two monic
relations of this degree must coincide, since the lower powers form a basis. Conversely, translation
gives an isomorphism. This proves the factorwise description of the whole unbased test, because a
matching of local factors is forced up to the permutations and length one is automatic.

In the chosen factor, the constant coefficient in \eqref{eq:M4} is either zero or has valuation
divisible by $e$ and strictly below $r$. Since $L$ is a multiple of $e$ and $e>1$, it cannot have
valuation $r-1=L+1$. Hold all other coefficients fixed. For each admissible nonzero constant the
probability is unchanged by Lemma~\ref{res:M5}, applied after division by $\pi$ to a residue of
valuation $<L$, while for the
admissible constant zero it strictly increases whenever zero is allowed. The other coefficients all
vanish modulo $\pi^r$ with positive probability, and then zero is allowed and every other factor is
split. Averaging proves a strict increase of the unbased split-class mass.
\end{proof}

In particular, no always-terminating test can be based only on querying finitely many coefficient
digits, even adaptively: on the transferring input it would make the same finite queries with the same
answers as on the failing inputs for sufficiently large $L$. The same obstruction applies to queries
of finitely many class laws. The same examples rule out stopping after any prescribed number of
consecutive unchanged row ranks. Before the late failure there are at most $m$ strict increases, and
at the failure the equal-weight vector leaves the kernel, forcing a new increase. The cutoff in
Proposition~\ref{res:c03:mass}, in contrast, concerns an individual order with étale generic fiber.
Theorem~\ref{res:M7} treats exact symbolic inputs in mixed characteristic.

\subsection{Exact computation in mixed characteristic}

\begin{theorem}\label{res:M7}
Let $A=\mathcal O_K$ for $K/\mathbb Q_p$ finite. Then the matrix $H$ of Theorem~\ref{res:M1} is
rational. It and a sufficient $R$ can be computed relative to a decision procedure for first-order
sentences over this field with the specified constants, in the field and value-group language
described below. The input consists of presentations of $q,\pi$, residue representatives, the ball
and polynomial data and the reference structure constants in that language. For these exact inputs,
\eqref{eq:M1} becomes a finite system of rational linear conditions on the real mixture weights.
\end{theorem}

\begin{proof}
We use the ring language on $K$ and the Presburger language of ordered additive groups with
congruences on $\mathbb Z$, linked by the valuation on $K^\times$; zero is treated separately. This
is the two-sorted $P$-minimal setting of \cite[Section~2]{CL}. Indeed, the field carries only its
ring structure with parameters, and the second sort is interpretable in it, also in elementary
extensions. The interpretation rests on the following description of $A$: for $\varkappa>1$ prime to $p$,
\[
x\in A\quad\Longleftrightarrow\quad 1+\pi x^\varkappa\in (K^\times)^\varkappa.
\]
For integral $x$ one lifts the simple root $1$. For $v(x)<0$ the valuation $1+\varkappa v(x)$ is not
divisible by $\varkappa$. The value sort is $K^\times/A^\times$, with multiplication inducing addition.
The relation $v(x)\le v(y)$ means $y/x\in A$, and congruence modulo $M$ means
$x/y\in(K^\times)^M A^\times$.

For each fixed $p$, with $K=\mathbb Q_p$, $\pi=p$ and explicitly rational field data, the required
first-order decisions are effective, by decidability of the ring theory of this individual field
\cite[Theorem~2.7]{Koenigsmann}. In Cohen's proof \cite[Section~2, pp.~135--137, and Section~3,
Theorem~3.1 and pp.~144--145]{Cohen}, polynomial equalities and their Boolean combinations are tests,
and the projection of a test eliminates an existential field quantifier; complements handle universal
quantifiers. The field here is complete of characteristic zero with value group $\mathbb Z$, and the
residue rings $\mathbb Z/p^b\mathbb Z$ are effectively finite. The interpretation just given handles
the value sort. Each named rational constant is definable by clearing its denominator, and integer
monic lifts of irreducible residue polynomials give rational structure constants for the unramified
coefficient rings.

Use full $A$-variables for each ball by affine
reparametrization, and the coefficient arrays of Theorem~\ref{res:4} for component zero. For $z\ne0$,
the predicate defining $H_{ij}$ asks for a matrix over $A$ with unit determinant that carries one unit
to the other and respects every product of basis vectors, with each error of valuation $\ge 1+v(z)$
or zero. These are polynomial congruences under an existential quantifier. An invertible matrix modulo
that power always lifts to an invertible integral matrix, so this is exactly the required test. A
prescribed residual subgroup adds a finite disjunction. The input event is measurable, because on each
shell of $z$ it is a finite union of congruence boxes. Hence $H_{ij}$ is the volume of a definable
subset of a full compact box, with no remaining normalization factors.

To compute the volume we use two facts about definable sets. The first is the value-group theorem of
Cluckers in \cite[Theorem~2.2 and the passage following it]{CL}: the valuation image of a
field-definable subset of $(K^\times)^a$ is Presburger definable. Applying it to the inverse image of a
two-sorted definable subset of $\mathbb Z^a$ shows that this subset is Presburger definable. The
second fact is the uniform bound on one-variable cells \cite[Definitions~2.3 and~3.1, Claim~3.2 in
the proof of Theorem--Definition~2.5]{CL}. For a definable family of sets in one field variable, with
parameters in either sort, the number and types of disjoint cells needed in each fiber are uniformly
bounded, while the centers and endpoints may depend on the fiber.

Both facts apply to the fixed finite extension with these parameters. In the second, a
nonpoint cell about $c$ restricts $v(y-c)$ by optional lower and upper bounds and a congruence, and
prescribes the angular component of $y-c$ modulo $\pi^b$ for a fixed $b\ge1$; points may be handled
separately, and one may refine to positive angular depth. These predicates are first-order here. For
fixed $b$, choose $d$ annihilating the finite group $(A/\pi^b)^\times$. For a prescribed unit residue
$\xi$, the nonzero elements of angular component $\xi$ are the union over $0\le j<d$ of
$\pi^j (K^\times)^d (\xi+\pi^b A)$, as one sees by writing a valuation as $j+d\lambda$. Fixed residues
can be written with the given representatives and $\pi$.

One variable $y\in A$ in a definable family with parameters $u$ is integrated out as follows. Enumerate finite lists of cell patterns until the sentence asserting that every fiber
is a disjoint union of cells of one of these patterns, for some centers and integer endpoints, is
true. That sentence expresses coverage and disjointness with quantifiers; termination follows from the
uniform bound. For each $u$ choose the first possible pattern and the first possible
endpoint tuple, ordered by increasing maximum absolute value and then lexicographically. This is a
definable choice on integers, since bounded boxes are finite, and no centers need be chosen. For each
nonpoint cell and each allowed value $\lambda=v(y-c)$, the corresponding piece is one ball of measure
$q^{-\lambda-b}$, by the angular condition. It is contained in $A$, so $\lambda+b\ge0$. Point cells
contribute zero. Therefore the integral of the fiber indicator is a finite sum of expressions
\[
\sum_{j\ge0}q^{-j}\,\ind_{E}(u,j),
\]
one for each pattern and nonpoint slot, where $E$ states that this pattern was selected and that
$j-b$ satisfies the selected bounds and congruence. This set $E$ is again definable even though the
centers were forgotten.

We repeat this on all field variables, retaining the integer indices already introduced as
parameters. Nonnegative sums commute with each successive one-dimensional integral by monotone
convergence, and each one-variable section is measurable by the same cell description. The initial
iterated integral equals the volume by measurability of the original event. We obtain finitely many
sums
\[
\sum_{j\in E\subset\mathbb N^a} q^{-\sum_i j_i}
\]
over definable integer sets, where $\mathbb N$ includes zero. By the first cited fact, each such
set has a Presburger description, which we find by enumerating formulas and testing equivalence with
the decision procedure.

For completeness, the remaining calculation is effective by elementary integer operations. Presburger
quantifiers can be removed as follows. For an existential variable, write the quantifier-free part
as a disjunction of conjunctions of inequalities and congruences, splitting negations and equalities.
Multiply the variable by a common positive multiple of the absolute values of its nonzero
coefficients, impose divisibility of the new variable by this multiple, and multiply the respective
relations, including congruence moduli, by the appropriate positive scaling factors. The new variable
then has only unit coefficients up to sign. Split its residue modulo the common period of the
congruences. Among the lower bounds choose a greatest one by finitely many comparisons, try the first
candidate in the chosen residue at or above it, by offsets less than the period, and check all upper
bounds against it. With no lower bound, the residue class always meets the finitely many upper bounds.
Universal quantifiers follow by negation. Taking disjoint truth patterns and splitting residues thus
reduces to nonnegative integer tuples satisfying linear inequalities and congruences.

Each such set of tuples has a disjoint description as finitely many translates of freely generated
additive monoids in $\mathbb N^a$. Add uniquely determined nonnegative slack variables for the
inequalities. In the enlarged orthant, the equations and congruences have finitely many componentwise
minimal solutions. This finiteness holds because every infinite sequence in $\mathbb N^t$ has a
componentwise nondecreasing infinite subsequence, obtained by successively extracting in each
coordinate either a constant or a strictly increasing subsequence. The corresponding homogeneous
system likewise has finitely many minimal nonzero solutions. They generate all homogeneous solutions,
by subtraction and induction on the coordinate sum. Each original solution dominates a minimal
solution, and their difference is homogeneous. Hence every solution is represented by a choice of
base point and a nonnegative exponent tuple for this fixed list of generators. Keep only the
lexicographically first representation, with the base point index compared first. For each base
point the discarded exponent tuples form an upward-closed set, since the same increment can be added
to any lexicographically smaller representation. This set is a finite union of translated orthants,
by the same minimality argument. Splitting each coordinate at these finitely many thresholds and
subdividing bounded intervals into singletons leaves disjoint boxes made of singletons and infinite
rays of retained exponents. Their images give the asserted translates, with unique representations
even after the uniquely determined slacks are projected away. Such a finite list can be found by
enumeration and first-order tests of coverage, disjointness and uniqueness. Each translate
$\beta+\sum_i\mathbb N v_i$ contributes $q^{-|\beta|_1}\prod_i(1-q^{-|v_i|_1})^{-1}$, since each free
generator is nonzero. This proves both the rationality and the asserted relative computability of
the volume.

Finally, compute $\rank \mathsf{R}$ by rational arithmetic and enumerate finite class counts until
the rank in Theorem~\ref{res:M1} is reached. The finite ring operations on digit representatives can
themselves be tested by the same decision procedure. This terminates and gives a cutoff without a
smoothness assumption on the component maps.
\end{proof}

The decision procedure uses exact constants, whereas the impossibility result of
Theorem~\ref{res:M6} concerns access to only finitely many digits.
\section{Embedded finite schemes and moving divisors}\label{sec:embedded}
This section counts finite flat lifts of finite subschemes of the special fibre, first for
curvilinear subschemes of a smooth ambient scheme (Theorem~\ref{res:7}), then for divisors on curves
whose total space and special fibre may be singular (Theorem~\ref{res:8}). We write $|Y|$ for the set of closed points of a scheme $Y$ over $k$.

\begin{theorem}\label{res:7}
Let $X$ be of finite type over $A$ with special fibre $Y$, and let $b\ge1$. Suppose that the completed
local rings at the closed points $x$ of $Y$ satisfy
\[
\widehat{\mathcal O}_{X,x}\simeq A^{(x)}[[u_1,\ldots,u_b]],
\]
with $A^{(x)}$ as in Theorem~\ref{res:4}. This holds in particular if $X$ is smooth of relative
dimension $b$, and for the count over a fixed reduction it suffices to assume it on the support.

A fixed closed immersion into $Y$ of a curvilinear algebra of rank $n$ has exactly $q^{(r-1)bn}$
lifts to closed subschemes of $X\times_AA_r$ finite free over $A_r$. Under the uniform law on them,
which is compatible in $r$, the algebra with its residual identification has the law of
Theorem~\ref{res:4}. Every lift extends to the next precision, and if $X$ is separated and $A$ is
complete, every compatible tower of lifts is the reduction of a unique closed subscheme of $X$ finite
free over $A$.

For $r\ge2$ let $N_{n,r}$ be the number of good closed subschemes of $X\times_AA_r$ finite free of rank
$n$ over $A_r$. Then, with $z_x\coloneqq T^{d_x}$,
\begin{equation}\label{eq:4}
\sum_n q^{-(r-1)bn}N_{n,r}T^n=\prod_{x\in|Y|}\left(1+z_x+\frac{(Q_x^b-1)z_x^2}{Q_x(1-Q_x^{b-1}z_x)}\right).
\end{equation}
\end{theorem}

The factor $q^{-(r-1)bn}$ divides out the number of lifts of each fixed curvilinear reduction.

\begin{proof}
For smooth $X$ we use the local standard smooth presentation (\cite[Definition~10.137.5 and
Lemma~10.137.9]{Stacks}): a smooth algebra locally has equations with an invertible square Jacobian
minor of size the number of equations. In the completion at $x$, lift a generator of $k_x$ to a root of
a monic lift of its separable minimal polynomial, correcting the simple residual root successively;
this embeds $A^{(x)}$. Subtracting from the remaining free coordinates representatives in $A^{(x)}$ of
their residues gives $u_1,\ldots,u_b$. The dependent coordinates are then the unique power series with
the given residues solving the equations, since at each power of the maximal ideal one solves a linear
system with the invertible minor. The two resulting maps are inverse by the uniqueness of the simple
root and of the dependent coordinates. This also proves the smooth cotangent description in
Lemma~\ref{res:3}: over a general local base one first completes, which does not change the cotangent
space, and adjoining a simple residual root adds no cotangent direction.

Fix the residual algebra $C$, its module, its frame and the residual immersion. For every table lifting
the residual one, with algebra $B_r$, we count the morphisms $\Spec B_r\to X$ lifting the immersion.
Each local Artinian factor maps into a neighbourhood of its closed point $x$, and factors
through $\widehat{\mathcal O}_{X,x}$ because a power of the maximal ideal maps to zero. In the
completed chart the coefficient map is unique and the $b$ coordinates lift arbitrarily; equivalently,
in a smooth presentation $b$ corrections are free and the others are solved by the Jacobian minor.
At a step from precision $r$ to $r+1$ the kernels $\pi^rB_{r+1}\simeq C$ have cardinalities with
product $q^n$, by freeness, so each table continuation admits $q^{bn}$ continuations of the morphism.
Each morphism is a closed immersion: on affine opens isolating the special points the ring map is
surjective modulo $\pi$, hence surjective by Nakayama's lemma on the finite cokernel, and the
complement of the support has empty preimage.

A pair consisting of a table and a morphism is precisely an image together with a frame lifting the
fixed residual frame, and each image has $q^{(r-1)n^2}$ such frames. By Theorem~\ref{res:4} there are
$q^{(r-1)n^2}$ tables, each with $q^{(r-1)bn}$ morphisms, and cancelling the frames proves the count.
Since every table has the same number of morphisms, uniform images with uniform frames have uniform
tables, which gives the law with residual identification. Likewise, over a fixed framed image
each of the $q^{n^2}$ table continuations admits $q^{bn}$ morphism continuations, and each image
continuation has $q^{n^2}$ frame extensions. This proves that lifts extend and that the uniform laws,
including the induced law on towers, are compatible.

For~\eqref{eq:4}, note that Artinian local quotients of $\mathcal O_{Y,x}$ factor through a power of
the maximal ideal, so they are those of $k_x[[u_1,\ldots,u_b]]$; they glue independently, extending
each local quotient by the empty scheme away from its point. At length $e=1$ over $k_x$ there is one
quotient. For $e\ge2$ write $Q\coloneqq Q_x$. A curvilinear quotient of length $e$ is given by images
of the $u_i$ in $tk_x[t]/(t^e)$, which define a surjection exactly when some image has nonzero linear
term, by triangularity. Dividing the number of such tuples by the changes of generator, which act
freely on surjections, gives
\[
\frac{Q^{b(e-1)}-Q^{b(e-2)}}{(Q-1)Q^{e-2}}=\frac{Q^b-1}{Q-1}Q^{(b-1)(e-2)}
\]
quotients. Multiplying by the passing fraction $1-Q^{-1}$ of Theorem~\ref{res:4} for $e\ge2$ and summing over
lengths gives the local factor in~\eqref{eq:4}, since other reductions cannot pass by Theorem~\ref{res:1}. Only
finitely many points occur in bounded degree, because $Y$ is of finite type over $k$.

For effectivity, in both Theorems~\ref{res:7} and~\ref{res:8}, assume now that $A$ is complete and $X$
separated. At a point $x$ of the support, a compatible tower of finite free local quotients has as
inverse limit a finite free $A$-algebra $B$, since a compatible lift of a residual basis is a basis at
every level by reduction. The coordinate ring of an affine neighbourhood $U$ of $x$ maps onto
$B/\pi B$: its image is a finite-dimensional subalgebra of the local algebra $B/\pi B$, which contains
the inverse of each of its elements invertible in $B/\pi B$, because multiplication by such an element
is injective on it, and so it contains the image of $\mathcal O_{X,x}$. By Nakayama's lemma
$\mathcal O(U)\to B$ is onto, so $\Spec B$ is closed in $U$. It is closed in $X$ by separatedness: the
graph is closed in $\Spec B\times_AX$, and the projection to $X$ is finite. Distinct local pieces are
disjoint, since a nonempty intersection would be finite over $A$ and so have a special point. This
realizes the tower. It is unique because the kernels are determined by the reductions at all levels,
the finite modules involved being $\pi$-adically separated, and because neighbourhoods of the special
points cover the finite scheme.
\end{proof}

\subsection{Lifting a Cartier divisor}
For a curve, the embedded count requires only that the special subscheme be cut out locally by a
nonzerodivisor. A \emph{finite effective Cartier divisor} is a finite closed subscheme locally defined
by one nonzerodivisor.

\begin{theorem}\label{res:8}
Let $X$ be flat, separated and of finite type over $A$, with local dimension two on $X$ and one on
$Y=X_k$ at the closed points of $Y$. Let $D_0$ be a finite effective Cartier divisor on $Y$ of $k$-length
$N$. Then $D_0$ has exactly $q^{(r-1)N}$ lifts to closed subschemes of $X\times_AA_r$ finite flat over
$A_r$. Every lift extends to the next precision, and over complete $A$ compatible towers of lifts are
effective.

For $r\ge2$ the proportion of good lifts is the product $\prod_{x\in|D_0|}p_x$ of the following local
weights. If $X$ is singular at $x$, then $p_x=0$. If $X$ is regular and $Y$ singular at $x$, then
$p_x$ is $1$ or $0$ according as the local equation of $D_0$ has nonzero or zero class in the cotangent
space of $Y$. If $Y$ is regular at $x$ and $D_0$ has multiplicity $j$ there, then
$p_x=1-\ind_{j\ge2}/Q_x$.
\end{theorem}

For any actual law of lifts, the deterministic tests apply first, and~\eqref{eq:1} of
Theorem~\ref{res:1dist} applies at the variable points.

\begin{proof}
At finite precision we may replace $A$ by its completion. Let $H$ be the local ring at $x$ of this base
change, put $H_r\coloneqq H/\pi^rH$, and let $g_0\in H_1$ be a local equation of $D_0$. Flatness of a
cut with ideal $I$ gives $I\cap\pi H=\pi I$, so any $g\in I$ lifting $g_0$ satisfies $I=gH+\pi I$ and
generates $I$ by Nakayama's lemma (\cite[Tag~00DV]{Stacks}, for finite modules over a local ring). The
same holds in $H_r$, because the quotient is free over $A_r$ and the kernel of $\pi$ on a free
$A_r$-module is its image under $\pi^{r-1}$. Conversely, every lift of $g_0$ is a nonzerodivisor
modulo $\pi^r$, because $H$ is flat over $A$ and it acts as $g_0$ on each graded piece
$\pi^iH_r/\pi^{i+1}H_r\simeq H_1$. In $H$ itself this and Krull's intersection theorem
(\cite[Tag~00IP]{Stacks}, for powers of a proper ideal in a Noetherian local ring) show that $g$ is a
nonzerodivisor. Moreover $H/(g)$ is torsion-free: if $\pi a=gb$, then $g_0\bar b=0$, so $b=\pi b'$, and
cancelling $\pi$ gives $a=gb'$. The same cancellation gives flatness of $H_r/(g)$ over $A_r$, and it
applies before completion as well. Over the complete base the quotient $H/(g)$ is finite free: lift a
residual basis and expand any element in it successively modulo powers of $\pi$; the coefficients
converge in the base, and equality holds by \cite[Tag~00IP]{Stacks} in the quotient. Independence
follows by cancelling the smallest valuation of the coefficients and reducing. In particular the
truncated quotients are free.

To extend a lift from precision $r$ to $r+1$, multiply its generator by a unit so that it has the form
$g+\pi^rh$. Two choices give the same ideal if and only if $\bar h-\bar h'\in(g_0)$, because a
multiplier reduces to one modulo $\pi^r$ by the nonzerodivisor property, and multiplying by
$1+\pi^ru$ adds $\bar ug_0$ to the digit. At each step the local lifts thus form a torsor under
$\mathcal O_{D_0,x}$, and their cardinalities multiply to $q^N$ because
$N=\sum_x\dim_k\mathcal O_{D_0,x}$. Intrinsically, the difference of two continuations sends the
residual equation to the difference of their digits, a section of
$\Hom(\mathcal I_{D_0}/\mathcal I_{D_0}^2,\mathcal O_{D_0})$; changing the equation by a unit scales the
difference by the same residual unit. At a repeated regular point of $Y$ the residue in $k_x$ of the
uniform digit is uniform. Local choices glue uniquely, as the kernel of the map to the direct sum of
the local finite-length quotients, since localizing an affine containing the point modulo a power of
its maximal ideal changes nothing. Thus no linear equivalence condition is imposed on the moving
divisor. For complete $A$ the inverse-limit argument of Theorem~\ref{res:7} proves
effectivity.

For the weights, note that one equation kills at most one
cotangent dimension. Hence a singular point of $X$ cannot pass, and at a regular point of $X$ the
equation must have nonzero class. Killing $[\pi]$ gives the cotangent space of $Y$. So a regular point
of $Y$ is a regular point of $X$ with $[\pi]\ne0$, whereas at a singular point of $Y$ at which $X$ is
regular $[\pi]=0$ and the class of the equation is that of $g_0$. Lemma~\ref{res:3} now gives the list,
and the local digits are independent.
\end{proof}

\begin{proposition}\label{prop:c06:noncartier}
In Theorem~\ref{res:8}, suppose that $X$ is regular at the closed points of $Y$. Then a closed
subscheme of $X$ finite flat over $A$ whose special fibre is not Cartier is not good.
\end{proposition}

\begin{proof}
At a passing point $x$, a regular one-dimensional quotient of the regular local ring $H$ of $X$ at $x$
is cut out by one parameter $g$ (\cite[Tag~00NR]{Stacks}, regular quotient of a regular local ring;
\cite[Tag~00NQ]{Stacks}, regular parameters form a regular sequence). Its reduction is a nonzerodivisor:
$gh=\pi u$ implies $u=gv$ by flatness of $H/(g)$, and then $h=\pi v$, as $H$ is a domain.
\end{proof}

\begin{proposition}\label{prop:c06:etale}
In Theorem~\ref{res:8}, suppose that $A$ is complete and that every point of $D_0$ is smooth on $Y$.
Then the uniform tower of lifts of $D_0$ is generically étale almost surely, even in equal positive
characteristic.
\end{proposition}

\begin{proof}
At a point $x$ of multiplicity $e$, with $H$ as in the proof of Theorem~\ref{res:8}, choose $z\in H$ whose residue generates $k_x/k$, with monic minimal
polynomial $P$, such that $P(\bar z)$ is a parameter of the discrete valuation ring
$\mathcal O_{Y,x}$; if it lies in the square of the maximal ideal, add a parameter to $\bar z$ and use
$P'\ne0$ at the residue. Comparing orders of the powers of $P(\bar z)$ shows that $k[t]/(P^e)$ maps
injectively into the residual cut, hence bijectively by dimension. Every monic lift $f$ of $P^e$ thus
gives the cut $(f(z))$, with power basis in $z$ by reduction. Different relations give different
ideals, by uniqueness of the relation in this basis, and their numbers exhaust the counts of
Theorem~\ref{res:8}. The local relations in $z$ are therefore independent free monic lifts, and
Theorem~\ref{res:4} applies.
\end{proof}

For constrained families generic separability depends on the family, as the example $W^p-\pi$ in the
proof of Theorem~\ref{res:1} illustrates.

\subsection{Divisor series and prescribed multiplicities}
Because the weights of Theorem~\ref{res:8} are local, weighted counts of good lifts factor over the
closed points of $Y$.

\begin{corollary}\label{res:9}
In Theorem~\ref{res:8}, for each closed point $x$ let $I$ range over the local Cartier ideals of finite
colength, including the unit ideal, and put
$j(I)\coloneqq\length_{\mathcal O_{Y,x}}(\mathcal O_{Y,x}/I)$. Let $p_x(I)$ be the weights of
Theorem~\ref{res:8}, equal to one for the unit ideal, and fix residual local weights $w_x(I)$, equal to
one at the unit ideal. For a divisor $D$ with local ideals $I_x$ put $w(D)\coloneqq\prod_xw_x(I_x)$ and
$P(D)\coloneqq\prod_xp_x(I_x)$. Then the normalized good enumerator
$\sum_Dw(D)P(D)T^{\length_kD}[\mathcal O_Y(D)]$ is
\begin{equation}\label{eq:5}
\prod_x\sum_I w_x(I)p_x(I)T^{d_xj(I)}[\mathcal O_Y(D_{x,I})],
\end{equation}
where $D_{x,I}$ is the divisor supported at $x$ with ideal $I$. The brackets record line bundle classes
under tensor product and may be omitted, or replaced by any additive label: assign $\ell_x(I)$ in a
commutative monoid, zero on the unit ideal, and multiply formal symbols by $[a][b]=[a+b]$. This
includes joint profiles of classes and multiplicities. For $r\ge2$, the degree-$N$ coefficient times
$q^{(r-1)N}$ is the weighted count of good lifts at level $r$.

For uniform residual divisors and uniform lifts, dividing a coefficient by the corresponding
coefficient with $p_x=w_x=1$ gives the expected weighted good indicator. To condition on a residual
restriction, impose the same restriction in the unweighted denominator; nonnegative sampling weights
instead go into both series. All ratios require positive denominators. More generally, if residual
divisors are sampled from a restricted set with probabilities $\lambda(D)$, the numerator is
$\sum_D\lambda(D)w(D)P(D)$ with the actual conditional kernels, and a product coefficient may replace
this sum term by term only where those kernels and weights have the stated form.
\end{corollary}

\begin{proof}
Local ideals glue uniquely, since each equals the unit ideal away from its support. Colength $j$
forces containment of the $j$th power of the maximal ideal, by the descending filtration, so the
choices in bounded degree are finite. By Theorem~\ref{res:8} every residual divisor has the same
number of lifts. Multiply the local sums, extracting classes or retaining labels for later filtering.
Pointwise conditions delete terms of individual factors, whereas coupled conditions require extraction
after multiplication. Explicitly, for a uniform nonempty allowed set $\mathcal A$ of divisors of degree
$N$, let $G(S)$ and $H(S)$ denote the good and total coefficients restricted to $S$, with no extra
weights. For a profile $\mathcal R$, the joint, forward and reverse probabilities in this experiment
are $G(\mathcal A\cap\mathcal R)/H(\mathcal A)$, $G(\mathcal A\cap\mathcal R)/H(\mathcal A\cap\mathcal
R)$ and $G(\mathcal A\cap\mathcal R)/G(\mathcal A)$, respectively, when defined; this follows by summing
the probabilities of the individual divisors. If the sampling also includes non-Cartier cuts, their
mass enters the denominator and their passing mass must be accounted for separately.
\end{proof}

For a smooth curve $Y$ put $Z_Y(T)\coloneqq\prod_{x\in|Y|}(1-T^{d_x})^{-1}$. With $z_x\coloneqq
T^{d_x}$, the good local factor is $1+z_x+(1-Q_x^{-1})z_x^2/(1-z_x)=(1-z_x^2/Q_x)/(1-z_x)$, so without
class grading the good and total series are $Z_Y(T)/Z_Y(T^2/q)$ and $Z_Y(T)$. Restricting the
multiplicities to multiples of $a\ge2$ gives $Z_Y(T^a)/Z_Y(T^a/q)$ and $Z_Y(T^a)$, by summing
$1+(1-Q_x^{-1})\sum_{i\ge1}z_x^{ai}$; probabilities are ratios of coefficients. With class grading each
term of length $j$ carries $[\mathcal O_Y(x)]^j$.

\begin{example}\label{ex:c06:node}
For the split node $uv=\pi$ over residue size $Q$, the completed residual ring consists of pairs of
branch series with equal constants. The nonunit Cartier ideals are uniquely $(u^i+\lambda v^j)$ with
$i,j\ge1$ and $\lambda\in k_x^\times$: both branch series of a generator are nonzero, and dividing by
units normalized to constant one leaves their orders and leading ratio. These ideals of finite colength
descend through finite jets, since a lifted generator of the contracted ideal generates by Nakayama's
lemma (or one may use the displayed polynomial on the split chart). The basis
$1,u,\ldots,u^i,v,\ldots,v^{j-1}$ gives length $i+j$. The total surface is regular, and passage requires
$\min(i,j)=1$. Thus with $z\coloneqq T^{d_x}$ the good and total factors are $1+(Q-1)z^2(1+z)/(1-z)$
and $1+(Q-1)z^2/(1-z)^2$. Length four alone does not distinguish the types $(1,3)$ and $(2,2)$.
\end{example}

\section{Sections of a fixed line bundle}\label{sec:systems}
This section determines which changes in the vertical coefficients of local equations come from
global sections. Sections modulo $\pi^2$ and sections over $A$ differ even on smooth constant curves
(Example~\ref{res:10A}). We write $h^i$ for the dimension of coherent cohomology
$H^i$ over the ground field.

Let $X$ satisfy the hypotheses of Theorem~\ref{res:8}, let $L$ be a line bundle on $X$ with restriction
$L_0$ to $Y$, and consider sections whose zero schemes are finite flat cuts with Cartier special
divisor $D_0$. Let $E$ be the reduced union of the repeated regular points of $Y$ on $D_0$; by
Theorem~\ref{res:8} passage elsewhere is decided by $D_0$.

\begin{theorem}\label{res:10}
Fix a liftable residual section with Cartier zero scheme $D_0$ and one reference lift; if $X$ is
proper, every lift cuts out a finite flat subscheme. After the deterministic tests, the test values lie
in $L_0|_x$ for $x\in E$, and they vary affinely with the lift, the linear part being simultaneous
evaluation on $E$ of its direction. For genuine lifts, that is, sections of $L$ over $X$, the directions
form
\[
U_L\coloneqq \im(H^0(X,L)\longrightarrow H^0(Y,L_0));
\]
for sections on $X_{A_2}=X\times_A A_2$, above any residue admitting a level-two lift, they form all of
$H^0(Y,L_0)$.

Suppose that $X$ is proper. If $A$ is complete, Haar sections conditioned on a given nonempty residual
fibre have directions uniform on $U_L$. Moreover $U_L=H^0(Y,L_0)$ if $H^1(Y,L_0)=0$, and when the directions are
all of $H^0(Y,L_0)$, evaluation on $E$ has codimension
\begin{equation}\label{eq:6}
h^1(L_0(-E))-h^1(L_0).
\end{equation}
\end{theorem}

On nonproper models one counts only actual finite flat cuts, restricting the law if necessary. For any
specified family of sections, formulas~\eqref{eq:1}--\eqref{eq:2} of Theorem~\ref{res:1dist} apply with
its actual law of digits. For linear families the directions are as follows.

\begin{proposition}\label{prop:c06:family}
Let $A$ be complete, let $P$ be finite free with Haar input, and consider a translate of the image of
an $A$-linear map $\Phi:P\to H^0(X,L)$, conditioned on an attainable reduction. Before any further
selection of cuts, the directions are uniform on the reduction of
\[
\pi^{-1}\Phi(P_0),\qquad P_0\coloneqq \ker(P\longrightarrow H^0(Y,L_0)).
\]
Here $P_0$ is defined by the linear part, and the division is of sections, not of parameters.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{res:10} and Proposition~\ref{prop:c06:family}]
For proper $X$ the closed zero scheme is proper over $A$. Upper semicontinuity of fibre dimension for
proper morphisms (\cite[Tag~0D4I]{Stacks}) bounds its generic dimension by its special dimension, and
properness forces a component to be empty if its special fibre is. A proper morphism with finite fibres
over this Noetherian base is finite (\cite[Tag~02OG]{Stacks}), and flatness follows from the
cancellation in the proof of Theorem~\ref{res:8} at all special points. Properness is
needed: on $\mathbb A^1_A$, $t(1+\pi t)$ has an additional component with ring $K$.

In local trivializations a change by $\pi h$ adds $h(x)$ to the vertical coefficient, compatibly with
the transition units. The sheaf kernel of reduction is $\pi L\simeq L$, by flatness, and at level two
it is $\pi L/\pi^2L\simeq L_0$. By left exactness, the differences of genuine lifts are $\pi H^0(X,L)$,
whereas the differences of level-two lifts form the copy of $H^0(Y,L_0)$ in the kernel. Proper
coherent cohomology is finite over $A$ (\cite[Tag~02O6]{Stacks}, for proper schemes over a Noetherian
affine base). Hence $H^0(X,L)$ is finite free, being torsion-free, which gives uniform directions by
translation. If $H^1(Y,L_0)=0$, the cohomology sequence shows that $\pi$ is surjective on $H^1(X,L)$;
Nakayama's lemma kills that module and gives full reduction. The restriction sequence to the finite
scheme $E$ gives~\eqref{eq:6}, since a sheaf on a finite scheme has no higher coherent cohomology.

For the proposition, the attainable fibre in the parameters is a translate of the open subgroup $P_0$
with its normalized Haar law. Its differences map to sections divisible by $\pi$, by the same left
exactness; division is unique, and reduction after division kills $\pi^2P$. A homomorphism to a finite
group takes the uniform law to the uniform law on its image, since its fibres are equal. On a
nonproper model, restricting to actual finite cuts can reweight these directions.
\end{proof}

\begin{corollary}\label{cor:c06:average}
Let $X$ be proper. If residual Cartier sections are sampled uniformly from the entire set of such
sections and each has conditional good probability $P(D_0)$, the product of Theorem~\ref{res:8}, then
for weights depending only on the divisor the expected weighted good indicator is the coefficient
of~\eqref{eq:5} in the class $[L_0]$ divided by the number of represented divisors. If $Y$ is smooth,
proper and geometrically integral of genus $g$ and $N=\deg L_0$, this number is
$(q^{h^0(L_0)}-1)/(q-1)$ when nonzero, and for complete $A$ the product law holds for Haar lifts at
every nonzero residue when $\lceil N/2\rceil>2g-2$.
\end{corollary}

\begin{proof}
Each effective Cartier divisor $D_0$ of class $[L_0]$ gives sections through an isomorphism
$\mathcal O_Y(D_0)\simeq L_0$, all of them a torsor under $H^0(Y,\mathcal O_Y)^\times$ by cancellation of
the local equations. This proves the first assertion, even on nonreduced proper fibres, since the unit
group is finite by the finiteness of coherent cohomology over $k$. For smooth, proper, geometrically
integral $Y$ the units are $k^\times$: over an algebraic closure a nonconstant function would have
proper image in the projective line, equal to the whole line yet missing infinity, and constants
descend. Every nonzero section is Cartier, and $\deg E\le N/2$ gives $N-\deg E\ge\lceil
N/2\rceil>2g-2$, hence both vanishings $h^1(L_0)=h^1(L_0(-E))=0$ by Riemann--Roch and duality. In fact
$N-\deg E>2g-2$ suffices for a given section, and in nonnegative degree $N\ge4g-3$ suffices uniformly.
The codimension in~\eqref{eq:6} holds likewise with any subset of $E$, by the same exact sequence.

Explicitly, for a line bundle $\mathcal L$ on a proper smooth, hence Gorenstein, geometrically integral
curve we use \cite[Tag~0BS6]{Stacks}: $h^0(\mathcal{L})-h^1(\mathcal{L})=\deg\mathcal{L}+1-g$,
$h^1(\mathcal{L})=h^0(\omega_Y\otimes\mathcal{L}^{-1})$ and $\deg\omega_Y=2g-2$; negative degree has no
nonzero section. In Proposition~\ref{prop:c06:nodal} we apply these formulas to the smooth
normalizations of the geometric components.

Joint uniformity matters even when evaluation is surjective. For uniform nonzero binary quadratic forms
over $\mathbb F_2$, with failure probability $3/4$ instead of $1/2$ at each square, there are three
squares and four forms that pass automatically, so the expectation is $(4+3/4)/7=19/28$, not
$(4+3/2)/7=11/14$.
\end{proof}

\begin{example}\label{res:10A}
Genuine lifts above one residual section can all fail while level-two lifts pass with probability
$2/3$. On the constant model of $y^2=t^5-1$ over $A=\mathbb F_3[[\pi]]$ use
the infinity chart $w^2=z-z^6$, $z=1/t$, $w=z^3y$. The cover is finite free of rank two over the
projective line, smooth by simple branching, geometrically integral by a simple zero, and proper. Its
sections of the pullback of $\mathcal O(m)$ are $a(t)+yc(t)$ with degrees at most $m$ and $m-3$, by the
transition, and comparing dimensions at large $m$ with Riemann--Roch gives genus two. Let $P_\infty$ be
the section at infinity and $Q_1$ the section with $w=\pi$, $z-z^6=\pi^2$ and $z\in\pi A$; the iteration
$z\mapsto\pi^2+z^6$ converges, since differences acquire at least five factors of $\pi$. The sections are
Cartier, because subtracting the equations, whose $z$-derivative is a unit, shows that the difference in
$z$ is locally divisible by the difference in $w$. They meet in the special fibre but are distinct
generically. Put $L\coloneqq\mathcal O_X(P_\infty+Q_1)$, with defining section $s_*$.

On both fibres $2P_\infty$ is the fibre over infinity, its sections have basis $1,t$, and it is
canonical by duality and the degree-zero test ($h^1=1$). On the generic curve the only member of this
pencil through $P_\infty$ is $2P_\infty$, since a nonconstant linear polynomial in $t$ has a pole of
order two there. Hence $P_{\infty,K}+Q_{1,K}$ is not canonical, and $h^0(L_K)=1$ by the same formulas.
Every genuine section is an $A$-multiple of $s_*$: this holds over $K$, restriction is injective by
flatness, and a coefficient of negative valuation would make $s_*$ divisible by $\pi$ despite its
nonzero reduction. Above $\bar s_*$ the genuine sections therefore all fail, since both local factors
vanish at $P_{\infty,k}$. For the level-two sections above $\bar s_*$, however, $t$ as a section of
$\mathcal O(2P_{\infty,k})$ does not vanish at $P_{\infty,k}$, so the uniform passing probability is
$2/3$. The embedded cuts lift by Theorem~\ref{res:8}, though not necessarily in this bundle.
\end{example}

Properness of the model also enters the finiteness of the module of sections: adjoining a disjoint
generic affine line to a proper model leaves the special fibre unchanged but adds $K[t]$ to the global
functions.

\subsection{Interpolation on curves and the large-degree limit}
For a fixed smooth curve, the good probability of a section of large degree tends to an Euler product
over the closed points.

\begin{corollary}\label{res:11}
Let $X$ be proper over complete $A$, satisfying the hypotheses of Theorem~\ref{res:8}, with $Y$ smooth
and geometrically integral. For a line bundle $L$ on $X$ with $N\coloneqq\deg L_0$, the probability that
a Haar section of $L$ with nonzero reduction is good is, uniformly in $L$ as $N\to\infty$,
\[
Z_Y(q^{-3})^{-1}+O_Y((N+1)q^{-N}).
\]
\end{corollary}

\begin{proof}
There are $O_Y(q^d)$ effective divisors of degree $d$. Indeed, translating classes by multiples of a
fixed closed point of degree $\delta$ moves them into degrees $g$ through $g+\delta-1$, where all
classes are effective by Riemann--Roch and finitely many occur; and in degree $d\ge0$ we have
$h^0\le d+1$, by restriction to a representing divisor with kernel the constants, or by
ineffectivity. For large $N$, Corollary~\ref{cor:c06:average} gives the product law, and the reduction
is uniform among the nonzero sections. Expanding the product over reduced $E$ with $2E\le D_0$, each $E$
with $d\coloneqq\deg E\le N/2$ contributes
\[
(-1)^{\#|E|}q^{-d}\frac{q^{h^0(L_0(-2E))}-1}{q^{N+1-g}-1}.
\]
The ratio is $q^{-2d}+O_Y(q^{-N})$ by Riemann--Roch if $N-2d>2g-2$; otherwise both it and $q^{-2d}$ are
$O_Y(q^{-N})$, by the elementary bound. Summing the errors gives $O_Y((N+1)q^{-N})$, and the missing tail
of $\sum_Eq^{-3\deg E}$ is $O_Y(q^{-N})$. The signed absolutely convergent series
$\sum_E(-1)^{\#|E|}q^{-3\deg E}$ is the asserted reciprocal product.
\end{proof}

\begin{proposition}\label{prop:c06:nodal}
Keep the hypotheses of Corollary~\ref{res:11}, except that $Y$ is reduced and geometrically nodal, possibly with several geometric components, in place of smooth and geometrically integral, and
write $N_i$ for the
degree of the pullback of $L_0$ to the normalization of the $i$th geometric component, $g_i$ for its
genus and $b_i$ for the number of branches over nodes on it. If $\lceil N_i/2\rceil-b_i>2g_i-2$ for every
$i$, then the product law holds, the deterministic tests remaining.
\end{proposition}

\begin{proof}
Extend the field to its algebraic closure. By \cite[Tag~01XD]{Stacks} quasi-coherent cohomology is
computed by a cover with affine intersections; here a finite affine cover exists by separatedness, and
its \v Cech complex commutes with field extension. This also gives the affine vanishing used in
Theorem~\ref{res:10}. The reduced geometric curve is Nagata, being of finite type over a field
\cite[Tag~035B]{Stacks}. For a reduced Nagata scheme of dimension one, \cite[Tag~0C1R]{Stacks} gives finite
normalization and identifies the local quotient of the normalization by the original ring with the
corresponding quotient after completion and normalization. At a geometric node the completed ring
consists of pairs of series with equal constants; its normalization is the product of the two power
series rings, obtained by adjoining a branch idempotent and already integrally closed. Thus for
$\mathcal{L}=L_0$ and $\mathcal L=L_0(-E)$ the normalization sequence injects $\mathcal{L}$ into the
pushforward of its pullback, with quotient one fibre per node, by differences of branch values.

The Cartier section does not vanish identically on a component, so the degree spent on its smooth
repeated points gives $2\deg(E|_i)\le N_i$. On each normalization the pullback, even after subtracting
all branches, therefore has degree greater than $2g_i-2$ by the bound, and duality gives vanishing and
interpolation at all branches. Taking branch differences gives surjectivity onto the node quotient, so
$H^1(\mathcal{L})=0$ in both cases, the finite normalization computing cohomology on its affine inverse
images. Apply Theorem~\ref{res:10}.
\end{proof}

\begin{proposition}\label{prop:c06:boundary}
In Corollary~\ref{res:11}, let $g\ge2$ and $N=4g-4$. The only exceptions to surjective evaluation are
$D_0=2E$ with $E$ a reduced canonical divisor. For these, the conditional good probability is the free
product $P(D_0)$ plus
\begin{equation}\label{eq:7}
(-1)^{\#|E|}q^{-\deg E}(q\eta-1),
\end{equation}
where $\#|E|$ counts closed points and $\eta$ indicates simultaneous solvability of all failure
equations. Such exceptions exist for every $g\ge2$.
\end{proposition}

\begin{proof}
Here $H^1(L_0)=0$, and $\omega_YL_0^{-1}(E)$ has degree at most zero. A nonzero section requires degree
zero and triviality, hence $D_0=2E$ and $\mathcal O_Y(E)\simeq\omega_Y$, and conversely the defect is
then one. Every proper subset of $E$ gives zero defect. In the inclusion--exclusion expansion only the
last term changes, from the simultaneous mass $q^{-\deg E}$ to $\eta q^{1-\deg E}$, by~\eqref{eq:2};
this gives~\eqref{eq:7}.

For an example with all fibres split, take a finite field of characteristic greater than $2g+1$,
enlarged so that $g-1$ chosen distinct finite nonbranch values $a_i$ split on $y^2=x^{2g+1}+1$. Complete
this double cover by $w^2=z+z^{2g+2}$, $z=1/x$, $w=y/x^{g+1}$, and use the constant family over
$k[[\pi]]$. It is finite free of degree two over the projective line, smooth by the simple branch roots
and the invertible derivative away from them, and geometrically integral, since a simple zero rules out
a rational square. Sections of the pullback of $\mathcal O(m)$ are
$a_{\mathrm{pol}}(x)+yb_{\mathrm{pol}}(x)$ with degrees at most $m$ and $m-g-1$, respectively, by the
transition; large $m$ gives dimension $2m+1-g$ and hence genus $g$ by Riemann--Roch. For $m=2g-2$ take
$\prod_i(x-a_i)^2$. At the $2g-2$ split points the values use at most $g-1$ values of
$a_{\mathrm{pol}}$ and $g-2$ coefficients of $b_{\mathrm{pol}}$, so evaluation is deficient. The square
lifts as a square, giving $\eta=1$, and the probability is $(1-q^{-1})^{2g-2}+(q-1)q^{-(2g-2)}$.

For an example in mixed characteristic allowing nonsplit fibres, take $A=\mathbb Z_p$ with $p>3g$ and
$y^2=f(t)=\prod_{i=1}^{2g+1}(t-i)$, with the same transition at infinity, $w^2=z\prod_i(1-iz)$. Both
fibres are smooth of genus $g$ by the preceding chart argument. Take the pullback of $\mathcal O(2g-2)$
and the square of $\prod_{a=2g+2}^{3g}(t-a)$. Each of the $g-1$ unbranched fibres has algebra with basis
$1,y$, split or not, and the evaluations of $a_{\mathrm{pol}}(t)+yb_{\mathrm{pol}}(t)$ have ranks $g-1$
and $g-2$ in the two slots by polynomial interpolation ($b_{\mathrm{pol}}=0$ for $g=2$). Again $\eta=1$.
If $u$ of the fibres split there are $g-1+u$ closed points, so the sign in~\eqref{eq:7} is
$(-1)^{g-1+u}$, determined by the closed points rather than the geometric degree. For instance, $g=2$
and $p=7$ give $f(6)=120\equiv1$ (split), while $p=11$ gives $10$ (nonsplit).

In this example the Haar law is generically étale almost surely, even conditionally on the selected
ball. For $g=2$, a quadratic of full degree with distinct nonbranch roots gives a reduced pullback, an
open condition given by the nonvanishing of the leading coefficient, the discriminant and the resultant
with $f$. For $g\ge3$ require $a_{\mathrm{pol}}^2-fb_{\mathrm{pol}}^2$ to have degree $4g-4$ and simple
roots. This norm excludes a zero at infinity or a repeated zero anywhere: away from branch points orders
add over the two points, and at a branch point the two conjugate orders coincide and the pullback
doubles the order downstairs. The condition is nonempty: take $a_{\mathrm{pol}}=t^{2g-2}$ and a nonzero
constant $b_{\mathrm{pol}}$ whose square avoids the finitely many finite critical values of
$t^{4g-4}/f$ (nonconstant in characteristic zero, as $f(0)\ne0$); the degree is right since
$4g-4>2g+1$. The section coefficients range over a full ball by the two-chart description, so the
polynomial null-set argument in the proof of Proposition~\ref{res:c03:mass} applies.
\end{proof}
\section{Varying the line bundle}\label{sec:bundles}
We classify the affine spaces of section evaluations obtained by varying a line bundle while fixing a section of its reduction.
At level two the class of the bundle determines a coset modulo the image of evaluation, whereas for a bundle
over $A$ the evaluations can fill a smaller affine subspace of that coset.

Throughout, $A$ is complete and $X/A$ is flat, separated and of finite type with special fiber $Y$ of pure dimension one; write $X_j\coloneqq X\times_A A_j$.
Fix an invertible sheaf $L_0$ on $Y$ and a section $s_0$ of $L_0$ cutting out a finite effective Cartier divisor $D$ of length $N$ over $k$.
In particular $s_0$ identifies $(\mathcal O_Y(D),1)$ with $(L_0,s_0)$, where $1$ denotes the
defining section. A rigidified lift of the bundle to $X_j$ or $X$ includes an identification of its restriction to $Y$
with $L_0$, and isomorphisms must respect it.
We condition on the section $s_0$ itself, not on its projective class, and we keep the closed points labelled.
All dimensions are over $k$ unless specified otherwise.

Let $S$ be the set of regular points of $Y$ in $|D|$ of multiplicity at least two, and put $E\coloneqq\sum_{x\in S}x$. We use the spaces
\[
\secspace\coloneqq H^0(Y,L_0),\quad \obspace\coloneqq H^1(Y,L_0),\quad \picspace\coloneqq H^1(Y,\mathcal O_Y),\quad \deform\coloneqq H^0(D,L_0|_D),
\]
and the maps
\[
\markspace\coloneqq \bigoplus_{x\in S} L_0|_x,\qquad \resmark:\deform\twoheadrightarrow \markspace,\qquad
\ev:\secspace\to \markspace,\quad \evimage\coloneqq \ev(\secspace).
\]
The restriction $\resmark$ is onto because $\deform$ is the direct sum of the sections over the local Artinian pieces of $D$, each mapping onto the fiber at its closed point.

Consider a section lifting $s_0$ of a rigidified lift of $L_0$ to $X_j$, $j\ge2$, or to $X$.
At $x\in S$ choose a frame $v_x$ of $L_0$ near $x$ and a frame of the lifted bundle reducing to $v_x$, and let $f$ be any lift to $\mathcal O_{X,x}$ of the local equation of the section in that frame.
Lemma~\ref{res:B1} shows that the cotangent class of $f$ has the form $[f]=c_x[\pi]$ with $c_x\in k_x$ unique.
Define the \emph{section evaluation} at $x$ and the joint evaluation by
\[
\psi_x\coloneqq c_xv_x(x)\in L_0|_x,\qquad \psi\coloneqq(\psi_x)_{x\in S}\in\markspace.
\]
A rigidified bundle is \emph{compatible} if it admits a section lifting $s_0$, and
the \emph{support} of a compatible bundle is the set of joint evaluations of all its sections above $s_0$.

Lemma~\ref{res:B1} shows that the finite flat lifts of $D$ are Cartier divisors forming a tree, and that $\psi_x$ decides regularity at $x\in S$.
At two digits the compatible bundle classes form a torsor under
$\ker(\picspace\xrightarrow{s_0}\obspace)$, and by Theorem~\ref{res:B2} the offset of the support modulo $\evimage$ is a surjective affine
map whose linear kernel is $\ker(\picspace\xrightarrow{s_0} H^1(Y,L_0(-E)))$.
Every vector allowed by a class is realized by a genuine pair extending it (Corollary~\ref{cor:c07:counts}).
Lemmas~\ref{res:B3} and~\ref{res:B4} give exact failure laws and the stabilization of truncated supports.
For proper $X$, Theorem~\ref{res:B5} characterizes the genuine supports by persistence at arbitrarily high finite levels.
Under a surjectivity hypothesis Theorem~\ref{res:B6} gives a finite classification.
For a two-digit pair with evaluation $\psi$, let $\surv_2$ be the space of residual sections lifting in its bundle.
If the multiplication map $\picspace\to\Hom_k(\surv_2,\obspace)$ is onto, the supports of the genuine bundles extending the pair are exactly the sets
\begin{equation}\label{eq:B1}
\psi+\ev(U),\qquad k s_0\subseteq U\subseteq \surv_2,\qquad \dim U\ge \dim \secspace-\dim \obspace.
\end{equation}
By Proposition~\ref{res:B7} this includes every case with $h^1(L_0)\le1$ on a geometrically integral proper special curve. Independently, if
the generic fiber is geometrically integral of genus $g_K$ and $N\le g_K$, then every singleton is
attained, even preserving any prescribed compatible finite pair with that evaluation (Theorem~\ref{res:B8}).
Proposition~\ref{res:B9} shows that no uniform precision in a given genuine bundle determines
its law.
In each case the sections are sampled within a specified bundle.

\subsection{Embedded divisors and section evaluations}

The first lemma describes the lifts of $D$ and the regularity of their cuts.

\begin{lemma}\label{res:B1}
For every $j\ge1$, all finite flat embedded lifts of $D$ to $X_j$ are Cartier.
The successors of each such lift form a torsor under $\deform$, so each lift has $q^N$ successors.
Every compatible branch, that is, every sequence of such lifts to all $X_j$ each restricting to the previous one, is effective in $X$, uniquely as a finite flat embedded divisor, and for proper $X$ every actual section lifting $s_0$ cuts a finite flat Cartier divisor.
Regularity of the cut fails at a support point where the total space is singular.
At a singular point of $Y$ where the total space is regular, it holds if and only if the residual local
equation lies outside the square of the maximal ideal of the fiber.
At regular points of $Y$ simple zeros pass, and a point $x\in S$ passes precisely when $\psi_x\ne0$.
The first successor correction $n\in \deform$ changes $\psi_x$ by $\resmark(n)_x$.
\end{lemma}

\begin{proof}
At $x\in|D|$ put $\Theta\coloneqq \mathcal O_{X,x}$ and $\Theta_0\coloneqq \Theta/\pi \Theta$, and let $f_0$ be a generator of the residual ideal.
Let $f\in \Theta$ be any lift of $f_0$. If $fa=0$, then $f_0\bar a=0$, so $a\in\pi \Theta$; cancelling $\pi$, a nonzerodivisor by flatness, and repeating shows that $a$ lies in every $\pi^i\Theta$, and Krull's intersection theorem (\cite[Tag~00IP]{Stacks}, a finite module over a Noetherian local ring and a proper ideal) gives $a=0$.
The same induction shows that $f$ is injective modulo $\pi^j$.
If $\pi a=fa'$, then $f_0\bar a'=0$, so $a'\in\pi \Theta$ and hence $a\in(f)$.
Thus $\Theta/(f)$ is $\pi$-torsion-free.
Lifts of a $k$-basis of $\Theta_0/(f_0)$ form bases of the lifted quotient modulo $\pi^j$ by successive
reduction and cancellation. They also form a basis of $\Theta/(f)$ over $A$: the coefficients of successive approximations converge by completeness of
$A$, and the remainder vanishes by \cite[Tag~00IP]{Stacks}.
Conversely, the ideal of a flat cut reduces to $(f_0)$, because flatness of the quotient keeps the inclusion injective after tensoring with $k$.
Nakayama's lemma (\cite[Tag~00DV]{Stacks}, a finite ideal in the local Noetherian ring) then gives a single generator lifting $f_0$.

Matching generators by units, the successors of a lift with local equation $f$ have equations $f+\pi^j h$ modulo $\pi^{j+1}$.
If two of them define the same ideal, the comparing unit is $1$ modulo $\pi^j$ by cancellation of $f$, so the free difference is $\bar h\bmod(f_0)$.
Scaling $f_0$ scales that difference in the same way, so it is the value on $f_0$ of a map $\mathcal
I_D/\mathcal I_D^2\to\mathcal O_D$, that is, a section of $L_0|_D$.
These local choices glue independently, by taking the kernel of the maps to the finite length stalk quotients.
On an affine open containing a point these quotients are already quotients of the affine ring, since localization
changes nothing modulo a power of its closed maximal ideal.
This proves the successor claim, with the convention of adding the correction.

For a branch, take at each $x$ the inverse limit $R_x$ of the successive local quotient rings.
Compatible lifts of a residual basis show that $R_x$ is $A$-free of the indicated rank and recovers every level.
It is local by completeness and locality modulo $\pi$.
An affine neighborhood ring maps onto it by surjectivity modulo $\pi$ and Nakayama's lemma on the finite $A$-module cokernel.
The resulting immersion is closed in $X$: its graph is closed by separatedness (\cite[Tag~01KS]{Stacks}), and the
projection from the product with this finite scheme is finite, hence closed (\cite[Tag~01WM]{Stacks}
for integral morphisms); use the neighborhood and the complement of the image.
Distinct pieces cannot meet, since a nonempty closed subset of either local spectrum contains its special point.
Their union is Cartier by the local generator argument, because every point of the union specializes to a special point.
Uniqueness follows from \cite[Tag~00IP]{Stacks} on each local quotient and coherence near the support.
For a section on proper $X$, its zero scheme is proper with finite special fiber, hence finite by
\cite[Tag~02UP]{Stacks}, because a neighborhood of the closed base point is the entire base.
The local calculations give flatness and the Cartier property there, hence everywhere on this finite cut.

The ring $\Theta$ has dimension two: $(\pi,f)$ is an ideal of definition, giving the upper bound by
\cite[Tag~00KQ]{Stacks} for Noetherian local rings, and a prime chain of length one modulo $\pi$
extends downward because $\pi$ lies in no minimal prime.
Similarly $\Theta/(f)$ has dimension one.
Its cotangent dimension equals that of $\Theta$ minus the dimension spanned by $[f]$.
Thus the cut passes at $x$ if and only if $\Theta$ is regular and $[f]\ne0$.
In regular $\Theta$, killing $[\pi]$ gives the fiber cotangent space, so $[\pi]=0$ precisely at singular fiber points.
Conversely, at regular fiber points a parameter together with $\pi$ generates the maximal ideal,
so $\Theta$ is regular, and the fiber local ring is a DVR (\cite[Tag~00PD]{Stacks}).
These facts give the deterministic tests.
At a repeated regular point $x$ the image of $[f]$ in the fiber cotangent space is zero.
Hence $[f]=c_x[\pi]$ for a unique $c_x$, and $x$ passes precisely when $c_x\ne0$. A change of frame multiplies $c_x$ and $v_x(x)$ by inverse factors,
so $\psi_x$ depends only on the rigidified pair at level two. Replacing $f$ by $f+\pi h$ adds
$\bar h(x)v_x(x)$ to $\psi_x$, which gives the asserted restriction map.

To compare with Theorem~\ref{res:1}, write $\bar f=u t^{e_x}$ in $\Theta_0$, with $t$ a local parameter and $u$ a unit,
and take the image of $t$ as the residual generator $t_x$ of the cut. For lifts $\widetilde u,\widetilde t$ in $\Theta$ write
$f=\widetilde u\widetilde t^{e_x}+\pi h$. Since $e_x\ge2$, we have $c_x=\bar h(x)$.
In the quotient by $f$ we have $\widetilde t^{e_x}=-\pi h/\widetilde u$, so the test value and the section evaluation satisfy
\[
b_x=-\frac{c_x}{u(x)},\qquad \psi_x=-u(x)b_xv_x(x).
\]
For an embedded lift we use its defining pair with the prescribed residual identification.
At finite precision this test determines regularity of every extension over $A$.
\end{proof}

Let $\ind_{\mathrm{det}}$ denote the indicator that all deterministic tests pass.
A finite flat cut is regular precisely when $\ind_{\mathrm{det}}=1$ and $\psi_x\ne0$ for all $x\in S$.
By Theorems~\ref{res:1} and~\ref{res:4}, its algebra over our complete DVR is then a product of DVRs,
and for an \'etale generic algebra regularity is equivalent to maximality.

\subsection{The class map, including its kernel}

The cohomology of $Y$ describes the compatible bundles at level two and their supports.
By Lemma~\ref{res:B1} and surjectivity of $\resmark$ there is a level-two embedded lift of $D$ with $\psi=0$; we fix one, and
its defining rigidified bundle serves as origin. Let
\[
\delta:\deform\longrightarrow \picspace\quad\text{from}\quad
0\to\mathcal O_Y\xrightarrow{s_0} L_0\to L_0|_D\to0
\]
be the connecting map.

\begin{theorem}\label{res:B2}
The rigidified two-digit bundle classes are parametrized by $\picspace$, with the origin at $0$.
The compatible classes form the subspace $\picspace_0\coloneqq\im
\delta=\ker(\picspace\xrightarrow{s_0}\obspace)$.
For $\alpha=\delta n$ the support is $\resmark(n)+\evimage$, and there is an exact sequence
\begin{equation}\label{eq:B2}
0\to\ker(\picspace\xrightarrow{s_0}H^1(Y,L_0(-E)))\to \picspace_0
\xrightarrow{\ \beta\ } \markspace/\evimage\to0,\qquad \beta(\delta n)=\resmark(n)\bmod \evimage.
\end{equation}
\end{theorem}

\begin{proof}
We use affine covers with affine intersections, available by separatedness, which compute
quasi-coherent cohomology by \cite[Tag~01XD]{Stacks}.
Choose frames in which the origin section has coefficients $\sigma_i=t_{ij}\sigma_j$.
In comparing bundles we choose frames with identical reductions, lifting the residual units locally, so the transition ratios are $1+\pi a_{ij}$, with $a_{ij}\in\mathcal O_Y$ by flatness.
Their multiplication is addition of cocycles, frame changes inducing the identity give exactly the coboundaries, and any such cocycle twists the origin.
This identifies the classes with $\picspace$ without assuming a splitting of the thickening.

A section of the twisted bundle lifting $s_0$ has equations $\sigma_i+\pi h_i$, and the ratios of the new transitions to the old satisfy
\[
\bar h_i-\bar t_{ij}\bar h_j=a_{ij}\bar\sigma_i.
\]
The $\bar h_i$ in residual frames restrict to the correction $n$ on $D$, and the displayed formula computes
$\delta n$ with the \v Cech differential ``first minus transported second''.
Conversely, a lifted section gives a Cartier cut by the local calculation of Lemma~\ref{res:B1}, since off $D$ it is a unit on the thickening.
Its bundle and section are canonically isomorphic to the defining pair: locally send the defining
frame to the frame in which the equation was taken.
On $Y$ the map sends the residual defining section to $s_0$ and is unique by cancellation, so it preserves the identification.
Hence the bundle of class $\alpha$ carries a section above $s_0$ with correction $n$ if and only if $\alpha=\delta n$.
The long exact sequence gives $\picspace_0=\im\delta$ and $\ker\delta=\im(\secspace\to \deform)$, whose image under $\resmark$ is $\evimage$.
The support of the class $\delta n$ is therefore $\resmark(n+\ker\delta)=\resmark(n)+\evimage$, and $\beta$ is onto because $\resmark$ is.
The kernel of $\beta$ is $\delta(\ker\resmark)$, by subtracting a residual section.
Finally, the quotient $L_0(-E)/s_0\mathcal O_Y$ is the kernel of $L_0|_D\to L_0|_E$, and naturality of the boundary gives precisely \eqref{eq:B2}.
\end{proof}

\begin{corollary}\label{cor:c07:counts}
Every compatible level-two class contains exactly $|\ker\delta|$ embedded lifts, and each
vector in its support occurs on $|\ker\delta\cap\ker\resmark|$ of them.
The space $\picspace_0$ is finite even if $\picspace$ is not, and each coset occurs for exactly $|\ker\beta|$ classes.
If the bundle may be chosen along with the section, every prescribed finite pair above $s_0$, in particular every level-two pair, extends to a genuine pair.
\end{corollary}

\begin{proof}
The embedded lifts in the class $\delta n$ are the $n'\in n+\ker\delta$, with evaluations $\resmark(n')$, so the counts are sizes of linear fibers, and $\picspace_0=\delta(\deform)$ is finite.
For the extension, extend the embedded cut by Lemma~\ref{res:B1} and take its defining pair, using the isomorphism of the proof of Theorem~\ref{res:B2} at the prescribed level.
\end{proof}

Without the residual identification, differences in $\picspace$ must be taken modulo the
image of the boundary of $H^0(Y,\mathcal O_Y^*)$ for $1\to 1+\pi\mathcal O_{X_2}\to\mathcal
O_{X_2}^*\to\mathcal O_Y^*\to1$, because allowing a common residual unit in the local frame changes adds the
ratios of its local lifts.
This image is zero when the units lift, in particular for proper geometrically integral $Y$, whose
global functions are $k$ (\cite[Tag~04L2]{Stacks}).
The classification of sections below uses rigidified lifts.

\subsection{Exact laws and the all-degree classification}

Let $L_j$ be a rigidified bundle on $X_j$, $j\ge2$, write $L_i$ for its restrictions, and define the spaces of surviving sections by
\[
\surv_i\coloneqq\im\bigl(H^0(X_i,L_i)\to \secspace\bigr),\qquad 1\le i\le j.
\]
Thus $\surv_1=\secspace$.
For an affine subspace $\suppspace=\psi+\mathcal U$ of $\markspace$ with direction space $\mathcal U$, the subscript $T$ denotes joint projection to the coordinates in $T\subseteq S$. Put
\begin{equation}\label{eq:B3}
I_T(\suppspace)\coloneqq \frac{\ind_{-\psi_T\in \mathcal U_T}}{|\mathcal U_T|},\qquad T\subseteq S,
\end{equation}
including $I_\varnothing=1$.

\begin{lemma}\label{res:B3}
Fix a reference section of $L_j$ above $s_0$ with evaluation $\psi$.
The section evaluations of the sections of $L_j$ above $s_0$ form the support $\suppspace_j\coloneqq \psi+\ev(\surv_{j-1})$.
For a genuine bundle $L$ with reference section, the support is $\suppspace_\infty\coloneqq \psi+\ev(U_L)$, where $U_L$ is the reduction image in Theorem~\ref{res:10}.
All these sets lie in the coset prescribed by \eqref{eq:B2}.
Under the uniform law on a support $\suppspace$, the probability of failure precisely on $T$ among the points of $S$ is $\sum_{T'\subseteq S\setminus T}(-1)^{|T'|}I_{T\cup T'}(\suppspace)$, and
the all-regular probability is
\begin{equation}\label{eq:B4}
\ind_{\mathrm{det}}\sum_{T\subseteq S}(-1)^{|T|}I_T(\suppspace).
\end{equation}
Two supports give the same labelled failure law if and only if all the numbers \eqref{eq:B3} agree.
\end{lemma}

\begin{proof}
Differences of sections at level $j$ are sections of the kernel of reduction to $L_0$, which is $\pi L_j\simeq L_{j-1}$ via multiplication by $\pi$.
For genuine sections the difference is $\pi t$ for a unique global section $t$, by flatness and left exactness.
Lemma~\ref{res:B1} shows that adding $\pi t$ adds $\ev(\bar t)$ to the evaluation, which gives both supports.
Among the $|\mathcal U|$ equally likely evaluation vectors, those vanishing on $T$ form a set of size
$|\mathcal U|/|\mathcal U_T|$ when nonempty, so $I_T$ is the probability of failure on all of $T$.
Inclusion--exclusion gives both formulas, and conversely summing the exact probabilities over supersets
recovers $I_T$.
\end{proof}

If $Y$ is proper, all truncated section sets here are finite: filter them successively by $\pi$ and use the
finiteness of $\secspace$, which holds by proper coherent finiteness over the field (\cite[Tag~02O6]{Stacks}).
For uniform sections in the fiber above $s_0$ the denominator is $|H^0(X_{j-1},L_{j-1})|$, which at two digits is $q^{\dim \secspace}$, and
the evaluations are uniform on the support because all fibers have the same size.
For proper $X$, the module $H^0(X,L)$ is finite over the Noetherian ring $A$ by \cite[Tag~02O6]{Stacks} and torsion-free by flatness, hence free.
We use normalized additive Haar measure on the coset of $\pi H^0(X,L)$ above $s_0$, equivalently Haar measure conditioned on the
reduction $s_0$, of mass $1/|U_L|$. Its second digits are uniform on $U_L\simeq H^0(X,L)/\pi$,
as also follows from independent uniform digits in a basis.
Choosing uniformly among the $|\picspace_0|$ compatible two-digit classes and then uniformly within
the resulting support gives the uniform law on $\markspace$ by \eqref{eq:B2}, and
even without properness one can use uniform embedded choices in each class for this assertion.
No uniform law is presumed on infinite section spaces.
For a different law one replaces \eqref{eq:B3} by the actual probability that the evaluations vanish on $T$.
Mixtures require their own weights, since the formulas use joint uniformity: surjectivity onto the separate coordinates, or full support, does not replace it.

The truncated supports stabilize as soon as the torsion of $H^1$ is killed.

\begin{lemma}\label{res:B4}
Let $X$ be proper and $L$ genuine. If $\pi^m$ kills the torsion of $H^1(X,L)$, then $\surv_i=U_L$ for $i\ge m+1$,
and in particular $\suppspace_j=\suppspace_\infty$ for $j\ge m+2$.
If $\obspace=0$, every genuine lift of $L_0$ admits all residual sections and has $U_L=\secspace$.
\end{lemma}

\begin{proof}
The module $H^1(X,L)$ is finite by \cite[Tag~02O6]{Stacks}, so such an $m\ge0$ exists.
For $t$ a section modulo $\pi^i$, the connecting class $\partial_i(t)\in H^1(X,L)$ of reduction modulo $\pi^i$ is killed by $\pi^i$,
and $\partial_1(\bar t)=\pi^{i-1}\partial_i(t)$: take local lifts, subtract them on overlaps, and divide
the differences by $\pi^i$ and by $\pi$ respectively.
Thus $\partial_1(\bar t)=0$ for $i\ge m+1$, which is exactly the lifting criterion to $X$.
The reverse inclusion $U_L\subseteq\surv_i$ holds by reduction.
When $\obspace=0$, multiplication by $\pi$ on $H^1(X,L)$ is onto by the same long exact sequence, so this module vanishes by Nakayama's lemma.
\end{proof}

By Lemma~\ref{res:B1} the embedded lifts of $D$ form a rooted tree, whose \emph{vertices} at level $j$ are the lifts to $X_j$; we label each vertex by the truncated support of its defining bundle.

\begin{theorem}\label{res:B5}
On any of the models above, enumerate the $q^{(j-1)N}$ embedded vertices $D_j$ of Lemma~\ref{res:B1} for each $j\ge2$.
At a vertex use $L_i\coloneqq \mathcal O_{X_i}(D_i)$ with the fixed residual identification, and label it
\begin{equation}\label{eq:B5}
\suppspace_j(D_j)\coloneqq \psi(D_2)+\ev(\surv_{j-1}).
\end{equation}
These labels are precisely the truncated supports as the level-$j$ bundle varies.
For proper $X$, a candidate affine subspace $\suppspace\subseteq \markspace$ occurs as a genuine
support if and only if some vertex labelled $\suppspace$ has descendants labelled $\suppspace$
at arbitrarily large depths.
For prescribed initial embedded data one restricts to the corresponding subtree, and for a prescribed
compatible initial bundle one takes the union over its embedded vertices.
If $X$ is proper and $\obspace=0$, the genuine supports are exactly all cosets of $\evimage$, each assigned by \eqref{eq:B2}.
\end{theorem}

\begin{proof}
The defining-pair argument in the proof of Theorem~\ref{res:B2} and Lemma~\ref{res:B3} give \eqref{eq:B5} and exhaustion.
Along a branch the evaluation vector is fixed and the spaces $\surv_i$ decrease, so the labels decrease.
Every genuine pair on proper $X$ gives such a branch, and Lemma~\ref{res:B4} gives eventual equality with its support,
proving necessity. Conversely, from the specified vertex choose a child with arbitrarily deep
descendants of the given label, which is possible by finite branching.
Nesting forces the child itself to have that label. Repeat; Lemma~\ref{res:B1} realizes the resulting branch, and Lemma~\ref{res:B4} identifies its genuine support.
For initial bundle data, any matching rigidified isomorphism at the initial level transports the
defining section without changing $s_0$ or the evaluation vector.
The case $\obspace=0$ follows from Lemma~\ref{res:B4} and Corollary~\ref{cor:c07:counts}.
\end{proof}

The descendant condition refers to one starting vertex, so it tests persistence along a branch rather
than occurrence at unrelated levels. To classify directions before evaluation, one uses the labels $\surv_j$
instead of $\suppspace_j$, together with the evaluation vector fixed at level two.

For nonproper $X$, formula~\eqref{eq:B5} classifies truncated supports, Corollary~\ref{cor:c07:counts}
realizes finite pairs over $A$, and Lemma~\ref{res:B3} gives the support of each fixed genuine bundle with a reference section.
The descendant criterion of Theorem~\ref{res:B5} also holds for bundles with a finite flat reference cut
if, for each such defining bundle $L$, some $\pi^m$ kills the $\pi$-primary torsion in $H^1(X,L)$.
Indeed, the connecting-map argument of Lemma~\ref{res:B4} gives $\surv_i=U_L$ for $i\ge m+1$
on that branch, so $m$ may depend on $L$.

On a nonproper model the section evaluations together with the deterministic tests determine regularity at the points of $D$, but the cut of a section over $A$ can be larger than its branch.
For example, on $\mathbb A^1_A$ the lift $t(1+\pi t)$ of $t$ cuts out an extra component
$\Spec K$, because $1+\pi t$ vanishes at $t=-1/\pi$ but is a unit in every truncation.
For a law on finite flat cuts one restricts to sections whose actual cuts are finite flat.

The support classification is finer than the classification by zero sets. In a
one-coordinate $\mathbb F_3$-space the two singleton supports $\{1\}$ and $\{2\}$ give different
distributions of evaluations but identical zero incidences.
The distinction also occurs geometrically: in the defect-one case of Proposition~\ref{prop:c07:defect},
distinct nonzero cosets, whenever there are at least two, give the same failure law.

\subsection{A finite classification by simultaneous lifting}

For a fixed compatible bundle at level $j$, the distribution of sections involves
$\surv_{j-1}$ in \eqref{eq:B5}, since the difference of two sections is divisible by $\pi$.
In contrast, a genuine bundle extending this one has $U_L$ no larger than $\surv_j$, since its sections themselves must lift to level $j$.
When we prescribe a finite pair, a genuine extension is a bundle together with at least one section extending that pair,
and its support always refers to all sections of that bundle above $s_0$.
If instead the sampled sections must extend the prescribed section modulo $\pi^j$, $j\ge2$, their evaluation vector is already fixed.

Obstruction maps compute the surviving sections. For the reductions of a pair put $\Gamma_i\coloneqq H^0(X_i,L_i)$ and $\Gamma_0\coloneqq 0$.
For each chosen extension $L_{i+1}$ by one level define
\[
o_i:\Gamma_i\to \obspace
\]
as the connecting map of $0\to L_0\xrightarrow{\pi^i}L_{i+1}\to L_i\to0$.
In frames it is the differences of local lifts (first minus transported second) divided by $\pi^i$ and reduced.
Its image is a $k$-space, since the map is $A$-linear with target killed by $\pi$, and its kernel is exactly the liftable sections.
Write $h\coloneqq\dim \secspace$ and $c\coloneqq\dim \obspace$, and for a level-$j$ pair consider the multiplication map
\begin{equation}\label{eq:B7}
\mu_{\surv_j}:\picspace\longrightarrow\Hom_k(\surv_j,\obspace),\qquad a\longmapsto(t\mapsto a t).
\end{equation}

\begin{theorem}\label{res:B6}
Assume $X$ proper, and fix a level-$j$ pair above $s_0$, $j\ge2$, with evaluation $\psi$.
Every genuine extension of this pair satisfies
\begin{equation}\label{eq:B6}
k s_0\subseteq U_L\subseteq \surv_j,\qquad \dim U_L\ge h-c.
\end{equation}
If the map $\mu_{\surv_j}$ of \eqref{eq:B7} is onto, then every subspace $U$ as in \eqref{eq:B6} occurs as $U_L$ for a genuine extension preserving the prescribed pair.
Thus \eqref{eq:B1} holds with $\surv_j$ in place of $\surv_2$.
For extensions of the bundle alone, $\psi$ ranges over the entire support \eqref{eq:B5}, with $\surv_j$ fixed.
\end{theorem}

\begin{proof}
Let $I_i\coloneqq o_i(\pi \Gamma_{i-1})$, where $\pi \Gamma_{i-1}$ denotes the injected copy of $\Gamma_{i-1}$ in $\Gamma_i$, that is, the entire kernel of reduction to $\secspace$.
Then $I_1=0$, and for $i>1$
\[
I_i=\im o_{i-1},
\]
since for a section of $\Gamma_{i-1}$ we may multiply its local lifts by $\pi$ before taking differences.
Consequently $o_i$ induces a linear map $\surv_i\to \obspace/I_i$ with kernel $\surv_{i+1}$: vanishing
modulo $I_i$ permits subtraction of a section with zero first digit that kills the obstruction.
Induction starting at $\surv_1=\secspace$ gives
\begin{equation}\label{eq:B9}
\dim I_i=h-\dim \surv_i,\qquad \dim\im o_i=h-\dim \surv_{i+1}.
\end{equation}
For a genuine extension it gives $\dim\surv_{i+1}\ge h-c$ for all $i$, so Lemma~\ref{res:B4} proves the bound in \eqref{eq:B6}; the inclusions hold because the genuine section reduces to $s_0$ and sections over $X$ restrict to $X_j$.
The formula also shows that $I_j$ is known before choosing level $j+1$.

An extension of the pair by one level exists by Lemma~\ref{res:B1}.
Starting with its bundle, multiply the transition functions by $1+\pi^i a_{uv}$ for a representative
cocycle of $a\in \picspace$ on an affine trivializing cover.
Flatness identifies the last ideal with $\mathcal O_Y$. The new transitions satisfy the cocycle
identity, keep the old level, and change $o_i(t)$ by $-a\bar t$, as direct subtraction shows.
This argument works in mixed characteristic without a coefficient field.

Now let $U$ be as in \eqref{eq:B6}. Choose a basis of $U$ beginning with $s_0$, extend it to a basis of $\surv_j$, and choose representatives
in $\Gamma_j$, using the specified section for $s_0$.
The number of added vectors is at most $c-\dim I_j$ by \eqref{eq:B6} and \eqref{eq:B9}.
Since $\mu_{\surv_j}$ is onto, we may twist the provisional extension so that the obstructions of the chosen representatives of $U$
are zero and those of the added representatives are independent modulo $I_j$;
the prescription uses only the chosen representatives of a basis of $\surv_j$.
This gives $\surv_{j+1}=U$, and the actual chosen representatives of $U$ lift.
At every subsequent step we start from an extension of the latest defining pair and twist it to make the
obstructions of all the chosen lifts of the basis of $U$ zero.
This is possible since $\mu_{\surv_j}$ restricts onto $\Hom(U,\obspace)$.
The resulting pairs are compatible and their cuts form a branch.
The defining isomorphisms at each stage are compatible by cancellation, so Lemma~\ref{res:B1} and
Lemma~\ref{res:B4} give a genuine defining bundle with $U_L=U$, because no larger space can
survive level $j+1$.
It extends the specified pair, as required.
The last assertion holds because $\surv_j$ depends only on the bundle.
\end{proof}

When $\mu_{\secspace}$ is onto, all the required data already come from the finite set $\deform$ of corrections at level two.
Let $o_*\coloneqq o_1$ be the obstruction to lifting residual sections in the origin bundle of Theorem~\ref{res:B2}.

\begin{corollary}\label{cor:c07:level2}
Assume $X$ proper and $\mu_{\secspace}$ onto. For each $n\in\deform$, the level-two bundle of class $\delta n$ carries a section with evaluation $\psi=\resmark(n)$, and
\begin{equation}\label{eq:B8}
\surv_2=\ker\big(o_* - \mu_{\secspace}(\delta n):\secspace\to \obspace\big).
\end{equation}
Equations \eqref{eq:B1}, \eqref{eq:B3}, \eqref{eq:B4} and \eqref{eq:B8} therefore solve the genuine problem by finite linear algebra in this case.
\end{corollary}

\begin{proof}
By Theorem~\ref{res:B2} the bundle of class $\delta n$ is the origin twisted by $\delta n$, and its section with correction $n$ has evaluation $\resmark(n)$ because the origin has $\psi=0$.
The twisting computation in the proof of Theorem~\ref{res:B6} gives \eqref{eq:B8}, and Theorem~\ref{res:B6} applies because the restriction $\mu_{\surv_2}$ of $\mu_{\secspace}$ is onto.
\end{proof}

It suffices to check that $\mu_{\surv_j}$ is onto for each $\surv_j$ separately, even when $\mu_{\secspace}$ is not surjective.
Surjectivity is not needed when the bound in \eqref{eq:B6} is attained: for a compatible two-digit bundle with $\dim \surv_2=h-c$, \eqref{eq:B6} forces $U_L=\surv_2$ for every genuine pair extension.
For each $\psi$ in its two-digit coset, choose a section with that evaluation and extend the pair by
Corollary~\ref{cor:c07:counts}. Thus all the supports $\psi+\ev(\surv_2)$ so described occur.

An incompatible bundle can satisfy the same dimension equality.
On a constant smooth proper elliptic curve take $L_0=\mathcal O_Y$ and $s_0=1$, so $h=c=1$.
Twist the trivial level-two bundle by $1+\pi a_{ij}$ for a \v Cech cocycle of nonzero class $a\in H^1(Y,\mathcal O_Y)$.
As in the proof of Theorem~\ref{res:B6}, the twist changes $o_1(t)$ by $-a\bar t$.
Thus the obstruction to lifting $1$ is $-a\ne0$, and $\surv_2=0$ has dimension $h-c$.
In general, the same correction $n$ determines both the evaluation $\psi=\resmark(n)$ and the space $\surv_2$ in \eqref{eq:B8}.

\subsection{Explicit ranges, including the defect-one boundary}

Duality on the special curve makes the hypotheses of Theorem~\ref{res:B6} explicit.
For $T\subseteq S$ set $E_T\coloneqq \sum_{x\in T}x$.

\begin{proposition}\label{res:B7}
Assume $X$ proper. In any degree and for every $T\subseteq S$,
the codimension of the projection $\evimage_T$ in $\markspace_T$ is $h^1(L_0(-E_T))-h^1(L_0)$.
Thus $H^1(Y,L_0(-E))=0$ suffices for a unique free support, for both genuine and truncated lifts.
Suppose moreover that $Y$ is geometrically integral of arithmetic genus $g=h^1(\mathcal O_Y)$. Then the following hold,
also for singular curves with noninvertible dualizing module.
If $c\le1$, then $\mu_{\surv_j}$ is onto for every $\surv_j$.
For $N>2g-2$ we have $c=0$, and for $N=2g-2$ the only exception to $c=0$ is $L_0\simeq\omega_Y$, with $c=1$.
If $\lceil N/2\rceil>2g-2$, the support is $\markspace$ and \eqref{eq:B4} is $\ind_{\mathrm{det}}\prod_{x\in S}(1-q^{-d_x})$.
\end{proposition}

\begin{proof}
Apply cohomology to the exact sequence
\[
0\to L_0(-E_T)\to L_0\to L_0|_{E_T}\to0.
\]
The evaluation cokernel is the kernel of the surjection $H^1(L_0(-E_T))\to H^1(L_0)$, since the finite scheme $E_T$ has no higher quasi-coherent cohomology \cite[Tag~01XD]{Stacks}. This proves the codimension formula.
Vanishing for $E$ implies vanishing for $L_0$ as well, so Lemma~\ref{res:B4} gives the genuine case.

We record the duality argument in a form that also applies to the generic curve. On a proper geometrically integral curve $Z$ over a field $l$, the global functions are $l$ by \cite[Tag~04L2]{Stacks}.
Such a curve is Cohen--Macaulay, because a local domain of dimension one has a nonzerodivisor in its maximal ideal.
By \cite[Tags~0BS2 and~0BS3]{Stacks} there is a coherent Cohen--Macaulay dualizing module $\omega$
with $\Hom(\mathcal M,\omega)=H^1(\mathcal M)^\vee$ functorially for coherent $\mathcal M$.
It is torsion-free, having depth one at closed points, and of rank one: the dualizing property gives $\mathcal
O_Z\simeq\mathcal H om(\omega,\omega)$ by taking degree zero of the defining derived endomorphism
isomorphism, and at the generic point a vector space with scalar endomorphism algebra has dimension
one.
Hence $h^0(\omega)=g_Z$ and $h^1(\omega)=1$, by duality applied to $\mathcal O_Z$ and to $\omega$.
For an effective Cartier divisor $R$ of degree $d$, its defining sequence gives $\chi(\mathcal O_Z(R))=1-g_Z+d$
(here $\chi=h^0-h^1$). A nonzero map $\mathcal O_Z(R)\to\omega$ is injective with finite
cokernel by torsion-freeness and rank one, and the cokernel has length over $l$ equal to
\[
(g_Z-1)-(1-g_Z+d)=2g_Z-2-d.
\]
Thus $h^1(\mathcal O_Z(R))=0$ for $d>2g_Z-2$, and at equality it is zero unless the source is $\omega$, when it is one.
This argument also explains why the exceptional case requires invertibility of $\omega$.

For $c=1$ take a nonzero $\lambda:L_0\to\omega_Y$, which is necessarily injective.
By functorial duality the dual of $\mu_{\secspace}$, after choosing this basis of $\obspace^\vee$, is
$\secspace\to H^0(\omega_Y)$, $t\mapsto\lambda t$, which is injective.
Thus $\mu_{\secspace}$ is onto, and so are its restrictions $\mu_{\surv_j}$; the case $c=0$ is immediate.
Since $D-2E$ is effective Cartier, $\deg(D-E)\ge\lceil N/2\rceil$, and the same holds with $E_T$ in place of $E$.
The strict bound therefore follows by the preceding vanishing: every $I_T$ equals $q^{-\sum_{x\in T}d_x}$, and \eqref{eq:B4} factors.
\end{proof}

At the boundary $N=4g-4$ a single defect occurs.

\begin{proposition}\label{prop:c07:defect}
Assume $X$ proper and $Y$ geometrically integral of arithmetic genus $g\ge2$, and let $N=4g-4$.
The only defect, that is, the only case with $\evimage\ne\markspace$, is $D=2E$ with $\mathcal O_Y(E)\simeq\omega_Y$.
There $\ind_{\mathrm{det}}=1$, the space $\evimage$ has codimension one, and every proper projection is onto.
All $q$ cosets occur genuinely, and,
writing $\eta\coloneqq \ind_{\beta(\alpha)=0}$, the all-regular probability is
\begin{equation}\label{eq:B10}
\prod_{x\in S}(1-q^{-d_x})+(-1)^{|S|}q^{-\deg E}(q\eta-1).
\end{equation}
The $q-1$ nonzero cosets give one common labelled failure law, distinct from that of the zero coset.
\end{proposition}

\begin{proof}
By Proposition~\ref{res:B7} a defect requires $h^1(L_0(-E))\ne0$, hence $\deg(D-E)\le2g-2$ by the vanishing in its proof.
Since $\deg(D-E)\ge\lceil N/2\rceil=2g-2$, equality in the bound holds, which requires $D-2E=0$; then $L_0(-E)\simeq\mathcal O_Y(E)$.
The equality test gives exactly the stated defect, with codimension one, and omitting even one closed point from $E$ makes the degree inequality strict.
As $N>2g-2$, we also have $\obspace=0$.
All points of $D$ then lie in $S$, so $\ind_{\mathrm{det}}=1$.
Hence \eqref{eq:B2} and Theorem~\ref{res:B5} realize all cosets.
Only the full-set incidence differs from the free law: it is $\eta q^{1-\deg E}$ instead of $q^{-\deg E}$.
This proves \eqref{eq:B10} and the labelled assertion.
For instance at $q=3$ and $\deg E=2$, two rational points give $2/3$ or $1/3$ according as $\eta=1$ or
$0$, whereas one quadratic point gives $2/3$ or $1$.
The sign counts closed points, not geometric points.
\end{proof}

\subsection{Generic movement inside any prescribed finite pair}

A generic choice of the higher digits makes $U_L$ as small as the generic fiber allows.

\begin{theorem}\label{res:B8}
Suppose $X$ is proper and $Z=X_K$ is a geometrically integral curve of arithmetic genus $g_K$.
Every prescribed finite pair at level $j\ge2$ lifting $s_0$ extends to a genuine pair with
\[
\dim U_L=h^0(Z,L_K)=\max(1,N+1-g_K).
\]
In particular, for $N\le g_K$ each $\psi$ in the support at that level occurs as the sole evaluation
of an extension of the bundle, and as the level-two bundle varies, every singleton in $\markspace$ occurs.
\end{theorem}

\begin{proof}
We perturb the local equations of the prescribed cut by multiples of $\pi^j$.
At each $x\in |D|$ choose a lift $f_x$ of its equation modulo $\pi^j$ on an affine neighborhood of $x$.
After shrinking this neighborhood, choose regular functions $h_{x,1}=1,h_{x,2},\ldots,h_{x,n_x}$
lifting a $k$-basis of $\mathcal O_{D,x}$, where $n_x\coloneqq\dim_k\mathcal O_{D,x}$.
For parameters $a_{x,i}\in\pi^j A$ replace $f_x$ by
\begin{equation}\label{eq:B11}
f_x+\sum_{i=1}^{n_x} a_{x,i}h_{x,i}.
\end{equation}
By Lemma~\ref{res:B1} and the basis argument in its proof, the local quotients give a genuine union $R$ extending the
prescribed cut, with the $h_{x,i}$ a basis over $A$ on each whole piece.
In particular \eqref{eq:B11} vanishes on the corresponding generic piece.
For $N=0$ the cut is empty and the assertion follows from \cite[Tag~04L2]{Stacks}, so we assume $N>0$.

Fix an algebraic closure $\Omega$ of $K$, and
choose a countable algebraically closed subfield $l\subset\Omega$ containing coefficients for the
following finite data on $Z_\Omega$: affine equations of the charts above, the restrictions of the
$f_x$ and $h_{x,i}$, and the coordinates of the nonsmooth points in those charts.
There are finitely many such points by \cite[Lemma~33.25.7]{Stacks} (a geometrically reduced scheme of finite type
over a field has a dense smooth open) and dimension one.
We also include data for the coherent dualizing module on $Z_\Omega$ and for a basis of its $g_K$ global
sections on the charts, for which finite presentations and representatives suffice.
Here cohomology of the structure sheaf commutes with field extension, by tensoring the finite affine
\v Cech complex (\cite[Tag~01XD]{Stacks}), and the duality argument in the proof of Proposition~\ref{res:B7} applies
over $\Omega$.
We may use one common nonempty open on which the module is free of rank one, shrinking within an affine
chart, and we include equations for the finitely many excluded points, the transition data on overlaps, and
the expressions of the basis in this frame.
All these choices use only finitely many coefficients, and $l$ is the algebraic closure of the field they generate
over the prime field. Chart changes can be recorded on finitely many principal opens
by fractions, so the coordinates in different charts of the same point generate the same field over $l$.

Choose the $N$ parameters algebraically independent over $l$, which is possible because each ball $\pi^j A$ is uncountable by arbitrary binary digit sequences,
whereas the algebraic closure of a countable field after finitely many adjunctions is countable.
No excluded point can lie on the corresponding piece of $R_\Omega$, since \eqref{eq:B11}
evaluated there would be a nontrivial affine relation over $l$ with coefficient $1$ on $a_{x,1}$.
Write $p_1,\ldots,p_r$ for the distinct geometric points of $R_\Omega$, with multiplicities $m_i$.
These points are smooth, so their local rings are DVRs and the local ideals are the $m_i$-th powers of the point ideals.
Let $l'$ be the field generated over $l$ by all their chart coordinates.
Each point adds transcendence degree at most one, because its chart is a finite-type domain of dimension one
over $l$, by descent of the equations: the extension to $\Omega$ is a domain, and dimension
is unchanged by field extension by Noether normalization (\cite[Tag~00OY]{Stacks}).
The same normalization applies after adjoining any previous coordinates.

The generic pieces with their multiplicities are defined over $l'$ on their respective charts: take the
intersections of the powers of the rational point ideals, which after base change give the required
subschemes by the DVR description.
In each resulting finite quotient the $h_{x,i}$ form an $l'$-basis, because they form a basis after extension to $\Omega$.
Expressing $-f_x$ in this basis recovers all $a_{x,i}$ by \eqref{eq:B11}. Consequently
\[
N\le\trdeg_l l'\le r\le \sum m_i=N.
\]
Hence all points are distinct with multiplicity one, and each adds transcendence degree one even after its predecessors.

These points impose $\min(N,g_K)$ independent conditions on dualizing sections. If a nonzero
space remains after some points, the evaluation matrix in the chosen frame has entries in the
field of their coordinates, and row reduction gives a nonzero remaining section with coefficients in that field.
Its frame expression is nonzero on the integral curve by torsion-freeness, and its zero set on the
frame open is finite over the field of definition, since a proper closed subset of an integral curve of finite type
has dimension zero.
The next point cannot lie there, by the increment of transcendence degree,
so the dimension decreases by one until zero.
Duality now gives $h^1(\mathcal O(R_\Omega))=\max(g_K-N,0)$, since the dualizing module is free at these points.
The defining sequence, as in the proof of Proposition~\ref{res:B7}, gives the claimed $h^0$, which is unchanged on passage from $K$ to $\Omega$.
Finally $H^0(X,L)$ is free of rank $h^0(Z,L_K)$, by finiteness, flatness and localization of the affine \v Cech complex.
Its reduction modulo $\pi$ injects into $\secspace$ with image $U_L$.
In the rank-one case this image is $ks_0$, which evaluates to zero.
Taking the defining pair with its prescribed finite identification proves the assertion.
\end{proof}

\subsection{No uniform precision for the law of an individual bundle}

No fixed number of digits of a genuine bundle determines the law of its sections, even on a constant curve.

\begin{proposition}\label{res:B9}
Even on one smooth proper constant model with fixed $(D,s_0)$, for every $m\ge2$ there are two
genuine rigidified pairs that agree modulo $\pi^m$ but have genuine conditional pass probabilities $0$
and $2/3$.
\end{proposition}

\begin{proof}
Use the constant genus-two curve of Example~\ref{res:10A} over $A=\mathbb F_3[[\pi]]$.
On the chart at infinity we have $z=1/t$, $w=z^3y$ and $w^2=z-z^6$.
The pushforward of the structure sheaf to the projective line is $\mathcal O\oplus\mathcal O(-3)$ by the transition $w=z^3y$, and
the two-chart \v Cech quotient for the second summand has basis $t^{-1},t^{-2}$ in the finite frame, again giving genus two on each fiber.
The section $P_\infty$ is given by $z=w=0$.
Let $Q_m$ be the section with $w=\pi^m$ and $z=\pi^{2m}+z^6$ in $\pi A$, obtained by
iteration from zero, which converges by completeness since differences gain at least five powers of $\pi$.
The two sections are distinct generically. They are Cartier, with local equations $w$ and $w-\pi^m$ near their
common closed point, because subtracting the two values of $z-z^6$ shows that the difference in $z$ has unit coefficient.
Thus $2P_\infty$ and $P_\infty+Q_m$ have local equations $w^2$ and $w(w-\pi^m)$. They coincide as cuts
modulo $\pi^m$ (there is no other special support), and both defining sections have zero evaluation since $m\ge2$.
Fix $D=2P_{\infty,k}$ with its defining pair.

Over either field, $2P_\infty$ is the fiber at infinity, since $z$ has order two in $w$.
By the pushforward calculation the sections of its bundle have basis $1,t$, and $t$ has nonzero value in
the fiber of this bundle at $P_\infty$.
Both sections lift on the constant model.
Hence the genuine law, as well as the common two-digit law, has support $k$ in a frame, which gives $2/3$.
The pencil is canonical by Proposition~\ref{res:B7}, because degree two with two sections gives $h^1=1$ by the defining sequence.
On the generic curve its only member containing $P_\infty$ is $2P_\infty$, because a nonconstant
linear polynomial in $t$ has pole order two there.
Thus $P_\infty+Q_m$ is not canonical, so its bundle has $h^1=0$ and $h^0=1$.
By the rank argument of Theorem~\ref{res:B8} its genuine direction $ks_0$ evaluates to zero, so its support is $\{0\}$, giving probability zero.
\end{proof}
\section{Binary forms and the point at infinity}\label{sec:binary}
On the projective line the directions available to a section can be computed directly from the coefficients of a binary form. We first identify the algebra of a binary form, including forms whose coefficients have a common nonunit factor.

A form is \emph{primitive} if at least one of its coefficients is a unit. We use the finite coordinate $t\coloneqq X/Y$ and the coordinate $s\coloneqq Y/X$ at infinity. A finite point $P$ is represented by a monic irreducible polynomial in $t$, or by its homogenization, of degree $d_P$, and we put $Q_P\coloneqq q^{d_P}$. The point at infinity has degree one.

\begin{lemma}\label{res:12}
Let $n\ge2$, let $F=\sum_{j=0}^n f_j X^{n-j}Y^j\ne0$ over $A$, and let $R_F\coloneqq \Gamma(Z(F),\mathcal O_{Z(F)})$ be the ring of global functions on its zero scheme $Z(F)\subset\mathbb P^1_A$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The ring $R_F$ is free of rank $n$, and if $f_0\ne0$ it is the order in $K[\theta]=K[t]/(F(t,1))$ with basis
\[
1,\qquad \zeta_i\coloneqq \sum_{j<i} f_j\theta^{i-j}\quad(1\le i<n).
\]
Its trace discriminant in this basis is the binary discriminant: the change of basis from the powers of $\theta$ is triangular with determinant $f_0^{n-1}$, so the discriminant is $f_0^{2n-2}$ times the product of the squared root differences of $F(t,1)/f_0$, both being zero for a multiple root.
\item If $F$ is not primitive, then $R_F$ fails.
\item If $h\coloneqq\bar F\ne0$, then after completion of $A$ the order $R_F$ is the product, over the closed points of $Z(h)$ including infinity, of the orders defined on the chart of each point by a monic polynomial reducing to a power of that point.
\end{enumerate}
Normalize the finite irreducibles to be monic in $X$ and represent infinity by $Y$. Write $h=c\prod_P P^{e_P}$ with $c\in k^\times$, choose homogeneous lifts $U_P$ monic in $X$ for finite $P$, and put $U_\infty\coloneqq Y$, $F_*\coloneqq \tilde c\prod_P U_P^{e_P}$ and $H\coloneqq \overline{(F-F_*)/\pi}$.
\begin{enumerate}[label=\textup{(\roman*)},resume]
\item A repeated point $P$ of $h$ fails exactly when $H(P)=0$ in the trivialization of its chart.
\item The order passes everywhere if and only if for every $P\mid h$ the equation of $F$ on the chart of $P$ lies outside the squared point ideal $(\pi,U_P)^2$. Equivalently, if $G$ and $G^\flat$ are homogeneous lifts of $\prod_{P\mid h}P$ and $h/\prod_{P\mid h}P$, the criterion is
\[
\gcd(\bar G,\overline{G^\flat},\overline{(GG^\flat-F)/\pi})=1.
\]
\item At a passing completed factor the residue degree and ramification index are $d_P$ and $e_P$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $f\coloneqq F(t,1)$. A global section is a pair $\alpha\in A[t]$, $\beta\in A[t^{-1}]$ with $\alpha-\beta=f\gamma$ for some $\gamma\in A[t,t^{-1}]$, modulo the chart equations $f$ and $t^{-n}f$. Sending it to the class of $\gamma$ modulo $A[t]+t^{-n}A[t^{-1}]$ is well defined, and it is onto, since $f\gamma$ splits into its part $\alpha$ of positive degree and its part $-\beta$ of nonpositive degree. If $\gamma\in A[t]+t^{-n}A[t^{-1}]$, the representatives can be adjusted to coincide, and then lie in $A[t]\cap A[t^{-1}]=A$; so the kernel consists of the constants. The constants inject, because at least one chart equation is nonconstant over $K$. The quotient has basis $t^{i-n}$, $1\le i<n$. The positive part of $ft^{i-n}$ is $\sum_{j<i}f_jt^{i-j}$, and for $f_0\ne0$ the generic fibre misses infinity, so these sections are the $\zeta_i$. This proves (i).

For (ii), write $F=\pi^aF'$ with $F'$ primitive and $a>0$. Restriction to $Z(F')$ fixes the constants and multiplies the class of $\gamma$ by $\pi^a$, so it embeds $R_F$ as $A+\pi^aR_{F'}$, of index $q^{a(n-1)}$. This strict integral overorder shows that $R_F$ is not integrally closed, so it fails by Theorem~\ref{res:1}, even when $f_0=0$. The nonprimitive zero scheme need not itself be finite flat. For nonzero linear forms the Laurent quotient is zero, so the algebra is $A$ even with content. In degree $n\ge2$ we count the zero form, when it occurs, as a failure of the rank-$n$ condition.

The construction commutes with completion, also when $f_0=0$ (one uses the chart pairs), and by Theorem~\ref{res:1} the test is unchanged. For primitive $F$ we work over the completion and factor homogeneously by successive digits. Let $D_1,\dots,D_l$ be the primary factors $P^{e_P}$ of $h$, with the scalar absorbed into one of them. On homogeneous corrections of the same degrees, the differential of multiplication is $(\dot D_i)_i\mapsto\sum_i \dot D_i\prod_{j\ne i}D_j$. Its kernel consists of the tuples $\dot D_i=c_iD_i$ with $c_i\in k$ and $\sum_ic_i=0$, because $D_i$ divides $\dot D_i\prod_{j\ne i}D_j$ and hence $\dot D_i$. Its rank is therefore $\sum_i(\deg D_i+1)-(l-1)=n+1$, and completeness gives a factorization $F=\prod_iF_i$ with $\bar F_i=D_i$. We normalize each factor by its unit leading coefficient on its chart, absorbing the units into the scalar.

Two factors of degrees $m_1,m_2$ generate the unit ideal on the charts. Indeed, their multiples by forms of degrees $m_2-1$ and $m_1-1$ span the forms of degree $m_1+m_2-1$, by a square matrix that is injective modulo $\pi$ and hence invertible over $A$, so both pure powers of degree $m_1+m_2-1$ lie in the ideal. The Chinese remainder isomorphisms on the charts agree on the overlap, being induced by restriction to the same factors. Each normalized factor thus misses the complement of its chart, where it is a monic relation $g=U^e+\pi L$ with $e=e_P$ and $U$ the chart specialization of $U_P$. This proves (iii).

On that chart the point ideal is $(\pi,U)$, with independent cotangent classes, since the chart is smooth of relative dimension one and $\bar U$ is a parameter. By Lemma~\ref{res:3}, for $e>1$ the point therefore fails exactly when $\bar U\mid\bar L$, that is, when $g\in(\pi,U)^2$. In that case $U^{e-1}/\pi$ is a missing integral element. It lies outside the ring, because $U^{e-1}$ is nonzero modulo $\pi$, and it preserves $(\pi,U)$, its products with the generators being $U^{e-1}$ and $-L$; so its characteristic polynomial on this finite free lattice annihilates it after inversion of $\pi$. At a passing point the residual length $e$ is the ramification index, by the filtration by powers of the maximal ideal of the DVR, and the residue degree is $d_P$. This proves (vi).

For (iv), write $F=gG_P$ on the chart of a repeated point $P$, with $G_P$ a unit at $P$. Since $G_P$ and $F_*/U^e$ have the same reduction, $G_P-F_*/U^e=\pi M$ for a chart polynomial $M$, and $(F-F_*)/\pi=LG_P+U^eM$. Evaluation at $P$ gives $H(P)=\bar L(P)\overline{G_P}(P)$ with $\overline{G_P}(P)\ne0$, so $P$ fails exactly when $H(P)=0$.

For (v), on the chart of a repeated point $P$ both $F_*$ and $GG^\flat$ lie in $(\pi,U)^2$, since $U^2$ divides $F_*$ and $G$, $G^\flat$ vanish at $P$ modulo $\pi$. For any chart polynomial $\phi$, the cotangent class of $\pi\phi$ is $\bar\phi(P)$ times the nonzero class of $\pi$. Applied to the differences $F-F_*$ and $GG^\flat-F$, this gives
\[
H(P)=0\quad\Longleftrightarrow\quad F\in(\pi,U)^2
\quad\Longleftrightarrow\quad P\mid\overline{(GG^\flat-F)/\pi}.
\]
At a simple point the chart equation $g=U+\pi L$ has nonzero cotangent class, so the point passes. The common irreducible factors of $\bar G$ and $\overline{G^\flat}$ are precisely the repeated points of $h$, so the order passes everywhere exactly when the displayed gcd is one.
\end{proof}

The value $H(P)$ and the test value of Theorem~\ref{res:1} have the same zero set but may differ by a unit: for $X^2+3$ over $\mathbb Z_3$ and the point $X=0$, the first is $1$ and the test value for $t=X$ is $-1$.

\subsection{Conditional laws and interpolation}

For any law on forms of degree $n\ge2$, apply \eqref{eq:averaging} with $\lambda(h)=\Pr(\bar F=h)$. The zero reduction has $P(0)=0$ whenever it occurs. For $h\ne0$, compute $P(h)$ from \eqref{eq:1} of Theorem~\ref{res:1dist}, using the joint law of the values of $H$ in Lemma~\ref{res:12}, including the translation determined by the reference lift. If the only reduction is $X^2$ and $H$ is a nonzero constant at $X=0$, the forward probability rises from $1-1/q$ to $1$, but the posterior stays a point mass. In the free model, $P^*(h)=\prod_{e_P\ge2}(1-Q_P^{-1})$ depends only on the multiset of pairs of degree and multiplicity of the nonzero form $h$ (Proposition~\ref{res:13}), and it can vary within a coarser type. For a restricted law, Lemma~\ref{res:2} characterizes the equality $P(h)=P^*(h)$ through the masses of the simultaneous vanishing conditions. For a polynomial family we apply \eqref{eq:derivative} before combining the parameter residues over the same form, whatever the rank of the derivative.

\begin{proposition}\label{res:13}
Write $V_m\coloneqq k[X,Y]_m$ ($V_m=0$ for $m<0$). For a nonzero form $U$ of degree $d$ with $a\coloneqq \ord_Y U$, the joint chart remainders of $V_m$, $m\ge0$, modulo the finite part $U(t,1)$ and modulo $s^a$ at infinity (using $H(1,s)$) have kernel $UV_{m-d}$ and rank $\min(m+1,d)$. Thus at every fixed nonzero reduction, second digits uniform on all of $V_n$ give independent uniform values at the repeated points.

Put $r\coloneqq \lfloor n/2\rfloor$. A single subspace of $V_n$ of dimension $r$ can be chosen to contain no monomial and to map onto the remainders for every modulus of degree at most $r$. For a uniform translate of this space, the conditional probability of passage at each nonzero reduction is the product for unrestricted lifts. No smaller space gives this probability for every such reduction.
\end{proposition}

\begin{proof}
Divisibility of $H(t,1)$ by $U(t,1)$ homogenizes to divisibility of $H$ by $U/Y^a$, and divisibility of $H(1,s)$ by $s^a$ means divisibility by $Y^a$. These factors are coprime, which gives the kernel, and dimensions give the rank. The repeated points of a nonzero form of degree $n$ have total degree at most $r$, and the Chinese remainder theorem gives their individual values.

Take $W\coloneqq \Psi_{\mathrm{irr}} V_{r-1}$, where $\Psi_{\mathrm{irr}}$ is the homogenization of a monic irreducible polynomial of degree $n-r+1>r$. To see that such polynomials exist in every degree $j$, let $\mathfrak I_j(q)$ be the number of monic irreducibles of degree $j$ over $k$. Unique factorization gives $\prod_{i\ge1}(1-z^i)^{-\mathfrak I_i(q)}=(1-qz)^{-1}$, and logarithmic differentiation and comparison of coefficients give
\begin{equation}\label{eq:irreducibles}
\sum_{i\mid j}i\mathfrak I_i(q)=q^j,\qquad
0\le q^j-j\mathfrak I_j(q)\le\sum_{1\le i\le j/2}q^i<q^j.
\end{equation}
The upper bound holds because $i\mathfrak I_i(q)\le q^i$ by the same identity in degree $i$, and every proper divisor of $j$ is at most $j/2$. Multiplication by $\Psi_{\mathrm{irr}}$ acts by units on all the remainder spaces of moduli of degree at most $r$, so the rank formula in degree $r-1$ shows that $W$ maps onto them, and no monomial is divisible by $\Psi_{\mathrm{irr}}$. Conversely, if $P$ is a finite irreducible of degree $r$, the reduction $P^2Y^{n-2r}$ forces dimension at least $r$, by Lemma~\ref{res:2}.
\end{proof}

For monic polynomials of degree $n\ge2$, the finite remainder map is already onto on the powers $1,t,\dots,t^{r-1}$, and on any shifted block of $r$ consecutive powers below $t^n$ if $t$ is a unit modulo the tested product. A distribution invariant under adding such a block is a mixture of uniform cosets, so it works too. In characteristic two, the even powers below $n$ suffice on reduced finite products: Frobenius is bijective on a product of finite fields, so every remainder is the square of a representative of degree less than that of the product. First digits still matter. For even $n\ge2$ over $\mathbb Z_2$, fix all odd-power coefficients even and sample the other lower coefficients independently Haar. The reduction is then uniform on monic squares, and by Theorem~\ref{res:15} below the average is $1/2$, not $3/4$.

\subsection{Remainders at nonreduced divisors}

The space of Proposition~\ref{res:13} arises from a family with Haar coefficients: fix the remainder of $F(t,1)$ modulo a monic lift of $\Psi_{\mathrm{irr}}(t,1)$, and take the quotient of degree at most $r-1$ with independent Haar coefficients. Division identifies its conditional digit space at every attainable reduction with $W$, although the first-digit weights may change. For monic polynomials of odd degree $n=2r+1\ge3$, take as variations the products of a fixed irreducible multiplier of degree $r+1$ with all polynomials of degree less than $r$. The multiplier is a unit modulo every finite modulus of degree at most $r$, and no nonzero variation is a monomial. Odd degree is needed: the product of the multiplier with $t^{r-1}$ has degree $2r$, whereas a variation of a monic polynomial of degree $2r$ has degree at most $2r-1$. Even for nonlinear equally weighted lists of second digits, agreement with the free probability at every reduction forces the length of the list to be divisible by $q^r$, by the irreducible test reduction in Proposition~\ref{res:13}.

Failure at all points of a divisor is a divisibility condition on the second digit. Let $U$ be a form of degree $d\le r$, not necessarily reduced, with homogeneous lift $\widetilde U$. Membership of $F$ in $(\pi,\widetilde U)^2$ requires $U^2\mid h$, and then we use the reference $\widetilde U^2\widetilde{(h/U^2)}$. Membership means precisely that the digit is divisible by $U$: in $F=\widetilde U^2 A'+\pi\widetilde U B'+\pi^2 C'$ the reduction of $A'$ is forced, so the digit is congruent to $U\bar B'$ modulo $U^2$, and conversely divisibility of the digit supplies $B'$. This is the simultaneous vanishing of the two chart remainders. For squarefree $U$ and $h\ne0$ it is exactly failure at all points of the support of $U$, by Lemma~\ref{res:12}. The argument uses only divisibility, not comaximality of homogeneous ideals, and applies equally to affine monic polynomials.

Inclusion--exclusion over these divisors gives restricted monic families. Over $\mathbb Z_p$, for Haar measure normalized on a nonempty union $\Sigma$ of monic classes modulo $p^2$ of fixed degree $n\ge2$, with ambient monic measure $\lambda_{\mathrm{mon}}$,
\[
\Pr_\Sigma(\pass)=\sum_{U\text{ monic over }k}\mu(U)\frac{\lambda_{\mathrm{mon}}(\Sigma\cap(p,\widetilde U)^2)}{\lambda_{\mathrm{mon}}(\Sigma)},
\]
where $\mu$ vanishes off squarefree polynomials and otherwise equals $(-1)^{\#\{P\mid U\}}$. Terms of degree above $r$ vanish. If the conditional digit law is invariant under addition of a shifted block of powers as above, then for $U$ prime to the shift multiplier the remainders are uniform, and the fraction is $q^{-d}\Pr_\Sigma(U^2\mid h)$. First-digit constraints alone leave second digits free.

For monic quartics at $p=3$, use the reference $(t(t-1))^2$, and let the digit be $(a,b,a,b)$ in ascending order of the four nonleading powers, with $a,b$ independent and uniform. The section evaluations at $0$ and $1$ are $(a,2a+2b)$, which gives the free value $4/9$, although no coordinate is independently free. Fixing $b=0$ gives $2/3$, and the digit $(a,1,a,0)$ gives $1/3$, since $a=0$ and $a=1$ fail; these two families have the same directions. For the projective quartic $F_*=X^2Y^2$ at $2$, write $H(t,1)=a+xt+yt^2+zt^3+bt^4$, so that the section evaluations at zero and infinity are $(a,b)$. With the other digits uniform, fixing $b=0$ or $b=1$ gives $0$ or $1/2$, against $1/4$ for unrestricted lifts. The uniform nonlinear mask $\{a=1\text{ or }b=1\text{ or }xy=1\}$ allows eight choices of $(x,y,z)$ at each nonzero $(a,b)$ and two at $(0,0)$, so \eqref{eq:1} gives $1-10/26-10/26+2/26=4/13$.

\subsection{Weights on local multiplicities}

Weighting by local multiplicities turns the free conditional probabilities into an Euler product.

\begin{corollary}\label{res:14}
Suppose that the first digits are uniform and that the conditional law of passage at each nonzero reduction is the free one. For weights $w_P(j)$ on the multiplicities $j\ge0$ of the points $P$, with $w_P(0)=1$, the expectation of the indicator of passage times the product of the local weights is
\begin{equation}\label{eq:8}
c_n[T^n]\prod_P\left(1+w_P(1)T^{d_P}+(1-Q_P^{-1})\sum_{j\ge2} w_P(j)T^{jd_P}\right).
\end{equation}
For monic polynomials of any degree, the product runs over the finite points and $c_n\coloneqq q^{-n}$. For binary forms of degree $n\ge2$ with all coefficients uniform, the product runs over all points of the projective line and $c_n\coloneqq(q-1)q^{-n-1}$.
\end{corollary}

For other laws one sums the actual kernels of Lemma~\ref{res:12} and \eqref{eq:1} with the actual weights.

\begin{proof}
Each effective divisor of degree $n$ on the affine line corresponds to one monic reduction, and on the projective line to $q-1$ nonzero binary reductions. The zero binary reduction fails by Lemma~\ref{res:12}. Each point of multiplicity at least two contributes the free passing factor $1-Q_P^{-1}$, and summing over divisors gives \eqref{eq:8}.

For monics, let $\rho$ be a weight multiplicative on coprime pairs with $\rho(1)=1$, and set $w_P(j)\coloneqq\rho(P^j)$. The product in \eqref{eq:8} before coefficient extraction is then
\[
 G_\rho(T)\coloneqq\sum_{h\text{ monic}}\rho(h)\Pr_{\mathrm{free}}(\pass\mid h)T^{\deg h}.
\]
Put $L_\rho(T)\coloneqq\sum_{h\text{ monic}}\rho(h)T^{\deg h}$. If $\rho$ is completely multiplicative, summing the local geometric series gives
\[
 G_\rho(T)=\prod_P\frac{1-\rho(P)^2T^{2d_P}/Q_P}{1-\rho(P)T^{d_P}}
          =\frac{L_\rho(T)}{L_{\rho^2}(T^2/q)}.\qedhere
\]
\end{proof}

The two multiplicativity conditions already differ for the squarefree indicator over $\mathbb F_2$. Both squarefree monic quadratics pass automatically, so the coefficient of $T^2$ in $G_\rho$ is $2$, whereas in the quotient it is $2-2/2=1$.

A distinct variable for each point and positive multiplicity recovers the coefficient of a given divisor. For an arbitrary binary law this coefficient is the sum of $\lambda(h)P(h)$ over the scalar representatives $h$ of the divisor, by \eqref{eq:averaging}. For example, over $\mathbb F_3$ freely lift $X^n$ and $2X^n$: redistributing first-digit mass between them leaves the divisor law unchanged, and separate variables are needed to retain the scalars. For a coupled condition such as exactly one double point, give every multiplicity two a common variable and extract its linear coefficient after multiplication.

\section{Monic polynomials and fixed leading coefficients}\label{sec:powers}
We evaluate the sieve for monic polynomials, with and without a condition that the reduction be a $b$th power. The same sums, weighted by the multiplicity at infinity, give the answer for binary forms with a prescribed nonzero leading coefficient.

\begin{theorem}\label{res:15}
Let $n\ge0$ and let $F$ be a monic polynomial of degree $n$ over $A$ with independent Haar lower coefficients, tested on the finite chart alone, the unit polynomial in degree zero having weight one. For $b\ge2$ let $\monpow_b$ be the event that $\bar F$ is a $b$th power, and put $\tau\coloneqq q^{-1}$. Then, for $m\ge0$,
\begin{equation}\label{eq:9}
a_n\coloneqq \Pr(\pass)=1-\ind_{n\ge2}\tau^2,\qquad
\delta^{(b)}_{bm}\coloneqq \Pr(\pass\cap \monpow_b)=\tau^{(b-1)m}(1-\ind_{m>0}\tau),
\end{equation}
and $\Pr(\pass\cap \monpow_b)=0$ in positive degrees not divisible by $b$. More precisely, let $\mathsf{F}_S$ be the event of simultaneous failure at a (possibly empty) set $S$ of distinct monic irreducible polynomials over $k$ of total degree $d$. Then
\[
\Pr(\mathsf{F}_S)=\ind_{2d\le n}q^{-3d},\qquad
\Pr(\mathsf{F}_S\cap \monpow_b)=\ind_{d\le m}q^{-(b-1)m-2d}\quad(n=bm).
\]
\end{theorem}

\begin{proof}
For monic $F$ the order is $A[X]/(F)$, and the cotangent argument of Lemma~\ref{res:12} applies directly to this affine equation, in degree one as well: $F$ fails at $P$ exactly when $F\in(\pi,U)^2$ for a monic lift $U$ of $P$ of the same degree, and modulo $\pi^2$ this ideal is $(\pi U,U^2)$. For monic $U,V$ with coprime reductions, lifting a B\'ezout identity modulo $\pi$ shows that $(\pi,U)$ and $(\pi,V)$ are comaximal, and their product is $(\pi,UV)$, because it contains $\pi^2,\pi U,\pi V$ and hence $\pi$. Their squares are comaximal as well, so $(\pi,U)^2\cap(\pi,V)^2=(\pi,UV)^2$ without any squarefreeness hypothesis. Hence $\mathsf F_S$ is the event $F\in(\pi,G)^2$, where $G$ is the product of the chosen lifts.

We count modulo $\pi^2$. When $2d\le n$ there are $q^{n-2d}$ residual multiples of $\bar G^2$. With a fixed monic lift of the residual quotient, subtract its product with $G^2$; the remaining digit, of degree less than $n$, must be divisible by $\bar G$, which gives $q^{n-d}$ choices. For $\monpow_b$ write the reduction uniquely as $W^b$ with $W$ monic, by unique factorization, even if $p\mid b$. As $\bar G$ is squarefree, the condition becomes $\bar G\mid W$, with $q^{m-d}$ choices and the same count for the digit. Empty ranges give zero, and we divide by the $q^{2n}$ monic polynomials at precision two.

Inclusion--exclusion over the sets $S$ (rather than independence at fixed degree), with local signed terms $-(T^2/q^3)^{d_P}$ and $-(T/q^2)^{d_P}$ and the identity $\prod_P(1-u^{d_P})=1-qu$, gives
\[
\sum_n a_n T^n=\frac{1-T^2/q^2}{1-T},\qquad
\sum_m q^{(b-1)m}\delta^{(b)}_{bm} T^m=\frac{1-T/q}{1-T},
\]
which is \eqref{eq:9}; a $b$th power has degree divisible by $b$.
\end{proof}

\subsection{Discriminants and irreducibility}

For $A=\mathbb Z_p$, the computation of $\Pr(\mathsf F_S)$ and \eqref{eq:9} give Lenstra's formulas in \cite[Section~3, Propositions~3.4 and~3.5]{ABZ}. In the notation of \cite[Lemma~3.1 and Corollary~3.2]{ABZ}, take monic $G$ lifting the radical and $G^\flat$ lifting the complementary factor of $\bar F$. The finite-chart test $\gcd(\bar G,\overline{G^\flat},\overline{(GG^\flat-F)/p})=1$ says exactly that no repeated prime has zero digit. In \cite[Lemma~3.3]{ABZ} the two reductions are squarefree and coprime, whereas the intersection identity in the proof of Theorem~\ref{res:15} uses only their coprimality. For $2d\le n$ the numerator of the intersection is $p^{n-2d}p^{n-d}$ out of $p^{2n}$, so its mass is $p^{-3d}$; above this bound it vanishes.

The test at $p$ detects divisibility of the index by $p$. Let $F$ be a monic irreducible integral polynomial of positive degree with root $\theta$, let $E=\mathbb Q(\theta)$, put $R_p\coloneqq \mathbb Z_p[\theta]$ inside $E\otimes_{\mathbb Q}\mathbb Q_p$, and write $\pass_p$ for passage of this order. Then
\[
\disc F=\disc(E)[\mathcal O_E:\mathbb Z[\theta]]^2,\qquad \pass_p\iff p\nmid[\mathcal O_E:\mathbb Z[\theta]].
\]
The first identity follows by comparing the trace matrix in the power basis (the squared Vandermonde) with that in an integral basis; the index is finite because $\mathcal O_E$ lies in the trace-dual lattice of $\mathbb Z[\theta]$, by integrality of traces. An element of order $p$ in $\mathcal O_E/\mathbb Z[\theta]$ gives an integral element outside $R_p$. Conversely, an integral element outside $R_p$ can be scaled by a power of $p$ to $b/p$ with $b\in R_p\setminus pR_p$. Replace $b$ modulo $pR_p$ by a global representative in $\mathbb Z[\theta]$. Its quotient by $p$ remains integral locally, so its characteristic polynomial lies in both $\mathbb Z[1/p][X]$ and $\mathbb Z_p[X]$ (use the finite lattice obtained by adjoining it locally). It is therefore globally integral and gives a class of order $p$.

Irreducibility does not affect these local densities. At a fixed finite set of primes, independent integral coordinates in expanding intervals equidistribute modulo the product of the prime squares, by counting residues and the Chinese remainder theorem. For monic polynomials of fixed positive degree with all lower coefficient intervals growing, passage at every prime of a finite set $S$ therefore has density $\prod_{p\in S}a_n(p)$, even conditionally on irreducibility. Indeed, by \eqref{eq:irreducibles} the fraction $\mathfrak I_n(l)/l^n$ of irreducible monics over $\mathbb F_l$ tends to $1/n$ as the prime $l$ grows, so it is at least $1/(2n)$ at every sufficiently large prime. A reducible integral monic polynomial is reducible at every prime, since its rational monic factors are integral by integrality of the roots. The Chinese remainder theorem at $m$ such primes bounds the upper density of reducible polynomials by $(1-1/(2n))^m$, which tends to zero. On the slice of zero constant term in degree $n>1$, by contrast, every polynomial is reducible. For $n\ge2$ the formal Euler product of the local factors is $1/\zeta(2)$. The density proved here concerns a fixed finite set of primes, whereas the ordinary-height density in \cite[Conjecture~1.1]{ABZ} concerns simultaneous passage at all primes. The polynomial $X^2-2$ passes at $2$ with discriminant $8$, which shows that maximality does not require a squarefree discriminant.

\subsection{Square reduction in the monic chart}

Taking $b=2$ and $n=2m$ in Theorem~\ref{res:15} recovers the monic calculation of Swaminathan \cite[Proposition~34 and Lemma~35, pp.~20--21]{Sw}. For distinct finite monic irreducibles of total degree $d$, the numerator with the square condition is $p^{m-d}p^{2m-d}$ if $d\le m$ and zero otherwise, out of all $p^{4m}$ monics. The normalization of the factors in \cite[(47)]{Sw} matters here: associates specify the same test, and $Y$ cannot divide a monic reduction. In \cite[(46)]{Sw} only the reduction of the first multiplier must be a square, and the second multiplier runs over all digits of degree less than $2m-d$. In the unnumbered Euler product between (47) and (48) of \cite{Sw}, the local factor carries $p^{-2d_P}$ as a multiplier; the printed formula divides by $p^{-2d_P}$. With this factor the signed terms in \cite[(47)]{Sw} give
\[
\frac{1}{1-T}\prod_{P\ {\mathrm{finite}}}(1-p^{-2d_P}T^{2d_P})=\frac{1-p^{-1}T^2}{1-T},
\]
as in \cite[(48)]{Sw}, and the joint mass is the coefficient of $T^{2m}$ multiplied by $p^{-m}$. At $p=2$ the coefficient of $T^2$ is $1/2$ (the printed factor gives $-7$). Thus the joint mass of passage and square reduction is $p^{-m}(1-p^{-1})$ for $m>0$ and one for $m=0$, passage has conditional probability $1-p^{-1}$ given square reduction for $m>0$, and conversely $\Pr(\monpow_2\mid \pass)=p^{-m}/(1+p^{-1})$ for $m>0$.

\subsection{The distribution at infinity}

A binary form with fixed leading coefficient of positive valuation factors into a monic finite part and a part at infinity, whose test depends only on its multiplicity and on that valuation.

\begin{theorem}\label{res:16}
Let $n\ge2$, fix $0\ne f_0\in A$ with $v_0\coloneqq v(f_0)$, and let $F=\sum_{j=0}^nf_jX^{n-j}Y^j$ with $f_1,\ldots,f_n$ independent and Haar distributed. With $a_{n-1}$ as in \eqref{eq:9},
\[
\Pr(\pass)=\begin{cases}1-\tau^2&v_0\le1,\\(1-\tau)a_{n-1}&v_0>1.\end{cases}
\]
If all coefficients $f_0,\dots,f_n$ are independent and Haar distributed, without a primitivity condition, the probability of passage is $(1-\tau^2)(1-\tau^3)$ for $n\ge3$ and $1-\tau^2-\tau^3+\tau^4$ for $n=2$.
\end{theorem}

The same factorization gives the distribution of the reduction type. If $v_0=0$, division by $f_0$ gives the monic law. If $v_0>0$, write each nonzero reduction as $\kappa Y^e h^{\mathrm{hom}}$ with $1\le e\le n$, $\kappa\in k^\times$ and $h$ monic of degree $n-e$, and put $P^*(h)\coloneqq\prod_{P^2\mid h}(1-Q_P^{-1})$ over the finite irreducibles. For $b\ge2$ let $\fintype_b$ be the event of a nonzero reduction with every finite multiplicity divisible by $b$, and for $v_0>0$ write $n=r+bm$ with $1\le r\le b$.

\begin{proposition}\label{res:c08:types}
In the setting of Theorem~\ref{res:16}, if $v_0>0$, then for arbitrary weights $w$ on the nonzero reductions, the expectation of $w\ind_{\pass}$ is
\begin{equation}\label{eq:10}
\sum_{\substack{1\le e\le n\\\min(e,v_0)=1}}\sum_{\kappa,h}q^{-e}q^{-(n-e)}w(e,\kappa,h)P^*(h).
\end{equation}
For every $v_0\ge0$ and $b\ge2$,
\begin{equation}\label{eq:11}
\Pr(\pass\cap \fintype_b)=\begin{cases}
\delta^{(b)}_n&v_0=0\quad(0\text{ if }b\nmid n),\\
(q-1)\tau^{r+(b-1)m}&v_0=1,\\
\ind_{r=1}(1-\tau)\delta^{(b)}_{bm}&v_0>1,
\end{cases}
\end{equation}
and, without the condition of passage,
\[
\Pr(\fintype_b)=\begin{cases}
\ind_{b\mid n}\tau^{(b-1)n/b}&v_0=0,\\
(q-1)\tau^{r+(b-1)m}\sum_{i=0}^m \tau^i&v_0>0.
\end{cases}
\]
\end{proposition}

Dividing \eqref{eq:11} by $\Pr(\fintype_b)$ gives the probability of maximality given the type, and dividing by $\Pr(\pass)$ gives the frequency of the type among maximal orders in this sampling law.

\begin{proof}[Proof of Theorem~\ref{res:16} and Proposition~\ref{res:c08:types}]
For $v_0=0$ the change of basis from the powers of $\theta$ is triangular with invertible diagonal, so $R_F=A[\theta]$ and Theorem~\ref{res:15} applies to the monic polynomial $F(t,1)/f_0$; this gives $\Pr(\pass)=a_n=1-\tau^2$ and the case $v_0=0$ of \eqref{eq:11}.

Let $v_0>0$ and let the reduction $\kappa Y^e h^{\mathrm{hom}}$ be nonzero. We claim that $F=F_\infty F_{\mathrm{fin}}$ uniquely, with $F_\infty=\sum_{i=0}^e c_i X^{e-i}Y^i$, $c_0=f_0$, $\overline{F_\infty}=\kappa Y^e$, and $F_{\mathrm{fin}}$ monic in $X$ lifting $h^{\mathrm{hom}}$. The prescribed leading coefficients bound the degrees of the corrections, and digit lifting is the map $(u,\dot h)\mapsto uh+\kappa \dot h$ with $\deg u<e$ and $\deg \dot h<n-e$, bijective by division by $h$. So the factorization is unique at every finite precision, and over a complete base it converges to a factorization over $A$; for $e=n$, $F_{\mathrm{fin}}=1$. Conditionally on $e,\kappa,h$, all free digits of both factors are independent and Haar in the indicated balls, at all precisions. The factors are coprime on the charts as in Lemma~\ref{res:12}.

The chart factors are $F_{\mathrm{fin}}(X,1)$ and $F_\infty(1,s)/c_e$, where the coefficient $c_e$ of $Y^e$ is a unit. The second is monic in $s$, with lower coefficients in $\pi A$ and constant coefficient $f_0/c_e$ of valuation $v_0$, so infinity passes if and only if $e=1$ or $v_0=1$. Given just $e,h$ and $v_0=1$, $c_e$ is Haar among units, so $f_0/c_e$ is uniform of valuation one, independent of the other normalized lower coefficients (uniform in $\pi A$) and of $F_{\mathrm{fin}}$. Thus infinity has the independent Eisenstein law, although given $\kappa$ the unit digit of $f_0/(\pi c_e)$ is fixed. Inversion and multiplication preserve these uniform laws because they permute the appropriate finite residue classes (after removal of one power of $\pi$ from the constant term).

In this decomposition the basis of Lemma~\ref{res:12} is explicit. For $1\le i\le\min(e,n-1)$ the finite component of $\zeta_i$ reduces to zero, and its component at infinity, $-\sum_{j\ge i} f_js^{j-i}$, reduces to $-s^{e-i}(\kappa+\bar f_{e+1}s+\cdots)$ modulo $s^e$. If $e<n$, these vectors span the component at infinity on reduction, and the finite projections of $1,\zeta_{e+1},\ldots,\zeta_{n-1}$ are triangular of degrees $0,\ldots,n-e-1$ with nonzero diagonal. If $e=n$, adjoining $1$ to the first $n-1$ vectors completes the basis at infinity.

If $v_0>0$, the zero reduction has mass $q^{-n}$ and fails by Lemma~\ref{res:12}. The type $(e,\kappa)$ means that the first $e-1$ lower coefficients have zero residue and the next has residue $\kappa$, which has probability $q^{-e}$, and conditionally on it $h$ is uniform and the finite part passes with probability $P^*(h)$, independently of infinity. This proves \eqref{eq:10}.

For $v_0=1$, the sum \eqref{eq:10} with $w=1$ is $(q-1)\sum_{e=1}^n\tau^e a_{n-e}$; its first $n-2$ terms give $(1-\tau^2)(1-\tau^{n-2})$ and the last two $(1-\tau^2)\tau^{n-2}$. For $\fintype_b$ sum only over $e=r+bi$, $0\le i\le m$, using $\delta^{(b)}_{n-e}$ instead; removing $(q-1)\tau^{r+(b-1)m}$ leaves $(1-\tau)\sum_{i=0}^{m-1}\tau^i+\tau^m=1$. For $v_0>1$ keep only $e=1$ in these sums. Without passage, each $e=r+bi$ contributes $(q-1)\tau^{r+bi}\tau^{(b-1)(m-i)}$, by counting monic power residues, which gives the stated geometric sum; for a unit leading coefficient the same monic count applies directly.

For all coefficients Haar, $\Pr(v_0>1)=\tau^2$ and $f_0=0$ is null, so the average is $(1-\tau^2)^2+\tau^2(1-\tau)a_{n-1}$, which gives the two stated values. Generic separability holds almost surely in these full coefficient laws: the discriminant polynomial is nonzero, by choosing distinct roots in the infinite field $K$ with the prescribed nonzero leading coefficient, and its zero set is null by induction on the number of variables, using the one-variable root bound off the simultaneous zero set of its coefficients.

Independently, apply \eqref{eq:8} with all projective weights equal to one. Finite monic factorization and the extra factor at infinity give $Z_{\mathbb P^1}(T)=1/((1-T)(1-qT))$, so the probability is
\[
(q-1)q^{-n-1}[T^n]\frac{(1-T^2)(1-T^2/q)}{(1-T)(1-qT)}.
\]
Cancelling $1-T$, one sums the coefficients of $1+T-T^2/q-T^3/q$ against $q^{n-i}$ for $i\le n$. The cubic term is absent when $n=2$, which gives precisely the stated exception.
\end{proof}

\subsection{Even multiplicities and fractional ideals}

For $b=2$ the event $\fintype_2$ is a square condition on the reduction; in odd degree it also governs square roots of a fractional ideal.

\begin{corollary}\label{res:17}
In the setting of Theorem~\ref{res:16}, for $n=2l\ge2$ the event $\fintype_2$ means a nonzero reduction equal to a scalar times a homogeneous square, and for $n=2l+1\ge3$ it means that $Y\mid\bar F$ and $\bar F/Y$ is a nonzero scalar times a homogeneous square. The joint masses and posterior probabilities are
\[
\begin{array}{c|ccc|c}
&v_0=0&v_0=1&v_0>1&\Pr(\fintype_2\mid \pass)\\\hline
\Pr(\pass\cap \fintype_2),\ n=2l&\tau^l(1-\tau)&\tau^l(1-\tau)&0&\ind_{v_0\le1}\,\tau^l/(1+\tau)\\
\Pr(\pass\cap \fintype_2),\ n=2l+1&0&\tau^l(1-\tau)&\tau^l(1-\tau)^2&\ind_{v_0>0}\,\tau^l/(1+\tau)
\end{array}
\]
\end{corollary}

\begin{proof}
If all finite multiplicities are even, the multiplicity at infinity has the parity of $n$. For positive valuation we therefore take $r=2$, $m=l-1$ in even degree and $r=1$, $m=l$ in odd degree, substitute in \eqref{eq:11}, and divide by $\Pr(\pass)$ from Theorem~\ref{res:16}. In odd degree $a_{n-1}=1-\tau^2$, so the extra factor $1-\tau$ cancels. At $n=2$ and $v_0>1$ the denominator is $1-\tau$, which is nonzero.
\end{proof}

For a fixed nonzero integral leading coefficient over $\mathbb Z_p$, Lemma~\ref{res:12} gives the basis in \cite[Section~2.1]{Sw}, and together with Theorem~\ref{res:16} the local tests in \cite[Theorem~27 and Lemmas~28--29]{Sw}. In \cite[Section~3.1.3, (43)]{Sw} the denominator for $v_0=1$ is the sum of $p^{-e}a_{n-e}$ over $\kappa,e$. The numerator in \cite[(44)--(45)]{Sw} is $\delta_n^{(2)}$ for a unit leading coefficient, and for $v_0=1$ it is the sum of $p^{-e}\delta^{(2)}_{n-e}$ over $\kappa$ and even $2\le e\le n$. The even-degree conditional probability in Corollary~\ref{res:17} therefore gives \cite[Theorem~33, (42)]{Sw} for even $n\ge4$.

For odd $n$ the denominator uses all $e$ and the numerator odd $e$ when $v_0=1$, and only $e=1$ contributes to either sum when $v_0>1$. This gives \cite[Section~3.3.4, (50)--(51), Theorem~41]{Sw} in the setting of odd $v_0$ of \cite[Proposition~40]{Sw}, where the squareful probability is $p^{(1-n)/2}/(1+p^{-1})$. For positive even $v_0$ the corollary still applies to the reduction statistic. At $2$ these probabilities impose maximality alone. Under the additional unramified condition in \cite[Sections~1.4.1(b) and~4.1]{Sw}, the retained maximal reductions are nonzero and squarefree, by Lemma~\ref{res:12} and separability of the residue fields, so both parity events have zero numerator, including for reductions supported only at infinity.

\begin{proposition}\label{res:ideal}
Let $n\ge3$ be odd, let $v_0$ be odd, suppose $R_F$ is good over $\mathbb Z_p$, and put $I_F\coloneqq R_F+\theta R_F$. There is a fractional ideal $I$ with $I^2=f_0 I_F^{n-2}$ if and only if $\fintype_2$ occurs. When it exists, $I$ is unique and has a $\mathbb Z_p$-basis of determinant $f_0$ relative to the basis of Lemma~\ref{res:12}.
\end{proposition}

\begin{proof}
By Lemma~\ref{res:12}, $R_F$ is a product of DVRs. At every finite factor $\theta$ is integral, so $I_F$ is the unit ideal there, and the required square has valuation $v_0e_P$, even precisely for even $e_P$ since $v_0$ is odd. At infinity $\theta=s^{-1}$ for the chart coordinate $s$, so the required valuation is $v_0e-(n-2)\ord(s)$. For $e=1$, $s=-f_0/c_1$ has order $v_0$, giving the even exponent $(3-n)v_0$. For $e>1$, $s$ is a uniformizer by its Eisenstein relation, and the exponent is even if and only if $e$ is odd, which is forced by even finite multiplicities. In a product of DVRs fractional ideals are specified by their integer exponents at the factors, so when all required exponents are even, halving them defines the unique square root.

Finally, $\theta\zeta_i=\zeta_{i+1}-f_i\theta$ with $\zeta_n\coloneqq-f_n$, so $1,\theta,\zeta_2,\ldots,\zeta_{n-1}$ is a basis of $I_F$, of determinant $f_0^{-1}$ as $\zeta_1=f_0\theta$. Fractional ideals here are principal, so determinant valuations add under products, by multiplicativity of the determinants of the multiplication maps. Twice the determinant valuation of $I$ is $nv_0-(n-2)v_0=2v_0$, and scaling one basis vector by a unit gives determinant $f_0$.
\end{proof}

\end{document}